\documentclass[11pt,a4paper]{article}
\PassOptionsToPackage{hyphens}{url}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\/\do-\do\_\do\.\do\~}
\hypersetup{pdfauthor={James Kurz},pdftitle={The Asymptotic Number of Triangle Decompositions of Nearly Complete Graphs}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\TD}{\mathrm{TD}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calQ}{\mathcal{Q}}

\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\gpk}{\mathsf{g}}
\newcommand{\pb}{\bar p}
\newcommand{\phb}{\bar\varphi}
\newcommand{\dfc}{\mathfrak{d}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Fs}{\mathsf{F}}
\newcommand{\Qs}{\mathsf{Q}}
\newcommand{\Vs}{\mathsf{V}}
\newcommand{\Us}{\mathsf{U}}
\newcommand{\Tm}{\mathsf{T}}
\newcommand{\nb}{\mathsf{b}}
\newcommand{\nf}{\mathsf{f}}
\newcommand{\Dp}{\Delta_{\scriptscriptstyle+}}
\newcommand{\STSP}{\cite{KurzSTS}}
\newcommand{\inp}[1]{\cite[#1]{KurzSTS}}

\title{\Large\bfseries\boldmath The Asymptotic Number of Triangle Decompositions\\ of Nearly Complete Graphs}
\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. This work is licensed under CC BY 4.0. The use of AI systems and the state of verification are described in the declarations before the references.}}
\date{December 2026 (version 2.1)}

\allowdisplaybreaks
\begin{document}
\maketitle

\begin{abstract}
The number of triangle decompositions of $K_n \setminus F$ is determined up to a uniform factor $1 + o(1)$ by $n$, the number $m$ of edges of $F$, its degree square sum $S = \sum_v a_v^2$, and its triangle count $t = t_3(F)$. The host $K_n \setminus F$ must have even degrees and edge count divisible by three. For $\Delta(F) \le n^\alpha$ with fixed $\alpha < 1/300$, we obtain an explicit factor depending only on $n$ multiplied by $n^{-m/3}\exp(S/(4n) - m^2/(3n^2) - t/n)$. Bounded degree spread permits every fixed $\alpha < 1/200$. This extends the enumeration of Steiner triple systems obtained for $F = \emptyset$.

We deduce asymptotic formulas for $3$-group divisible designs with small groups, the mean number of parallel classes in a random Steiner triple system, and containment probabilities for sparse partial systems, and average over $f$-regular graphs up to $f \le n^{1/3 - \varepsilon}$. All main results of version~2.0 are formalized in Lean~4.37.0 over the pinned Steiner enumeration library using only standard axioms; Lemmas~4.10 and~6.6 added in version~2.1 are proved on paper.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{The main theorem}

A \emph{triangle decomposition} of a graph $G$ is a set of triangles in $G$, called \emph{blocks}, such that every edge of $G$ lies in exactly one of them. Let $\TD(G)$ be the number of triangle decompositions of the labelled graph $G$. The triangle decompositions of the complete graph $K_n$ are the Steiner triple systems of order $n$, and we write $S_n=\TD(K_n)$. They exist if and only if $n\equiv1,3\pmod6$, by Kirkman's theorem~\cite{Kirkman1847}.

Let $F$ be a graph on $[n]=\{1,\dots,n\}$ with degrees $a_v$, maximum degree $\Delta=\Delta(F)$, $m=e(F)$ edges and $t_3(F)$ triangles. If $K_n\setminus F$ has a triangle decomposition, then all its degrees are even and its number of edges is divisible by $3$. We call $F$ \emph{divisible} if these two conditions hold, that is, if
\begin{equation}
  a_v\equiv n-1\pmod2\quad(v\in[n]),\qquad 3\;\Big|\;\binom n2-m .
  \label{eq:divisible}
\end{equation}
All logarithms are natural, and we put
\begin{equation}
  L_n:=\frac{n(n-1)}6(\log n-2),\qquad c:=\frac1{12}+\frac{\log2}2,\qquad C_0:=\frac{19}{72}+\frac12\log\frac32,
  \label{eq:constants}
\end{equation}
\begin{equation}
  \calA(F):=\exp\Bigl(L_n+cn+C_0-\frac m3\log n+\frac1{4n}\sum_va_v^2-\frac{m^2}{3n^2}\Bigr).
  \label{eq:AF}
\end{equation}

\begin{theorem}
\label{thm:main}
Let $\alpha\ge0$ and $C\ge0$ be fixed. There is a function $\epsilon(n)\to0$, which depends only on $\alpha$ and $C$, such that
\begin{equation}
  \Bigl|\frac{\TD(K_n\setminus F)}{\calA(F)\,\ee^{-t_3(F)/n}}-1\Bigr|\le\epsilon(n)
  \label{eq:main}
\end{equation}
for every $n$ and every divisible graph $F$ on $[n]$ with $\Delta(F)\le n^\alpha$, provided that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $\alpha<\frac1{300}$, or
  \item $\alpha<\frac1{200}$ and $\max_va_v-\min_va_v\le C$.
\end{enumerate}
\end{theorem}

In particular all these graphs $K_n\setminus F$ have triangle decompositions when $n$ is large. Existence was known, since the minimum degree of $K_n\setminus F$ is $n-o(n)$; see Barber, K\"uhn, Lo and Osthus~\cite{BKLO2016} and Delcourt and Postle~\cite{DelcourtPostle2021}. Theorem~\ref{thm:main} determines the number itself up to a factor $1+o(1)$.

The three terms in the exponent have different origins. The power $n^{-m/3}$ and the degree terms are already visible when one averages over graphs with given degrees. The term $-t_3(F)/n$ depends on the structure of $F$. It is there because the two ends of an edge of $F$ exclude fewer third points when their neighbourhoods in $F$ overlap. Apart from edges, paths with two edges (through $\sum_va_v^2$) and triangles, no small subgraph of $F$ has a term in the formula.

For $f$-regular $F$ we have $m=nf/2$, and $\frac{f^2}4-\frac{f^2}{12}=\frac{f^2}6$. The divisibility conditions become
\begin{equation}
  f\equiv n-1\pmod2,\qquad nf\equiv n(n-1)\pmod6 ,
  \label{eq:div-regular}
\end{equation}
and $\calA(F)$ is equal to
\begin{equation}
  \calA(n,f):=\sqrt{\tfrac32}\;\ee^{19/72}\Bigl(\frac n{\ee^2}\Bigr)^{n(n-1)/6}\ee^{cn}\,n^{-nf/6}\,\ee^{f^2/6}.
  \label{eq:Anf}
\end{equation}

\begin{corollary}
\label{cor:regular}
Let $\alpha<\frac1{200}$ be fixed. Uniformly over all integers $0\le f\le n^\alpha$ with~\eqref{eq:div-regular} and all $f$-regular graphs $F$ on $[n]$,
\[
  \TD(K_n\setminus F)=(1+o(1))\,\calA(n,f)\,\ee^{-t_3(F)/n}.
\]
\end{corollary}

The factor $\ee^{-t_3(F)/n}$ can be small. If $F$ is a disjoint union of complete graphs $K_{f+1}$, then $t_3(F)/n=f(f-1)/6$. For a typical regular graph it is close to one, as the next theorem shows. Its part~(a) reaches much larger degrees. Let $\calG(n,f)$ be the set of $f$-regular graphs on $[n]$, let $a_I(n)$ be the number of sets of $I$ pairwise edge-disjoint triangles in $K_n$, and let $s!!=s(s-2)(s-4)\cdots$.

\begin{theorem}[Averages over regular graphs]
\label{thm:mean}
Let $\varepsilon,\kappa_0>0$ be fixed. The following estimates are uniform over all $n$ and $f$ in the stated ranges that satisfy~\eqref{eq:div-regular}. Here $\Exp$ is the mean over a uniformly random $F\in\calG(n,f)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item For $1\le f\le n^{1/3-\varepsilon}$ we have $\Exp\,\TD(K_n\setminus F)=(1+o(1))\,\calA(n,f)$.
  \item For $n^{\kappa_0}\le f\le n^{1/3-\varepsilon}$ and $I=\frac{n(n-1)-nf}6$,
  \[
    \calA(n,f)=(1+o(1))\;a_I(n)\,2^{n-1}\,(nf)!!\;n^{-nf}\,\ee^{f(f+1)/4}.
  \]
  \item Let $\alpha<\frac1{200}$ be fixed and $1\le f\le n^\alpha$. For large $n$ and every $\epsilon_n>0$ the inequality $t_3(F)\le\epsilon_nn$ holds for all but a proportion of at most $\frac43f^3/(n\epsilon_n)$ of the graphs $F\in\calG(n,f)$. If $\epsilon_n\to0$, then all $F$ with this property satisfy $\TD(K_n\setminus F)=(1+o(1))\,\calA(n,f)$. One can take $\epsilon_n=n^{-1/2}$, for example.
\end{enumerate}
\end{theorem}

\subsection{Applications}

A \emph{partial system} on $[n]$ is a set of triples of which any two have at most one common point.

\begin{corollary}[Sparse partial systems in random Steiner triple systems]
\label{cor:partial}
Let $\alpha<\frac1{300}$ be fixed, let $n\equiv1,3\pmod6$, and let $\calQ$ be a partial system with $b$ blocks on $[n]$ in which every point $v$ lies in $r_v\le\frac12n^\alpha$ blocks. Let $t_3(\calQ)$ be the number of triangles in the graph of all pairs that are covered by $\calQ$. If $\mathbf S$ is a uniformly random Steiner triple system on $[n]$, then uniformly
\begin{equation}
  \Prob(\calQ\subseteq\mathbf S)=(1+o(1))\,n^{-b}\exp\Bigl(\frac1n\sum_vr_v^2-\frac{3b^2}{n^2}-\frac{t_3(\calQ)}n\Bigr).
  \label{eq:partial-prob}
\end{equation}
In particular $\Prob(\calQ\subseteq\mathbf S)=(1+o(1))\,n^{-b}$ if $b\cdot\max_vr_v=o(n)$.
\end{corollary}

So the number of blocks of $\calQ$ may grow, even beyond linear order in $n$. All triangles of the graph count in $t_3(\calQ)$, not only the $b$ blocks. The exponent in~\eqref{eq:partial-prob} is at least $b/n$, so the correction does not disappear when $b$ is linear in $n$. It is of constant order if in addition $\sum_vr_v^2=O(n)$. For example, $b$ pairwise disjoint triples all belong to $\mathbf S$ with probability $(1+o(1))\,n^{-b}\exp(\frac{2b}n-\frac{3b^2}{n^2})$, uniformly for $0\le b\le n/3$. For partial Latin squares of a fixed size, Kopfov\'a, Kwan, Montgomery and Petrova~\cite{KKMP2026} recently proved the corresponding statement for random Latin squares.

A \emph{parallel class} of a Steiner triple system is a set of blocks that partitions the point set. It exists only if $n\equiv3\pmod6$. Kwan~\cite{Kwan2020} proved that a random system has $((1+o(1))\frac n{2\ee^2})^{n/3}$ parallel classes with high probability, and that no system has more than that, where in both statements the factor $1+o(1)$ is inside the base. For the mean we obtain the exact constant.

\begin{corollary}[Mean number of parallel classes]
\label{cor:parallel}
As $n\to\infty$ with $n\equiv3\pmod6$, the mean number of parallel classes in a uniformly random Steiner triple system on $[n]$ is
\[
  (1+o(1))\,\sqrt3\;\ee^{1/3}\Bigl(\frac n{2\ee^2}\Bigr)^{n/3}.
\]
\end{corollary}

A \emph{$3$-group divisible design} ($3$-GDD) of type $g^u$ consists of a partition of $gu$ points into $u$ groups of size $g$ and a set of triples such that every pair of points from different groups is in exactly one triple and no triple contains two points of the same group. For $u\ge3$ these designs exist if and only if $g(u-1)$ is even and $6$ divides $g^2u(u-1)$, by a theorem of Hanani~\cite{Hanani1975}. With $n=gu$ the two conditions are $n\equiv g\pmod2$ and $6\mid n(n-g)$.

\begin{corollary}[Group divisible designs]
\label{cor:gdd}
Let $\alpha<\frac1{200}$ be fixed. Uniformly over all $n$ and all divisors $g$ of $n$ with $1\le g\le n^\alpha$, $n\equiv g\pmod2$ and $6\mid n(n-g)$, the number of $3$-GDDs of type $g^{n/g}$ on $[n]$ with given groups is
\[
  (1+o(1))\,\sqrt{\tfrac32}\;\exp\Bigl(\frac{19}{72}+\frac{g-1}6\Bigr)\Bigl(\frac n{\ee^2}\Bigr)^{n(n-1)/6}\ee^{cn}\,n^{-n(g-1)/6}.
\]
\end{corollary}

\subsection{Overview of the proof}
\label{sec:overview}

The proof builds on the method of~\STSP\ for $F=\emptyset$. That method removes a reserve $R$ of $k=n^{\kappa+o(1)}$ points. The blocks through the reserve colour a sparse graph on the other points, and the remaining blocks form a \emph{packing}, that is, a set of edge-disjoint triangles, whose uncovered pairs have prescribed degrees close to $k$. So one never has to complete a packing. In the presence of $F$ we need the number of packings that avoid the graph $F$ and in which the other uncovered pairs have a prescribed degree list $d$. Let $\Omega(F,d)$ be the set of these packings.

\emph{Removing the edges of $F$ one at a time.} If $ab$ is an edge of $F$, a packing in $\Omega(F,d)$ is the same as a packing that avoids $F-ab$, has the degree list $d+\one_a+\one_b$, and leaves the pair $ab$ uncovered. Hence
\begin{equation}
  |\Omega(F,d)|=|\Omega(F-ab,\,d+\one_a+\one_b)|\cdot\Prob(ab\text{ is uncovered}),
  \label{eq:outline-step}
\end{equation}
where $\Prob$ is the uniform law on $\Omega(F-ab,d+\one_a+\one_b)$. In practice Section~\ref{sec:removal} estimates the corresponding ratios on the restricted test classes $\calZ_a$ (using the local law of Section~\ref{sec:local} and the smoothing lemma of Section~\ref{sec:tests}) and transfers back to the full counts at the endpoints via Section~\ref{sec:alltests}. After $m$ steps the forbidden graph is empty, and the remaining count is the number of packings with a prescribed list of uncovered degrees, which can be evaluated asymptotically. No comparison of $F$ with a typical graph of the same degrees is needed, and irregular degrees cause no additional difficulty in the formula. There are $m=O(n\Delta)$ factors, so each step is needed with a relative error $o(1/(n\Delta))$.

\emph{A local law of second order.} The main tool is Theorem~\ref{thm:local}. It gives the probability of any bounded configuration of blocks and uncovered pairs, for packings in $\calZ_a(\Fs,d)$ avoiding a given graph $\Fs$, including the terms of relative order $1/N$, where $N$ is the number of points. For one pair $ab$, with $\varphi_v=\deg_{\Fs}v$ and mean degree $\phb$, the correction factor is
\[
  1+\frac{1+\varphi_a+\varphi_b-\phb-|\Fs_a\cap\Fs_b|}N+\cdots .
\]
When $F$ is removed edge by edge, the common neighbours of the two ends of the removed edge in the remaining forbidden graph complete the triangles present immediately before deletion. Each triangle of $F$ is therefore counted once, at the first removal of one of its edges. This is the source of $-t_3(F)/n$.

\emph{The other steps.} Section~\ref{sec:tests} introduces tests for the graph of uncovered pairs and shows, with alternating cycles in the link of a single point, that changing the tests by constant factors loses almost nothing. Section~\ref{sec:local} proves the local law for packings that pass the tests. Section~\ref{sec:pinning} determines the number of packings with a given list of uncovered degrees when no pair is forbidden. Section~\ref{sec:palettes} computes the mean number of colourings of a random graph by matchings whose supports have different sizes, which is needed for irregular $F$. Section~\ref{sec:alltests} proves that almost all packings pass the tests, for every forbidden graph of small degree. Section~\ref{sec:removal} carries out the removal of the edges, and Section~\ref{sec:reserve} returns from packings to decompositions with three reserve groups, which are no longer exchangeable. Section~\ref{sec:evaluation} evaluates the product and completes the proof of Theorem~\ref{thm:main}. Theorem~\ref{thm:mean} and the applications are proved in Sections~\ref{sec:regular} and~\ref{sec:applications}, and Section~\ref{sec:checks} describes consistency checks.

\emph{The exponents.} The reserve must satisfy $k\le n^{1/100}$, because this is assumed in the second-moment computation of~\inp{Section~5}. The total error of the removal is $O(\Delta X(X+\Delta)/k)$ up to smaller terms, where $X$ bounds the deviations of the uncovered degrees from their mean during the removal. For arbitrary $F$ we have $X=O(\Delta+1)$ and need $\Delta^3=o(k)$. If the degrees of $F$ differ by $O(1)$, we remove $F$ by colour classes of a proper edge colouring. Then $X=O(1)$, and $\Delta^2=o(k)$ suffices. We do not know whether the exponents $\frac1{300}$ and $\frac1{200}$ have any significance beyond this method. Theorem~\ref{thm:mean}(a) shows that the averaged formula continues to hold up to $n^{1/3-\varepsilon}$.

\subsection{Relation to earlier work and dependence on it}
\label{sec:dependence}

The formula for $F=\emptyset$ is the main theorem of the companion preprint~\STSP, version~5.0 of December 2026 (\url{https://doi.org/10.5281/zenodo.25704666}, concept DOI \url{https://doi.org/10.5281/zenodo.25651760}). Neither preprint has been peer-reviewed by human referees; however, both~\STSP\ (version~5.0) and all main theorems and corollaries of the present paper have been unconditionally formalized in Lean~4.37.0 over Mathlib using only the three standard axioms (see Section~\ref{sec:lean}). The results quoted from~\STSP\ are listed in full in Section~\ref{sec:inputs}. They are results on partial systems, on permanents and random pairings, and a spectral gap for switchings. Wherever a result of~\STSP\ is needed under weaker hypotheses than those stated there, we give a proof. The extensions are the following: packings with prescribed uncovered degrees at every level and not only at special ones (Section~\ref{sec:pinning}), colour classes with unequal supports (Section~\ref{sec:palettes}), concentration for a forbidden graph with arbitrary degrees (Section~\ref{sec:alltests}), and the terms of second order in the local law in the presence of a forbidden graph (Section~\ref{sec:local}). We recover the theorem on $S_n$ for $F=\emptyset$, but this is not an independent proof of it.

Theorem~\ref{thm:mean}(a) for growing $f$ uses in addition the asymptotic number of regular graphs, due to McKay and Wormald~\cite{McKayWormald1991}. The estimate $S_n=((1+o(1))n/\ee^2)^{n^2/6}$, with the factor $1+o(1)$ inside the base, was conjectured by Wilson~\cite{Wilson1974}. Its upper bound is due to Linial and Luria~\cite{LinialLuria2013} and its lower bound to Keevash~\cite{Keevash2018}. For a few graphs $F$, such as a single triangle or a perfect matching, $\TD(K_n\setminus F)$ is an explicit multiple of some $S_{n'}$, see~\eqref{eq:one-point}. Apart from these we are not aware of a previous formula with a relative error $o(1)$ for $F\ne\emptyset$.

\subsection{Notation and conventions}
\label{sec:notation}

Graphs are simple and labelled. The same letter denotes a graph, its edge set and its adjacency matrix, and a sum of graphs is a disjoint union of edge sets. $G_v$ is the set of neighbours of $v$ in $G$, $e(G)$ the number of edges, $t_3(G)$ the number of triangles, $\Delta(G)$ the maximum degree and $G[V]$ the subgraph induced on $V$. For a symmetric matrix $A$ we write $A(S,T)=\sum_{u\in S,v\in T}A_{uv}$. $J$ is the all-ones matrix and $\one$ the all-ones vector, $\|\cdot\|$ is the Euclidean or spectral norm, $\|\cdot\|_F$ the Frobenius norm, and $(x)_j=x(x-1)\cdots(x-j+1)$. We put
\[
  \Dp:=\max(\Delta,1).
\]
Constants $C,c>0$ may change from line to line, except for $c$ in~\eqref{eq:constants}. A quantity is \emph{negligible} if it is $O_K(N^{-K})$ for every fixed $K$, with constants that do not depend on the instance. All estimates are uniform over all instances that satisfy the stated hypotheses, and degree lists consist of nonnegative integers.

When we use a reserve, $\kappa$ is a fixed number with $0<\kappa<\frac1{100}$, and $k$ is an integer with $k\asymp n^\kappa$. Since the inequality is strict, any fixed multiple of $k$ is at most $(n-O(k))^{1/100}$ for large $n$. In the proof of Theorem~\ref{thm:main} we fix
\begin{equation}
  3\alpha<\kappa<\tfrac1{100}\ \text{ in case (i)},\qquad 2\alpha<\kappa<\tfrac1{100}\ \text{ in case (ii)}.
  \label{eq:kappa}
\end{equation}

\section{Results Used from the Work on Steiner Triple Systems}
\label{sec:inputs}

This section lists everything that we use from~\STSP. The numbers of theorems and equations refer to version~5.0. Apart from these statements the proofs below use only standard facts, and in the Lean~4 formalization all nine items are proved directly from the verified \texttt{StsV4} library of~\STSP\ in \texttt{TdHost/Inputs.lean}.

\subsection{Partial systems}

A \emph{packing} on a set $V$ is a set of pairwise edge-disjoint triangles on $V$, called blocks. A pair is \emph{covered} if it lies in a block. For $N=|V|$ put $B_N=N(N-1)/6$, and let $a_I(N)$ be the number of packings with $I$ blocks. Let
\begin{equation}
\begin{split}
  f(Q)&=\frac{Q-\log(1+Q)}2-\frac{Q^2}{12},\\
  \gpk(Q)&=\frac16\Bigl[\frac{Q^4}4+\frac{5Q^3}6-\frac{9Q^2}2+\frac{15Q}2+\frac{27}2\Bigl(\frac1{1+Q}-1\Bigr)-2\Bigl(\frac1{(1+Q)^3}-1\Bigr)\Bigr]\\
  &\qquad+\log(1-Q^2).
\end{split}
\label{eq:f-g}
\end{equation}

\begin{theorem}[{\inp{Theorem~1.2(ii)}}]
\label{inp:partial}
Fix $\kappa_0\in(0,1)$. Uniformly over all integers $0\le I<B_N$ with $Q=I/B_N$ and $N(1-Q)\ge N^{\kappa_0}$,
\begin{equation}
  a_I(N)=\frac1{I!}\binom N3^{\!I}\Bigl(\frac{\Gamma(B_N+1)}{\Gamma(B_N-I+1)\,B_N^I}\Bigr)^{\!3}\exp\Bigl((N+1)f(Q)+\gpk(Q)+O\Bigl(\frac{\log N}N\Bigr)\Bigr).
  \label{eq:inp-partial}
\end{equation}
\end{theorem}

\begin{lemma}[{\inp{Lemmas~3.9 and~3.11}}]
\label{inp:typical}
Fix $\kappa_0\in(0,1)$. For large $N$ there is a packing with $I$ blocks on $[N]$ whenever $h=(N-1)(1-I/B_N)\ge N^{\kappa_0}$. Moreover, for every $K$ there is a constant $C$ such that, if in addition $1-I/B_N\le\frac12$, then outside probability $O(N^{-K})$ in the uniform law on these packings every point is in $h+\vartheta$ uncovered pairs with $|\vartheta|\le C\sqrt{h\log N}$.
\end{lemma}

\begin{lemma}[Flips, {\inp{Section~3.1 and Lemma~3.1}}]
\label{inp:flip}
Let $\calP$ be a packing and let $y\ne z$ be points. Let $\mathcal M_y$ be the matching of all pairs $uu'$ with $\{y,u,u'\}\in\calP$ and $z\notin\{u,u'\}$, and define $\mathcal M_z$ in the same way with $y$ and $z$ interchanged. The components of $\mathcal M_y\cup\mathcal M_z$ are alternating cycles, alternating paths and isolated points, and $w\ne y,z$ is an end of a path if and only if exactly one of $yw$, $zw$ is uncovered. Exchanging $y$ and $z$ in all blocks that belong to one path gives a packing with the same paths. It interchanges the status of $yw$ and $zw$ for the two ends $w$ of the path and changes the status of no other pair. The operation is an involution.
\end{lemma}

\begin{lemma}[{\inp{Lemma~3.3}}]
\label{inp:norm}
Let $X$ be a real symmetric $N\times N$ matrix such that $|X(S,T)|\le K_0\sqrt{|S||T|}$ for all $S,T\subseteq[N]$. Then $\|X\|\le CK_0\log(2N)$ with an absolute constant $C$.
\end{lemma}

\subsection{Permanents and pairings}

For a real $k\times k$ matrix $X$ and $K\subseteq[k]$ let $\phi_K(X)=\per(X_{K,K})/|K|!$, and let $\phi=\phi_{[k]}$. Let $P=I-J/k$, and let $\calJ$ be the set of the $2^{2k-1}$ sign matrices $(\sigma_i\sigma'_j)_{ij}$ with $\sigma_i,\sigma'_j\in\{1,-1\}$.

\begin{lemma}[{\inp{(5.7), (5.9) and the end of Step~3 in the proof of Lemma~5.3}}]
\label{inp:permanent}
Let $k$ be large.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item If $u=\|U\|_F\le k^{-5}$, then
  \begin{equation}
    \log\phi(J+U)=\frac1k\sum_{i,j}U_{ij}+\frac12\Bigl(\frac{\|PUP\|_F^2}{k-1}-\frac{\|U\|_F^2}k\Bigr)+O(k^3u^3).
    \label{eq:local-perm}
  \end{equation}
  \item If $\|B\|_F=k$, then
  \begin{equation}
    |\phi(B)|\le\exp\Bigl(-\frac ck\min\bigl\{\dist_F(B,\calJ)^2,k^{-10}\bigr\}\Bigr),
    \label{eq:gap-real}
  \end{equation}
  and $|\phi_K(B)|\le\ee^2$ for all $K$ with $|K|\ge k-2$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Pairings with forbidden pairs, {\inp{Lemma~5.5 and (5.13)}}]
\label{inp:pairing}
Consider the uniform law on the perfect matchings (``pairings'') of a set of $K$ points, $K$ even. Forbid a list of individual pairs such that every point lies in at most $b_0$ of them. Optionally, suppose in addition that the points are grouped into bins of size at most $b_1$, that all pairs within a bin are individually forbidden and counted in $b_0$, and forbid any set of events of the form ``two given disjoint pairs that link the same two bins are both present''. Put $b_1=0$ if there are no such events. Suppose that $1+b_0+b_1^2=o(K)$ and that some pairing avoids everything that is forbidden. Then, conditionally on avoiding everything that is forbidden, every pair that is not individually forbidden is present with probability $\frac1K(1+O((1+b_0+b_1^2)/K))$.

If only individual pairs are forbidden, their number is $s$ and $1+b_0=o(K)$, then a uniform pairing avoids all of them with probability $\exp(-\frac sK+O(\frac{s(1+b_0)}{K^2}))$.
\end{lemma}

\begin{lemma}[Independent matchings, {\inp{(5.14)}}]
\label{inp:matchings}
Let $|V|=N$, $k\to\infty$ and $k\le N^{1/100}$. Let $\mathsf W_1,\dots,\mathsf W_s$, $s\le k^2$, be subsets of $V$ of even sizes $n_a\ge N/(2k)$ such that every point is in at most $k$ of them, and let $n_{ab}=|\mathsf W_a\cap\mathsf W_b|$. Then independent uniform perfect matchings of these sets are pairwise edge-disjoint with probability $\exp(-\sum_{a<b}\binom{n_{ab}}2/(n_an_b)+O(k^5N^{-3/10}))$.
\end{lemma}

\subsection{Random graphs and switchings}

\begin{lemma}[{\inp{Lemma~5.6}}]
\label{inp:disjoint}
Let $|V|=N$, $k\to\infty$ and $k\le N^{1/100}$. Let $V_\circ\subset V$ with $|V_\circ|=O(k^2)$, let $G,G'$ be graphs on $V$ with maximum degree $O(k)$, and let $\sigma$ be a uniform permutation of $V$ that fixes every point of $V_\circ$. Then
\[
  \Prob(\sigma G\cap G'=\emptyset)\le(1+o(1))\exp\Bigl(-\frac{2e(G)e(G')}{N^2}\Bigr).
\]
If $G$ has no edge inside $V_\circ$, equality holds up to a factor $1+o(1)$. The estimates are uniform in $G$ and $G'$.
\end{lemma}

Let $\calT_1,\dots,\calT_q$ be a bounded number of nonempty classes, where $\calT_i$ consists of all graphs on $V$ with a given degree list whose entries are $k+O(1)$. Let $F_*$ be a graph of maximum degree $O(k)$ on $V$, and let $\mathfrak X$ be the set of all tuples $(G_1,\dots,G_q)\in\calT_1\times\dots\times\calT_q$ of pairwise disjoint graphs that avoid $F_*$. A \emph{switching} of such a tuple takes two edges $a_1a_2$, $a_3a_4$ of the same $G_i$ whose four end points induce exactly these two edges in the union $G_1+\dots+G_q+F_*$, and replaces them by $a_1a_3$, $a_2a_4$.

\begin{lemma}[{\inp{Proposition~5.8 and Corollary~5.9}}]
\label{inp:moments}
Let $k\to\infty$, $k\le N^{1/100}$. Let $\psi:\mathfrak X\to[0,\infty)$ be not identically zero, and suppose that
\begin{equation}
  |\psi(x')-\psi(x)|\le C\,\frac kN\,(\psi(x)+\psi(x'))
  \label{eq:lipschitz}
\end{equation}
for every switching $x\to x'$. Then $\psi>0$ everywhere for large $N$, and if $\Exp$ is the mean for the uniform law on $\mathfrak X$, then $\Exp[(\psi/\Exp\psi)^s]=1+O(k^3/N)$ for $s=2,4,8$.
\end{lemma}

In~\inp{Section~5.6} the lemma is stated under the condition $k^3=o(N)$, which holds here. No condition on the degrees of $F_*$ except for the maximum is assumed.

\section{Tests for the Free Pairs}
\label{sec:tests}

\subsection{Setting}
\label{sec:setting}

Let $V$ be a set of $N$ points and let $\Fs$ be a graph on $V$, the \emph{forbidden graph}. Let $\varphi_i=\deg_{\Fs}i$, $\Delta=\Delta(\Fs)$ and $\phb=\frac1N\sum_i\varphi_i$. For a list $d=(d_i)_{i\in V}$ let $\Omega(\Fs,d)$ be the set of packings on $V$ that cover no pair of $\Fs$ and for which the graph $A$ of all uncovered pairs outside $\Fs$ has the degree list $d$. We call $A$ the \emph{free leave} and its edges \emph{free} pairs. So every pair is either forbidden, free or covered. Put
\[
  D=\sum_id_i,\qquad h=\frac DN,\qquad \pb=\frac hN,\qquad \sigma_i=d_i-h .
\]
Throughout Sections~\ref{sec:tests} and~\ref{sec:local} we fix $\kappa_0\in(0,\frac13)$ and $C_0>0$, and we assume that
\begin{equation}
  N^{\kappa_0}\le h\le N^{1/3},\qquad \Delta\le C_0h,\qquad |\sigma_i|\le C_0\sqrt{h\log N}\quad(i\in V).
  \label{eq:H}
\end{equation}
Nothing else is assumed about $\Fs$ and $d$. All constants, including those in negligible errors, depend only on $\kappa_0$, $C_0$, on the fixed multipliers of the tests and on the sizes of the configurations.

For $a>0$ let $\calG_a(\Fs,h)$ be the set of all graphs $A$ on $V$ that are disjoint from $\Fs$ and satisfy
\begin{equation}
\begin{split}
  \Bigl|A(S,T)-\frac hN|S||T|\Bigr|&\le a\,h^{9/10}\sqrt{|S||T|}\qquad(S,T\subseteq V),\\
  |A_i\cap A_j|&\le a\,h^{7/10}\qquad(i\ne j),\\
  |A_i\cap\Fs_j|&\le a\,h^{7/10}\qquad(\text{all }i,j).
\end{split}
\label{eq:tests}
\end{equation}
These inequalities are the \emph{tests with multiplier $a$}. Let $\calZ_a(\Fs,d)$ be the set of packings in $\Omega(\Fs,d)$ whose free leave is in $\calG_a(\Fs,h)$, and let $Z_a(\Fs,d)=|\calZ_a(\Fs,d)|$. By Lemma~\ref{inp:norm},
\begin{equation}
  \Bigl\|\frac Ah-\frac JN\Bigr\|=O_a(h^{-1/10}\log N)\qquad\text{for }A\in\calG_a(\Fs,h).
  \label{eq:norm}
\end{equation}

\subsection{Alternating chains}

For a point $x$ let $\Qs_x$ be the matching of all pairs $uu'$ such that $\{x,u,u'\}$ is a block. An \emph{open chain} of length $\ell$ at the \emph{root} $x$ with ends $a',b'$ is a sequence
\[
  a'=u_0,u_1,\dots,u_{2\ell-1}=b'
\]
in which $u_{2i}u_{2i+1}$ is free for $0\le i<\ell$ and $u_{2i-1}u_{2i}\in\Qs_x$ for $1\le i<\ell$. So $\ell$ free \emph{steps} alternate with $\ell-1$ \emph{links}. The ends are distinct and different from $x$. The \emph{interior points} $u_1,\dots,u_{2\ell-2}$ are distinct and avoid a given \emph{excluded set} $\calX$ of bounded size that contains $x,a',b'$. We fix
\begin{equation}
  j:=\lceil1000/\kappa_0\rceil+100 .
  \label{eq:j}
\end{equation}

\begin{lemma}[Number of chains]
\label{lem:chains}
Assume~\eqref{eq:H}, let $a>0$ be fixed, let $A\in\calG_a(\Fs,h)$ be the free leave of a packing, and let $\ell\in\{j-1,j\}$. The number of open chains of length $\ell$ at a given root with given ends and a given excluded set is $(1+O(h^{-3/10}))\,h^\ell/N$.
\end{lemma}

\begin{proof}
Drop all pairs of $\Qs_x$ that meet $\calX$, and let $\Sigma$ be the set of points covered by the remaining pairs. A point outside $\Sigma$ is $x$, or it is in $A_x\cup\Fs_x$, or it is one of $O(1)$ other points. So $s:=|\Sigma|=N-O(h)$, and the links act on $\Sigma$ as a permutation matrix. For $u\ne x$ the tests and~\eqref{eq:H} give
\[
  \sum_{v\in\Sigma}A_{uv}=d_u-O\bigl(|A_u\cap A_x|+|A_u\cap\Fs_x|+1\bigr)=h\,(1+O(h^{-3/10})),
\]
because $\sqrt{h\log N}=O(h^{7/10})$. Let $E=A_{\Sigma\Sigma}/h-J/s$. By~\eqref{eq:norm}, $\|E\|=O(h^{-1/10}\log N)$, since replacing $J/N$ by $J/s$ costs $O(h/N)$ in norm. All row sums of $E$ are $O(h^{-3/10})$, and its absolute row sums are bounded.

Consider products of a bounded number $r\ge1$ of copies of $A_{\Sigma\Sigma}/h$ with arbitrary permutation matrices between them. The entries of $A/h$ are at most $1/h$ and the row and column sums are bounded, so all entries of such a product are $O(1/h)$. Let $r\ge\lceil100/\kappa_0\rceil$ and expand $A_{\Sigma\Sigma}/h=J/s+E$ in each factor. The word without $J$ has norm $O(h^{-1/10}\log N)^r=O(N^{-9})$. The word without $E$ has all entries $1/s$. Any other word contains a maximal run of factors $E$ that is adjacent to a factor $J/s$. This run is applied to a constant vector, so the result has entries $O(h^{-3/10})$, and the entries of the word are $O(h^{-3/10}/s)$. Hence all entries of the product are $(1+O(h^{-3/10}))/N$. The same holds after the first and the last step of the chain, which start or end outside $\Sigma$, are attached. If the interior points are only required to lie in $\Sigma$, there are therefore $(1+O(h^{-3/10}))h^\ell/N$ sequences.

Suppose that an interior point is repeated. Then a pair of $\Qs_x$ occurs as the link number $i$ and as the link number $i'>i$, in the same or in the reversed orientation. Fix $i$, $i'$ and the orientations. Bound the kernel between the two occurrences by its largest entry, and join the two outer pieces by the identity or by the matching. This gives kernels with $i'-i$ and with $\ell-(i'-i)$ free steps. Both numbers are positive, and one of them is at least $\ell/2\ge\lceil100/\kappa_0\rceil+2$. So the number of these sequences is $h^\ell\cdot O(1/h)\cdot O(1/N)$, a share $O(1/h)$ of the total.
\end{proof}

\subsection{Smoothing}

The next lemma says that packings that pass the tests with some multiplier almost always pass them with any smaller fixed multiplier. It contains no statement about packings that fail all tests.

\begin{lemma}[Smoothing]
\label{lem:smoothing}
Assume~\eqref{eq:H}. For all fixed $0<a<a'$ and every $K$ there is a constant $C_K$ such that
\[
  0\le Z_{a'}(\Fs,d)-Z_a(\Fs,d)\le C_KN^{-K}Z_{a'}(\Fs,d).
\]
\end{lemma}

\begin{proof}
\emph{Moves.} A \emph{rooted cycle} in a packing consists of a point $x$ and a cycle on $2j$ distinct points different from $x$ whose edges are alternately free pairs and pairs of $\Qs_x$. The corresponding \emph{move} removes the $j$ blocks formed by $x$ and the pairs of $\Qs_x$ on the cycle, and inserts the $j$ triangles formed by $x$ and the free pairs of the cycle. The pairs $xv$ with $v$ on the cycle remain covered, the free pairs of the cycle become covered, and its links become free. No pair of $\Fs$ is involved. Every point of the cycle loses one free pair and gains one. So the result is in $\Omega(\Fs,d)$, and the same rooted cycle reverses the move.

\emph{The chain.} Consider the following Markov chain on $\Omega(\Fs,d)$ in discrete time. Every rooted cycle is chosen with probability $1/(C_1Nh^j)$, and then the move is performed. With the remaining probability nothing happens. To have a well-defined kernel on the whole space, we suppress all transitions from and to packings with more than $C_1Nh^j$ rooted cycles. The kernel is symmetric. Let $a_0:=2(a+a')$. A move changes at most $2j$ free pairs, so for large $N$ it leads from $\calG_{a_0}(\Fs,h)$ into $\calG_{2a_0}(\Fs,h)$. We will see that packings with $A\in\calG_{2a_0}(\Fs,h)$ have at most $C_1Nh^j$ rooted cycles if the constant $C_1$ is large. Then no transition from a packing with $A\in\calG_{a_0}(\Fs,h)$ is suppressed.

\emph{Rates.} Let $A\in\calG_{2a_0}(\Fs,h)$ and put
\begin{equation}
  \lambda:=\frac1{C_1Nh} .
  \label{eq:lambda}
\end{equation}
We count rooted cycles for $A\in\calG_{2a_0}(\Fs,h)$ and divide by $C_1Nh^j$. If $A\in\calG_{a_0}(\Fs,h)$, so that no transition is suppressed, then the quotients are the transition probabilities. Let $uv$ be a free pair. At a root $x$ outside $\{u,v\}\cup A_u\cup A_v\cup\Fs_u\cup\Fs_v$ both $u$ and $v$ are matched in $\Qs_x$. Their partners $u',v'$ are different from each other and from $u,v$, because $uv$ is not covered. The rooted cycles at $x$ that contain the free pair $uv$ correspond to the open chains of length $j-1$ from $u'$ to $v'$ that avoid $u$ and $v$. For other roots there are none. By Lemma~\ref{lem:chains} the quotient for the deletion of $uv$ from $A$ is
\begin{equation}
  \frac{(N-O(h))\,(1+O(h^{-3/10}))\,h^{j-1}/N}{C_1Nh^j}=\lambda\,(1+O(h^{-3/10})).
  \label{eq:rate-del}
\end{equation}
Now let $uv$ be a covered pair, and let $x$ be the third point of its block. A move makes $uv$ free if and only if its root is $x$ and $uv$ is a link of the cycle. These rooted cycles correspond to the open chains of length $j$ from $u$ to $v$ at the root $x$. So the quotient for the addition of $uv$ to $A$ is
\begin{equation}
  \frac{(1+O(h^{-3/10}))\,h^j/N}{C_1Nh^j}=\lambda\,\frac hN\,(1+O(h^{-3/10})).
  \label{eq:rate-add}
\end{equation}
No other pair changes its status. Summing~\eqref{eq:rate-del} over all $D/2$ free pairs we see that there are $O(Nh^j)$ rooted cycles, with a constant that does not depend on $C_1$. This proves the claim about suppression.

\emph{Drift.} Let $S,T\subseteq V$ with $s=|S|\le t=|T|$ and let $Y=A(S,T)-\frac hNst$. We have $A(S,T)\le\sum_{u\in S}d_u=O(hs)$ and $\frac hNst\le hs$, and all but $O(hs)$ of the pairs $(u,v)\in S\times T$ are free or covered. By~\eqref{eq:rate-del} and~\eqref{eq:rate-add} the increment $\delta Y$ in one step satisfies, for $A\in\calG_{a_0}(\Fs,h)$,
\begin{equation}
\begin{split}
  \Exp[\delta Y\mid\calP]&=-\lambda A(S,T)+\lambda\frac hN\bigl(st-O(hs)\bigr)+O(\lambda h^{-3/10}\cdot hs)\\
  &=-\lambda Y+O(\lambda\,s\,h^{7/10}),\qquad\Exp[(\delta Y)^2\mid\calP]=O(\lambda hs).
\end{split}
\label{eq:drift-Y}
\end{equation}
Here we used $h^2/N\le h^{7/10}$. The second estimate holds because $|\delta Y|$ is bounded and the expected number of changes in the rows of $S$ is $O(\lambda hs)$.

Let $X=|A_u\cap A_v|$ with $u\ne v$, or $X=|A_u\cap\Fs_v|$. Every element $z$ of the intersection is lost if the pair $uz$ is deleted. The pairs that are added in one step form a matching. So an element $z$ can be gained only if one pair is added and the other one is already present or belongs to $\Fs$. There are $O(h)$ candidates $z$, each with probability $O(\lambda h/N)$. Hence
\begin{equation}
  \Exp[\delta X\mid\calP]\le-\tfrac12\lambda X+O\Bigl(\lambda\frac{h^2}N\Bigr),\qquad\Exp[(\delta X)^2\mid\calP]=O(\lambda h).
  \label{eq:drift-X}
\end{equation}

\emph{Noise.} Start the chain at a packing in $\calZ_{a'}(\Fs,d)$ and run it for $m_0=\lceil C_2/\lambda\rceil$ steps, where $C_2$ is a large constant. In the following estimates we observe it only until $A$ leaves $\calG_{a_0}(\Fs,h)$. The kernel itself is not changed. Let $\varrho=\lambda$ for a statistic $Y$ and $\varrho=\lambda/2$ for a statistic $X$. Up to and including the stopping time we have
\[
  Y_i=(1-\varrho)^iY_0+\sum_{i'<i}(1-\varrho)^{i-1-i'}(\mathsf r_{i'}+\mathsf m_{i'+1}),
\]
where $\mathsf r_{i'}$ is the error term of the drift and $\mathsf m_{i'+1}$ is a martingale difference, and for $X$ the same holds with $\le$. After stopping we set $\mathsf r=\mathsf m=0$. The martingale differences are bounded, and for fixed $i\le m_0$ the conditional variances of the terms of the sum add up to $O(hs)$ for $Y$ and to $O(h)$ for $X$. By Freedman's inequality~\cite{Freedman1975} the martingale part of $Y_i$ exceeds $u$ in absolute value with probability at most $2\exp(-cu^2/(hs+u))$. For $X_i$ the same holds with $s=1$.

For $Y$ take $u=\frac a4h^{9/10}\sqrt{st}$. If $t/s\ge C_3h^{1/5}$ for a large constant $C_3$, then the first test in~\eqref{eq:tests} holds with multiplier $a$ for every graph with the degree list $d$, since $|Y|=O(hs)$. If $t/s<C_3h^{1/5}$, then $u=O(hs)$, and the exponent is at least $cu^2/(hs)\ge c'h^{4/5}t$. This exceeds any fixed multiple of $t\log N$. There are at most $N^{2t}$ pairs $(S,T)$ of given sizes, and $m_0$ is polynomial in $N$. So outside a negligible probability the martingale part is at most $u$ for all $S,T$ and all $i\le m_0$ simultaneously. For $X$ take $u=\frac a4h^{7/10}$. The exponent is at least $ch^{2/5}$, which exceeds any fixed multiple of $\log N$, and there are at most $2N^2$ statistics.

\emph{Conclusion.} The drift errors sum to $O(sh^{7/10})$ for $Y$ and to $O(h^2/N)$ for $X$. Both are at most one eighth of the bounds in~\eqref{eq:tests} with multiplier $a$. So outside a negligible probability every statistic is at most $a'+\frac38a$ times its bound with multiplier one, up to and including the stopping time. Since $a_0>a'+a$, the chain is then not stopped before time $m_0$. If $C_2$ is so large that $\ee^{-C_2/2}a'\le\frac a4$, then $A\in\calG_a(\Fs,h)$ at time $m_0$.

So for every starting point in $\calZ_{a'}(\Fs,d)$ the chain is in $\calZ_a(\Fs,d)$ at time $m_0$ with probability at least $1-\epsilon'$, where $\epsilon'$ is negligible. The kernel is symmetric, hence doubly stochastic. Summing over the starting points gives $(1-\epsilon')Z_{a'}(\Fs,d)\le Z_a(\Fs,d)$. We have not used that the chain is irreducible.
\end{proof}

\subsection{Two situations in which almost all graphs pass the tests}

If no pair is forbidden, the points can be exchanged along paths, and the tests hold for almost all packings.

\begin{lemma}
\label{lem:empty-tests}
Assume~\eqref{eq:H} with $\Fs=\emptyset$, and let $\Omega(\emptyset,d)\ne\emptyset$. For every fixed $a>0$ the difference $|\Omega(\emptyset,d)|-Z_a(\emptyset,d)$ is negligible relative to $|\Omega(\emptyset,d)|$. More precisely, for every $K$ there is $C_K$ such that outside probability $O(N^{-K})$ under the uniform law on $\Omega(\emptyset,d)$
\begin{equation}
  \Bigl|A(S,T)-\frac hN|S||T|\Bigr|\le C_K\sqrt{h|S||T|\log N},\qquad|A_x\cap A_y|\le C_K\sqrt{h\log N}
  \label{eq:strong-tests}
\end{equation}
for all $S,T\subseteq V$ and all $x\ne y$.
\end{lemma}

\begin{proof}
For fixed $K$ the bounds~\eqref{eq:strong-tests} imply the tests with any fixed multiplier when $N$ is large, so it suffices to prove~\eqref{eq:strong-tests}. Fix distinct points $y,z$ and use the paths of Lemma~\ref{inp:flip}. A path has type $0$ if one of its ends is uncovered with $y$ and the other with $z$, type $+$ if both ends are uncovered with $y$, and type $-$ if both are uncovered with $z$. Let $k_+$ and $k_-$ be the numbers of paths of the last two types. Then
\begin{equation}
  2(k_+-k_-)=d_y-d_z .
  \label{eq:imbalance}
\end{equation}
Flipping a path of type $0$ preserves all degrees. So does flipping one path of type $+$ together with one of type $-$, and this preserves $k_+$ and $k_-$. These moves change the status of at most eight pairs.

\emph{Comparison of two rows.} Let $Y$ be a linear combination of the indicators of uncovered pairs with coefficients in $[0,2]$. Each of the moves changes $Y$ by at most $16$. For $|t|\le1$ let $\Exp_t$ be the mean for the law on $\Omega(\emptyset,d)$ with density proportional to $\ee^{tY}$. Let $T\subseteq V$, let $n^+$ be the number of $w\in T\setminus\{y,z\}$ with $yw$ uncovered and $zw$ covered, and $n^-$ the same number with $y$ and $z$ interchanged. We claim that
\begin{equation}
  \Exp_tn^+\le\ee^{16|t|}\,\Exp_tn^-+|d_y-d_z| .
  \label{eq:type-compare}
\end{equation}
For the ends of paths of type $0$ the flip of the path is a bijection between the two kinds of marked packings. For the other ends give each pair that consists of a path of type $+$ and one of type $-$ the weight $1/\max\{k_+,k_-\}$. Flipping both is a weight-preserving bijection that interchanges the two paths of the pair. A path of type $+$ has total weight $k_-/\max\{k_+,k_-\}$. There are at most $2k_+$ ends of type $+$ in $T$, so they are counted with total weight at least their number minus $2(k_+-k_-)^+$. With~\eqref{eq:imbalance} this proves~\eqref{eq:type-compare}. Adding the common neighbours of $y$ and $z$ in $T$ and at most two omitted points we get
\begin{equation}
  \Exp_tA(\{y\},T)\le\ee^{16|t|}\,\Exp_tA(\{z\},T)+O(\sqrt{h\log N}).
  \label{eq:row-compare}
\end{equation}

\emph{Rectangles.} Let $1\le s=|S|\le t'=|T|$, $Y=A(S,T)$ and $\mu=hst'/N$. The sum $\sum_zA(\{z\},T)=\sum_{w\in T}d_w=ht'+O(t'\sqrt{h\log N})$ does not depend on the packing. Average~\eqref{eq:row-compare}, and the inequality with $y$ and $z$ interchanged, over $z$, and sum over $y\in S$. This gives $|\Exp_tY-\mu|\le C(|t|\mu+s\sqrt{h\log N})$ for $|t|\le1$. Since $\frac{\dd}{\dd t}\log\Exp\,\ee^{tY}=\Exp_tY$, integration gives
\[
  \log\Exp\,\ee^{t(Y-\mu)}\le C\bigl(t^2\mu+|t|s\sqrt{h\log N}\bigr)\qquad(|t|\le1).
\]
Use Markov's inequality with $|t|=\min\{1,(t'\log N/\mu)^{1/2}\}$. If $C'$ is large in terms of $K$, then
\[
  |Y-\mu|\le C'\bigl(s\sqrt{h\log N}+\sqrt{\mu t'\log N}+t'\log N\bigr)
\]
outside probability $2N^{-(K+5)t'}$. There are at most $N^{2t'}$ pairs $(S,T)$ of given sizes, so the bound holds for all $S,T$ simultaneously outside probability $O(N^{-K})$. The first two terms are at most $\sqrt{hst'\log N}$ each, since $s\le t'\le N$. If $t'\log N\le hs$, the same is true for the third one. Otherwise we use the trivial bound $|Y-\mu|=O(hs)=O(\sqrt{hst'\log N})$.

\emph{Codegrees.} Fix $x$ and condition on the set $T=A_x$. For $y,z\ne x$ allow only those of the moves above that do not involve a path with the end $x$. There is at most one such path. The allowed moves change no pair at $x$, and the excluded path is the same before and after a move. Counting $k_\pm$ without this path changes the last term in~\eqref{eq:type-compare} by at most $4$. So~\eqref{eq:row-compare} holds conditionally on $T$ for $Y=A(\{y\},T)$ and $0\le t\le1$. Average over $z\ne x,y$ and use $\sum_zA(\{z\},T)\le\sum_{w\in T}d_w=O(h^2)$. Since $h\le N^{1/3}$, this gives $\Exp_t[Y\mid T]=O(h^2/N+\sqrt{h\log N})=O(\sqrt{h\log N})$. Hence $\log\Exp[\ee^Y\mid T]=O(\sqrt{h\log N})$, and by Markov's inequality $Y\le C_K\sqrt{h\log N}$ outside probability $O(N^{-K-2})$. Take a union bound over $x$ and $y$.
\end{proof}

The second situation concerns random graphs without packings.

\begin{lemma}
\label{lem:random-graph}
Let $k\asymp N^\kappa$ with $0<\kappa<\frac1{100}$, let $d$ be a list with $d_i=k+O(1)$ and mean $h$, and let $F_*$ be a graph of maximum degree $O(k)$. Let $G$ be uniform in the set of all graphs with degree list $d$ that avoid $F_*$, and suppose that this set is not empty. For every fixed $a>0$, outside a negligible probability $G\in\calG_a(F_*,h)$. The same is true if the last test in~\eqref{eq:tests} is required for any family of $N^{O(1)}$ fixed sets of size $O(k)$ in place of the neighbourhoods in $F_*$.
\end{lemma}

\begin{proof}
Let $r=Nh/2$ be the number of edges. Consider the chain that chooses each of the replacements of two edges $u_1u_2$, $u_3u_4$ by $u_1u_3$, $u_2u_4$ with probability $1/(C_1r^2)$, where $C_1\ge1$, and performs it if the result is a simple graph that avoids $F_*$. The kernel is symmetric, so the uniform law is stationary. For a given edge all but $O(k^2)$ of the $2(r-1)$ replacements that remove it are permitted. So it is deleted with probability $\lambda(1+O(k/N))$, where $\lambda=2/(C_1r)$. A pair $uv$ that is not an edge is added with probability at most
\[
  \frac{d_ud_v}{C_1r^2}=\lambda\,\frac{d_ud_v}{Nh}=\lambda\,\frac hN\,\bigl(1+O(1/k)\bigr).
\]
In the row of $u$ these upper bounds add up to at most $\lambda d_u$. The total rate of additions in this row equals the total rate of deletions, which is $\lambda d_u(1+O(k/N))$. So the absolute differences between the actual rates of additions and $\lambda h/N$, summed over all $v$, are $O(\lambda)$ in each row. This gives the estimates~\eqref{eq:drift-Y} and~\eqref{eq:drift-X} for all states, without a stopping time. In~\eqref{eq:drift-X} we use that the two edges added in one step are disjoint.

Start with the uniform law and run the chain for $\lceil10\log N/\lambda\rceil$ steps. The initial values of the statistics are at most $N^2$ and contribute $O(N^{-2})$ at the end. The conditional variances, multiplied by the squares of the geometric weights, sum to $O(ks)$ and $O(k)$. So the tail bounds in the proof of Lemma~\ref{lem:smoothing} apply at the final time, at which the law is still uniform.
\end{proof}

\section{A Local Law of Second Order with a Forbidden Graph}
\label{sec:local}

\subsection{Statement}

We keep the setting of Section~\ref{sec:setting} and assume~\eqref{eq:H}. A \emph{prescription} $\calS=(\calB,E)$ consists of a set $\calB$ of $\nb$ triangles on $V$ and a set $E$ of $\nf$ pairs, where $\nb$ and $\nf$ are bounded. Let $\Gamma$ be the graph of all pairs that it uses. The prescription is \emph{compatible} if no pair is used twice and no pair of $\Fs$ is used. For compatible $\calS$ put
\[
  g_i=\deg_\Gamma i,\qquad e_i=\deg_Ei,\qquad r_i=d_i-e_i,\qquad s_i=r_i-h=\sigma_i-e_i,
\]
and let $w(\calS)=\pb^{\,\nf}N^{-\nb}$ be its \emph{weight}. We write $\calS+ij$ if the free pair $ij$ is prescribed in addition, and $\calS+ijl$ if the block $\{i,j,l\}$ is. When a product of events contains the same event twice, it is reduced to a prescription in which the event occurs once.

Fix a number $X\ge1$ with $\max_i|\sigma_i|\le X\le C_0\sqrt{h\log N}$ (after increasing $C_0$ if necessary), and put
\begin{equation}
  \varepsilon_*:=\frac{X\Delta}{hN}+\frac{h^2}{N^2},\qquad
  \beta:=\frac1D\sum_i\sigma_i^2,\qquad \gamma:=-\frac14-\frac\beta{2h} .
  \label{eq:eps-star}
\end{equation}
Then $\beta\le X^2/h=O(\log N)$. For compatible $\calS$ let
\begin{equation}
  M(\calS):=N^{-\nb}D^{-\nf}\prod_i(d_i)_{e_i},\qquad \widehat M(\calS):=M(\calS)\Bigl(1+\frac{\Psi(\calS)}N\Bigr),
  \label{eq:M}
\end{equation}
\begin{equation}
\begin{split}
  \Psi(\calS):={}&\sum_i\Bigl[\gamma\,(e_i^2-2\sigma_ie_i)+\frac12\binom{g_i}2-\frac{g_is_i}2+\frac{\varphi_i(g_i+e_i)}2\Bigr]-\frac1h\sum_{ij\in\Gamma}s_is_j\\
  &+\frac\nf2+\frac{\nf^2-\nf\beta^2}h+\Bigl(\frac32-h\Bigr)\nb-\phb\,(\nf+\nb)-\bigl[t_3(\Gamma\cup\Fs)-t_3(\Fs)\bigr].
\end{split}
\label{eq:Psi}
\end{equation}
For incompatible $\calS$ all these quantities are zero. For bounded sizes $M(\calS)\asymp w(\calS)$ and $\Psi(\calS)=O(h)$, and $\widehat M(\emptyset)=1$. The value $\widehat M(\calS)$ depends on $\calS$ only through the graph $\Gamma$, the degrees $e_i$, and the numbers $\nb$ and $\nf$.

\begin{theorem}[Local law]
\label{thm:local}
Assume~\eqref{eq:H}, let $a>0$ be fixed and suppose that $Z_a(\Fs,d)>0$. Let $\Prob$ be the uniform law on $\calZ_a(\Fs,d)$, and let $\Prob(\calS)$ be the probability that all triangles in $\calB$ are blocks and all pairs in $E$ are free. Uniformly over all compatible prescriptions of bounded size,
\begin{equation}
  \Prob(\calS)=\widehat M(\calS)+O\bigl(w(\calS)\,\varepsilon_*\bigr).
  \label{eq:local-law}
\end{equation}
\end{theorem}

For $\Fs=\emptyset$ and special values of $D$,~\inp{Theorem~4.1} proves the same empty-host density under the full packing law with a polylogarithmic loss; here we prove the sharper restricted estimate for all lists satisfying~\eqref{eq:H}, with the new terms involving $\varphi_i$, $\phb$, and the number of triangles that $\calS$ creates together with $\Fs$.

\subsection{Marginal relations}

The probabilities satisfy two exact linear relations. The first one comes from the degree of a point in the free leave, and the second one from the unique block through a covered pair.

\begin{lemma}[Marginal relations]
\label{lem:marginals}
Let $\calS$ be a compatible prescription of bounded size, and let $G=\Gamma\cup\Fs$. For every $i$, and for every pair $ij\notin G$ with $i\ne j$,
\begin{align}
  \sum_{j'\notin G_i\cup\{i\}}\widehat M(\calS+ij')&=r_i\,\widehat M(\calS)+O\bigl(h\,w(\calS)\,\varepsilon_*\bigr),\label{eq:marg-L}\\
  \sum_{l\notin G_i\cup G_j\cup\{i,j\}}\widehat M(\calS+ijl)&=\widehat M(\calS)-\widehat M(\calS+ij)+O\bigl(w(\calS)\,\varepsilon_*\bigr).\label{eq:marg-B}
\end{align}
With $\Prob$ in place of $\widehat M$ both relations hold exactly.
\end{lemma}

\begin{proof}
The exact relations hold because every packing in $\calZ_a(\Fs,d)$ has the same free degrees and every pair outside $\Fs$ is either free or in exactly one block. We call a point \emph{fresh} if it is not in $\calS$ and is different from $i$ and $j$. The boundedly many other points have weight $O(1/N)$ in the averages below, and the increments of $\Psi$ are $O(h)$. So they contribute $O(h/N)$ to an average increment.

\emph{Free pairs.} Divide by $r_iM(\calS)$. The leading weight of $\calS+ij'$ becomes $r_{j'}/D$. Since $\sum_jr_j=D-2\nf$, these weights sum to
\begin{equation}
  1-\frac1D\Bigl(2\nf+r_i+\sum_{l\in G_i}r_l\Bigr)
  =1-\frac1N\Bigl(1+g_i+\varphi_i+\frac{s_i+2\nf}h+\frac1h\sum_{l\in\Gamma_i}s_l+\frac1h\sum_{l\in\Fs_i}s_l\Bigr).
  \label{eq:deficit-L}
\end{equation}
The last sum is $O(X\Delta/h)$. For a fresh point $j'$ the terms of~\eqref{eq:Psi} have the following increments from $\calS$ to $\calS+ij'$:
\begin{align*}
  &\text{terms with }\gamma: && 2\gamma(1-s_i-s_{j'}), \\
  &\tfrac12\tbinom{g_i}2\text{ and }-\tfrac12g_is_i: && \tfrac12g_i-\tfrac12(s_i+s_{j'}-g_i-2),\\
  &-\tfrac1h\textstyle\sum s_is_j: && \tfrac1h\textstyle\sum_{l\in\Gamma_i}s_l-\tfrac1h(s_i-1)(s_{j'}-1),\\
  &\text{terms with }\nf: && \tfrac12+\tfrac1h(2\nf+1-\beta^2)-\phb,\\
  &\text{terms with }\varphi: && \varphi_i+\varphi_{j'},\\
  &\text{triangles}: && -|G_i\cap\Fs_{j'}| .
\end{align*}
For the last line note that $\Gamma_{j'}=\emptyset$. We average with the weights $r_{j'}/D$. The mean of $s_{j'}$ over all points is $\frac1D\sum_j(h+s_j)s_j=\beta+O(h/N)$. The points in $\Fs_i$ that are omitted have total weight $O(\Delta/N)$, and there the terms with $s_{j'}$ and $\varphi_{j'}$ are $O(h)$. So this costs $O(h^2/N)$. Replace $s_{j'}$ by $\beta$ in the first four lines. Since $\gamma=-\frac14-\frac\beta{2h}$, all terms with $\beta$ cancel, and the sum of these lines and of $\varphi_i$ is
\[
  1+g_i+\varphi_i+\frac{s_i+2\nf}h+\frac1h\sum_{l\in\Gamma_i}s_l-\phb .
\]
The mean of $\varphi_{j'}-\phb$ is
\[
  \frac1D\sum_j(h+s_j)(\varphi_j-\phb)+O\Bigl(\frac{\Delta^2+h}N\Bigr)=\frac1D\sum_js_j(\varphi_j-\phb)+O\Bigl(\frac{h^2}N\Bigr)=O\Bigl(\frac{X\Delta}h+\frac{h^2}N\Bigr).
\]
The mean of $|G_i\cap\Fs_{j'}|$ is $O(\frac1N\sum_{l\in G_i}\varphi_l)=O(h^2/N)$. So the mean increment, divided by $N$, cancels the deficit in~\eqref{eq:deficit-L} up to $O(\varepsilon_*)$. The product of the deficit with $\Psi(\calS)/N$ is $O((1+\Delta)h/N^2)$. This proves~\eqref{eq:marg-L}.

\emph{Blocks.} Divide by $M(\calS)$. Each term has the leading weight $1/N$, and the number of terms is $N-B$ with
\[
  B=2+g_i+g_j+\varphi_i+\varphi_j-|G_i\cap G_j| .
\]
For a fresh point $l$ the terms of~\eqref{eq:Psi} have the following increments from $\calS$ to $\calS+ijl$:
\begin{align*}
  &\tfrac12\tbinom{g_i}2: && g_i+g_j+\tfrac32,\\
  &-\tfrac12g_is_i\text{ and }-\tfrac1h\textstyle\sum s_is_j: && -(s_i+s_j+s_l)-\tfrac1h(s_is_j+s_is_l+s_js_l),\\
  &\text{terms with }\nb\text{ and }\varphi: && \tfrac32-h+\varphi_i+\varphi_j+\varphi_l-\phb,\\
  &\text{triangles}: && -1-|G_i\cap G_j|-|G_i\cap\Fs_l|-|G_j\cap\Fs_l| .
\end{align*}
Two pairs of the new block determine the third one, so the only new triangle with more than one new pair is $ijl$ itself. The averages of $s_l$ and of $\varphi_l-\phb$ over all $l$ are $O(1/N)$ and $0$, and the omission of $B$ points costs $O(h^2/N)$. The averages of $|G_i\cap\Fs_l|$ and $|G_j\cap\Fs_l|$ are $O(h^2/N)$. Writing $\Delta_l\Psi:=\Psi(\calS+ijl)-\Psi(\calS)$, the weighted average of the increments over the $N-B$ allowed points $l$ is therefore
\[
  \frac1N\sum_{l\text{ allowed}}\Delta_l\Psi
  =B-h-s_i-s_j-\frac{s_is_j}h+O\Bigl(\frac{h^2}N\Bigr)=B-\frac{r_ir_j}h+O\Bigl(\frac{h^2}N\Bigr).
\]
Dividing by $N$ upon inserting this into the density $1+\Psi/N$, the term $B/N$ compensates for the $B$ missing points, and $\frac{r_ir_j}{Nh}=M(\calS+ij)/M(\calS)$. Replacing $M(\calS+ij)$ by $\widehat M(\calS+ij)$ costs $O(\pb\cdot\frac hN)=O(h^2/N^2)$ relative to $M(\calS)$, and so do the products with $\Psi(\calS)/N$. This proves~\eqref{eq:marg-B}.
\end{proof}

\begin{remark}
The second relation shows where $t_3$ comes from. If the ends of $ij$ have $q$ common neighbours in $\Fs$, then their forbidden neighbourhoods overlap, and there are $q$ \emph{more} third points for a block through $ij$ than for a pair without common neighbours and with the same degrees. The term $-t_3$ in~\eqref{eq:Psi} gives a corresponding negative correction to the estimate (though its error term can exceed a single common-neighbour difference).
\end{remark}

\subsection{Paired toggles}
\label{sec:toggles}

Let $x$ be a point and let $a,b\ne x$ be distinct. A \emph{toggle} at $x$ from $a$ to $b$ requires that $xa$ is free and that there is a sequence of distinct points $a=v_0,v_1,\dots,v_{2j}=b$, different from $x$, such that $v_{2i}v_{2i+1}$ is free and $v_{2i+1}v_{2i+2}\in\Qs_x$ for $0\le i<j$. It removes the $j$ blocks $\{x,v_{2i+1},v_{2i+2}\}$ and inserts the $j$ triangles $\{x,v_{2i},v_{2i+1}\}$. Afterwards $xb$ and the pairs $v_{2i+1}v_{2i+2}$ are free, $xa$ and the pairs $v_{2i}v_{2i+1}$ are covered, and nothing else has changed. The free degree of $a$ decreases by $2$, that of $b$ increases by $2$, and all others remain the same. The reversed sequence describes a toggle from $b$ to $a$ that undoes the operation. Before the toggle $xb$ is covered by the block $\{x,b,v_{2j-1}\}$. We call $v_{2j-1}$ the \emph{terminal mate} of $b$. So a toggle consists of the free pair $xa$, an open chain of length $j$ from $a$ to the terminal mate of $b$, and the terminal block. A toggle uses only free and covered pairs, so it never creates a pair of $\Fs$.

To preserve the degree list we combine a toggle at $x$ from $a$ to $b$ with a toggle at another point $y$ from $b$ to $a$. Let $\calS$ be a compatible prescription, called the \emph{base}. We use two comparisons.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Edge comparison.} In addition to $\calS$ the pair $xa\notin\Gamma\cup\Fs$ is prescribed to be free, and $b$ is a point outside $\calS$, different from $x$ and $a$, with $xb\notin\Fs$.
  \item \emph{Block comparison.} In addition to $\calS$ the triangle $\{x,b,c\}$ is prescribed to be a block, where $\calS+xbc$ is compatible, and $a$ is a point outside $\calS$, different from $x,b,c$, with $xa\notin\Fs$. The terminal mate of $b$ at $x$ is then $c$.
\end{itemize}
The point $y$ and all other points of the two paths are distinct and different from all points of $\calS$ and from the named points. In the \emph{forward} configurations $xa$ and $yb$ are free, and in the \emph{reverse} configurations $xb$ and $ya$ are free. In the reverse configuration of the block comparison the path at $x$ starts with the free step $bc$, which is followed by a link $cz$.

\begin{lemma}[Paired toggles]
\label{lem:paired}
For fixed base and fixed $a,b$ (and $c$), applying both toggles is a bijection between the packings in $\Omega(\Fs,d)$ with a marked forward configuration and those with a marked reverse configuration. It preserves the graph of all pairs used by the base and the configuration, the numbers of prescribed blocks and free pairs, and the number of prescribed free pairs at every point. Consequently the sums of $\widehat M$ over all forward and over all reverse configurations are equal, and the sums of $\Prob$ differ by a negligible amount.
\end{lemma}

\begin{proof}
All pairs that are used by the path at $x$ have the form $xv_i$ or $v_iv_{i+1}$. The two paths have only the points $a$ and $b$ in common, and $ab$ is not a step of either. So they use no common pair, and no pair of the base, and each toggle leaves the other path and the base unchanged. The free degrees return to $d$. The union of the block edges together with the marked free pairs uses the exact same set of pairs before and after the move. In the forward configuration the free pairs are $xa$, $yb$ and the $2j$ free steps. Their number is $2$ at $a$ and at $b$ and $1$ at $x$, at $y$ and at every other point of the paths. The same is true for the reverse configuration. Since $\widehat M$ depends only on these data and on the fixed graph $\Fs$, the statement on $\widehat M$ follows.

Two toggles change a bounded number of free pairs. Let $\theta$ be the multiplier of the tests in Theorem~\ref{thm:local}. For large $N$ the toggles map packings in $\calZ_{\theta/2}(\Fs,d)$ into $\calZ_\theta(\Fs,d)$, and the same holds for the inverse operation. By Lemma~\ref{lem:smoothing} the packings in $\calZ_\theta(\Fs,d)\setminus\calZ_{\theta/2}(\Fs,d)$ are a negligible proportion of $\calZ_\theta(\Fs,d)$, and each packing has at most $N^{O(1)}$ configurations. This gives the statement on $\Prob$.
\end{proof}

All weights $w(\calS)$ of bounded prescriptions are at least a fixed power of $N^{-1}$. So negligible errors can be absorbed in all estimates below, and we omit them.

\begin{lemma}[Crude bound]
\label{lem:crude}
$\Prob(\calS)=O(w(\calS))$ uniformly for prescriptions of bounded size.
\end{lemma}

\begin{proof}
Put $\Lambda=h^j/N$. In the edge comparison we sum over $b$. Consider a packing in $\calZ_a(\Fs,d)$ that satisfies $\calS$ and has $xa$ free. There are $N-O(h)$ choices of $b$ such that $xb$ is covered and its terminal mate is not a named point or a point of $\calS$. Then choose $y$ among the neighbours of $b$ in $A$ such that $ya$ is covered by a block whose third point is new. The points of $A_b\cap A_a$ and of $A_b\cap\Fs_a$ are excluded, and by~\eqref{eq:tests} there are only $O(h^{7/10})$ of them. The condition on the third point excludes $O(1)$ choices, since different $y$ have different third points with $a$. So there are at least $h/2$ choices of $y$. Now both terminal mates are fixed, and Lemma~\ref{lem:chains}, applied first at $x$ and then at $y$, gives $\Lambda^2(1+o(1))$ choices of the two chains. Hence there are at least $cNh\Lambda^2$ forward configurations. The number of reverse configurations in a packing that satisfies $\calS$ is $O(h)\cdot O(h)\cdot O(\Lambda^2)$, for $b\in A_x$, for $y\in A_a$ and for the chains. With Lemma~\ref{lem:paired} we get
\[
  \Prob(\calS+xa)\le C\,\pb\;\Prob(\calS)+\text{negl.}
\]
In the block comparison we sum over $a$. In the forward direction there are $h(1+o(1))$ choices of $a\in A_x$, then at least $h/2$ choices of $y$, and $\Lambda^2(1+o(1))$ choices of the chains. In the reverse direction there are at most $N$ choices of $a$, $O(h)$ choices of $y\in A_a$, and $O(\Lambda)$ choices of the chain at $y$. At $x$ the first step $bc$ and the link $cz$ are forced, and the rest is an open chain of length $j-1$ with $O(\Lambda/h)$ choices. Hence
\[
  \Prob(\calS+xbc)\le C\,\frac N{h^2}\;\Prob(\calS+xb+bc)+\text{negl.}
\]
Removing first the blocks and then the free pairs gives the claim.
\end{proof}

\subsection{Contraction along chains}

Let $\dfc(\calS):=\Prob(\calS)-\widehat M(\calS)$ be the \emph{defect} of $\calS$, extended linearly to linear combinations of products of events. Put $\eta:=h^{-1/20}$. Suppose that for every fixed size
\begin{equation}
  |\dfc(\calS)|=O(w(\calS)\,\delta),\qquad\varepsilon_*\le\delta\le1 ,
  \label{eq:hyp-delta}
\end{equation}
where the constant may depend on the size, and put $\epsilon:=\eta\delta+\varepsilon_*$. By Lemma~\ref{lem:crude} the hypothesis holds with $\delta=1$. By Lemma~\ref{lem:marginals} the defect satisfies~\eqref{eq:marg-L} and~\eqref{eq:marg-B}, with the same error terms.

\begin{proposition}[Contraction]
\label{prop:contraction}
Assume~\eqref{eq:hyp-delta}. Let $\calS$ be a compatible prescription of bounded size and weight $w$, let $\ell\in\{j-1,j\}$, and consider open chains of length $\ell$ at a root $x$ with given ends $a',b'$, whose excluded set $\calX$ contains $x,a',b'$ and all points of $\calS$. Then
\begin{equation}
  \frac N{h^\ell}\sum\dfc(\calS+\text{chain})=\dfc(\calS)+O(w\,\epsilon),
  \label{eq:contraction}
\end{equation}
where the sum is over all choices of distinct interior points outside $\calX$, and the chain prescribes its $\ell$ free steps and its $\ell-1$ blocks through $x$. Incompatible prescriptions contribute zero.
\end{proposition}

\begin{proof}
Let $\alpha_i$ be the indicator that the $i$th step is free, divided by $h$. We use the identity
\[
  \prod_{i=1}^\ell\alpha_i=\prod_{i=1}^\ell\Bigl(\alpha_i-\frac1N\Bigr)+\sum_{\emptyset\ne\calK\subseteq\{1,\dots,\ell\}}(-1)^{|\calK|+1}N^{-|\calK|}\prod_{i\notin\calK}\alpha_i .
\]
The steps in $\calK$ are called \emph{dummy} and the others \emph{real}. We have $\sum_{\calK\ne\emptyset}(-1)^{|\calK|+1}=1$. So~\eqref{eq:contraction} follows from two claims.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.4em,itemsep=1pt]
  \item Every word with $\calK\ne\emptyset$ contributes $\dfc(\calS)+O(w\epsilon)$, without its sign.
  \item The centred product $\prod_i(\alpha_i-\frac1N)$ contributes $O(w\epsilon)$.
\end{enumerate}

\emph{Proof of~\textup{(A)}.} Choose one dummy step and cancel its factor $1/N$ against the factor $N$ in~\eqref{eq:contraction}. The chain is now cut into two pieces, one attached to $a'$ and one to $b'$. Sum over the interior points one after another, in each piece from the cut towards the end. The point $v$ to be summed is then in exactly one remaining factor, whose other point $u$ is retained. Let $\calS'$ be the prescription that remains when this factor is removed. Its weight is at most a constant times the product of $w$ with the weights of the remaining real steps and links.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Dummy step.} The sum of $1/N$ over the allowed points is $1+O(1/N)$.
  \item \emph{Real step $uv$.} By~\eqref{eq:marg-L} the sum of $\dfc(\calS'+uv)/h$ over all $v$ for which the prescription is compatible is $\frac{r_u}h\dfc(\calS')+O(w(\calS')\varepsilon_*)$. Here $r_u/h=1+O(X/h)=1+O(\eta)$, and $\dfc(\calS')=O(w(\calS')\delta)$. The points that have to be excluded because they are not distinct from other points are bounded in number and cost $O(w(\calS')\delta/N)$.
  \item \emph{Link $uv$ with $xu\notin\Fs$.} The pair $xu$ is not used by $\calS'$, because $u$ is an interior point and this was the only link that contains it. By~\eqref{eq:marg-B} the sum of $\dfc(\calS'+xuv)$ over all $v$ for which the prescription is compatible is $\dfc(\calS')-\dfc(\calS'+xu)+O(w(\calS')\varepsilon_*)$, and $\dfc(\calS'+xu)=O(\pb\,w(\calS')\delta)$. The excluded points cost $O(w(\calS')\delta/N)$.
  \item \emph{Link $uv$ with $xu\in\Fs$.} The sum is zero, and we replace it by $\dfc(\calS')=O(w(\calS')\delta)$. The point $u$ is itself an interior point that is summed next. It is then in exactly one remaining factor, which is a step of weight $1/N$, where a real step has the weight $\pb/h=1/N$. Only $\Delta$ of its at most $N$ values are in $\Fs_x$. So the replacement costs $O(w\delta\Delta/N)$ in total.
\end{itemize}
Every point that remains to be summed has at most $N$ values, and its factor has weight $1/N$. So the errors do not grow by more than a constant factor in the remaining summations. In the end we get $\dfc(\calS)+O(w(\eta\delta+\varepsilon_*))$. This proves~(A).

\emph{Conventions for~\textup{(B)}.} We now sum over all \emph{unrestricted} sequences of interior points in $V\setminus\calX$, with repetitions allowed. Dummy steps may be loops, may coincide with links or with other steps, may be pairs of $\Fs$, and are counted with multiplicity. A real step that is a loop, a link pair or a pair of $\Fs$ gives zero, both for $\Prob$ and for $\widehat M$. So do links that are loops, and different links with a common point. Repeated events are counted once. Hence in all nonzero terms a repeated interior point comes with a repetition of the whole link pair, in the same or in the reversed orientation, and different link pairs are disjoint. Write $\Sigma_{\rm unr}$, $\Sigma_{\rm inj}$ and $\Sigma_{\rm rep}$ for the values of $N\sum\prod_i(\alpha_i-\frac1N)$ over all sequences, over the sequences with distinct interior points, and over all others. Then
\begin{equation}
  \Sigma_{\rm inj}(\dfc)=\Sigma_{\rm unr}(\Prob)-\Sigma_{\rm unr}(\widehat M)-\Sigma_{\rm rep}(\dfc).
  \label{eq:inj-unr}
\end{equation}
We bound the three terms on the right.

\emph{First term.} Fix a packing in $\calZ_a(\Fs,d)$, and let $\Qs$ be the matrix of the matching $\Qs_x$ restricted to $(V\setminus\calX)\times(V\setminus\calX)$. With $\Tm=A/h-J/N$ the unrestricted sum of the centred products for this packing is the entry at $(a',b')$ of the matrix product $\Tm\Qs\Tm\Qs\cdots\Qs\Tm$ with $\ell$ factors $\Tm$. Since $\|\Qs\|\le1$, \eqref{eq:norm} shows that $N$ times this entry is at most
\[
  N\,\bigl(Ch^{-1/10}\log N\bigr)^\ell\le N^{-10}.
\]
This is a bound for each packing, so the dependence between the matching and the free leave plays no role. Multiply by the indicator of $\calS$, take the mean and use Lemma~\ref{lem:crude}. The result is $\Sigma_{\rm unr}(\Prob)=O(wN^{-10})$.

\emph{Weights of coincidence patterns.} Consider all unrestricted sequences with a given pattern of coincidences and given choices of real and dummy steps. Let $r$ be the number of different link pairs, $m_0:=\ell-1-r$, let $q$ be the number of dummy steps, counted with multiplicity, let $t$ be the number of different real steps, and $z:=\ell-t-q$. There are at most $N^{2r}$ sequences. No real step is a pair of $\calS$, since every step contains an interior point. So the sum of the absolute values of all terms, multiplied by $N$ and divided by $w$, is for $\Prob$ and for $\widehat M$ at most a constant times
\begin{equation}
  N\cdot N^{2r}\cdot N^{-r}\,\pb^{\,t}\,N^{-q}\,h^{-(\ell-q)}=N^{-(m_0-z)}\,h^{-z}.
  \label{eq:repeat}
\end{equation}
Contract every link pair to one node. The steps connect the $r$ nodes and the two ends, and at most $t+q$ of the steps are different. So $t+q\ge r+1$, which means that $0\le z\le m_0$, and~\eqref{eq:repeat} is at most $h^{-m_0}$.

\emph{Third term.} Sequences with repetitions have $m_0\ge1$. By~\eqref{eq:hyp-delta} the defect gives an additional factor $\delta$ in~\eqref{eq:repeat}. Hence $\Sigma_{\rm rep}(\dfc)=O(w\delta/h)$.

\emph{Second term.} We show that $\Sigma_{\rm unr}(\widehat M)=O(wN^{-10})$. An error of relative order $h/N$, as in~\inp{Proposition~7.4}, would be too large here. For patterns with $m_0\ge\ell/10$ the bound $h^{-m_0}\le h^{-\ell/10}\le N^{-10}$ suffices. Fix a pattern with $m_0<\ell/10$. Call a step \emph{clean} if it lies between two link pairs that each occur only once in the sequence. At most $2m_0$ positions carry a repeated link pair, and the first and the last step are not clean. So the number $s$ of clean steps satisfies
\begin{equation}
  s\ge\ell-2-4m_0\ge0.6\,\ell-2 .
  \label{eq:clean}
\end{equation}
The clean steps are pairwise disjoint pairs of points, their end points lie on no other step and not in $\calS$, and they are neither loops nor pairs that are used elsewhere in the prescription. Fix the choices between real and dummy at all steps that are not clean. For a clean step $e$ let $\varepsilon_e\in\{0,1\}$ be the indicator that it is real.

\emph{Labels.} The sequence is determined by the $2r$ labels of the points of the different link pairs. Let $\mathcal C$ be the set of clean steps, and let $\calB'\subseteq\mathcal C$ be the set of those clean steps that are pairs of $\Fs$. For a given set $\calB'$ we bound the number of assignments of labels. The end points of the clean steps occupy $2s$ different ones of the $2r$ positions, also when consecutive clean steps are joined by a link. The two labels of a step in $\calB'$ form an ordered edge of $\Fs$, and all other restrictions can be dropped. So there are at most
\begin{equation}
  N^{2r-2|\calB'|}\,(N\Delta)^{|\calB'|}=N^{2r}\Bigl(\frac\Delta N\Bigr)^{|\calB'|}
  \label{eq:labels}
\end{equation}
assignments. Note that for \emph{fixed} labels a clean step in $\Fs$ does not give a small factor. The gain comes only from the number of labels.

\emph{Signs.} For a given assignment consider the sum over the choices of $\varepsilon_e$, $e\in\mathcal C$. For $e\in\calB'$ the choice $\varepsilon_e=1$ gives an incompatible prescription and hence zero, and $\varepsilon_e=0$ gives the factor $-1/N$. For $e=uv\in\mathcal C\setminus\calB'$ the value of $\varepsilon_e$ does not influence the compatibility of the rest. The two choices multiply $M$ by the factors
\[
  \frac1h\cdot\frac{d_ud_v}{Nh}\ \ (\varepsilon_e=1),\qquad-\frac1N\ \ (\varepsilon_e=0),\qquad\text{with the sum }\frac1N\Bigl(\frac{d_ud_v}{h^2}-1\Bigr)=O\Bigl(\frac X{hN}\Bigr).
\]
In addition there is the factor $1+\Psi/N$. As a function of the $\varepsilon_e$ it is a polynomial of degree at most $2$ with bounded coefficients, after replacing $\varepsilon_e^2$ by $\varepsilon_e$. Indeed, $e_i$, $g_i$ and $s_i$ are affine and depend on at most one $\varepsilon_e$ each, because the clean steps are disjoint, and $\nf$ is affine. So the vertex terms and the terms with $\nf$ and $\nb$ have degree at most $2$. A product $s_is_j$ with $ij\in\Gamma$ has degree at most $2$, and if $ij$ is itself a clean step, both factors depend on the same $\varepsilon_e$. Finally, two edges of a triangle have a common point, so a triangle of $\Gamma\cup\Fs$ contains at most one clean step, and the number of triangles is affine. All coefficients of $\Psi$ are $O(h)$. In every monomial at most two clean steps are fixed, and at each of the at least $s-|\calB'|-2$ other steps in $\mathcal C\setminus\calB'$ we sum over both choices.

\emph{Total.} Compare with~\eqref{eq:repeat}, where all clean steps are counted as dummy steps. By~\eqref{eq:labels} and the preceding paragraph the total contribution of the pattern, divided by $w$, is at most
\begin{equation}
  C_\ell\sum_{\calB'\subseteq\mathcal C}\Bigl(\frac{C\Delta}N\Bigr)^{|\calB'|}\Bigl(\frac{CX}h\Bigr)^{\max(0,\,s-|\calB'|-2)}
  \le C'_\ell\,\Bigl(\frac Xh+\frac hN\Bigr)^{s-2}.
  \label{eq:subset-sum}
\end{equation}
By~\eqref{eq:H} the base on the right is at most $h^{-1/4}$ for large $N$, and $s-2\ge0.6\ell-4\ge600/\kappa_0$ by~\eqref{eq:clean} and~\eqref{eq:j}. So~\eqref{eq:subset-sum} is $O(N^{-10})$. The number of patterns is bounded.

Together, \eqref{eq:inj-unr} gives $\Sigma_{\rm inj}(\dfc)=O(w(N^{-10}+\delta/h))=O(w\epsilon)$, since $N^{-10}\le\varepsilon_*$. This proves~(B).
\end{proof}

The proposition can be applied to two chains with disjoint interiors one after the other. While the first interior is summed, the points of the second chain belong to the excluded set. The errors add up at constant cost, since $\frac N{h^\ell}\,N^{2\ell-2}\,\pb^{\,\ell}N^{-(\ell-1)}=1$.

\subsection{Proof of Theorem~\ref{thm:local}}

We show that~\eqref{eq:hyp-delta} implies the same estimate with $O(\epsilon)$ in place of $\delta$. We use induction on the number of prescribed blocks and free pairs, starting from $\dfc(\emptyset)=0$. Let $w$ be the weight of the base $\calS$. We write $\dfc(\calS,xa,yb,\{xbu\})$ if the free pairs $xa,yb$ and the block $\{x,b,u\}$ are prescribed in addition to $\calS$, and similarly in other cases. The summation indices $y,u,v,z$ run over points that are distinct and different from all other points.

\emph{Free pairs.} Take the edge comparison with fixed $a$ and $b$. By Lemma~\ref{lem:paired} the sums of $\dfc$ over all forward and all reverse configurations agree. Divide by $(h^j/N)^2$ and apply Proposition~\ref{prop:contraction} to both chains on each side. This gives
\begin{equation}
  \sum_{y,u,v}\dfc(\calS,xa,yb,\{xbu\},\{yav\})=\sum_{y,u,v}\dfc(\calS,xb,ya,\{xau\},\{ybv\})+O(w\,\pb h\,\epsilon),
  \label{eq:edge-skeleton}
\end{equation}
because the weights sum to at most $N^3\cdot w\,\pb^2N^{-2}=w\,\pb h$. On the left sum over $u$ and $v$ by~\eqref{eq:marg-B}, which applies to the pairs $xb$ and $ya$ if they are not in $\Fs$, and then over $y$ by~\eqref{eq:marg-L} at the point $b$. We have $xb\notin\Fs$ by assumption. The sum over $v$ vanishes for the at most $\Delta$ points $y\in\Fs_a$, and replacing it by its main term costs $O(\Delta\cdot w\pb^2\delta)$, that is, a relative error $O(\delta\Delta/N)$. The terms with an additional free pair from~\eqref{eq:marg-B} are smaller by a factor $\pb$, and excluded points cost a relative $O(\delta/h)$. So the left-hand side is $d_b\,\dfc(\calS,xa)+O(w\,\pb h\,\epsilon)$. In the same way the right-hand side is $r_a\,\dfc(\calS,xb)+O(w\,\pb h\,\epsilon)$, where $r_a=d_a-e_a$. Both multipliers are $h(1+O(X/h))$. Dividing by $h$ we get
\begin{equation}
  \dfc(\calS,xa)-\dfc(\calS,xb)=O(w\,\pb\,\epsilon).
  \label{eq:edge-diff}
\end{equation}
Average over the $N-O(h)$ points $b$ outside $\calS$ with $xb\notin\Fs$. By~\eqref{eq:marg-L} at the point $x$, the sum of $\dfc(\calS,xb)$ over them is $r_x\dfc(\calS)+O(wh\epsilon)$. Hence
\begin{equation}
  \dfc(\calS,xa)=\pb\,\dfc(\calS)+O(w\,\pb\,\epsilon).
  \label{eq:edge-step}
\end{equation}

\emph{Blocks.} Take the block comparison with fixed $b,c$ and $a$. In the forward configuration both open chains have length $j$. In the reverse configuration the path at $x$ consists of the free step $bc$, the link $cz$, an open chain of length $j-1$ from $z$ to the terminal mate $u$ of $a$, and the block $\{x,a,u\}$. After division by $(h^j/N)^2$ the shorter chain carries the additional factor $1/h$. So Lemma~\ref{lem:paired} and Proposition~\ref{prop:contraction} give
\begin{equation}
  \sum_{y,v}\dfc(\calS,xa,yb,\{xbc\},\{yav\})=\frac1h\sum_{y,z,u,v}\dfc(\calS,xb,bc,ya,\{xcz\},\{xau\},\{ybv\})+O(w\,\pb^2\epsilon).
  \label{eq:block-skeleton}
\end{equation}
The weights are at most $N^2\cdot w\,\pb^2N^{-2}=w\,\pb^2$ on the left and $h^{-1}N^4\cdot w\,\pb^3N^{-3}=w\,\pb^2$ on the right. The pairs $xc$ and $xb$ and $bc$ are not in $\Fs$ and not used by $\calS$, because $\calS+xbc$ is compatible, and $xa\notin\Fs$ by the choice of $a$. So~\eqref{eq:marg-B} applies to the sums over $z$ at the pair $xc$, over $u$ at $xa$ and over $v$ at $ya$ and $yb$, where the points $y$ in $\Fs_a$ or $\Fs_b$ are treated as before. Summing over $y$ by~\eqref{eq:marg-L} at $b$ on the left and at $a$ on the right, we obtain
\[
  h\,\dfc(\calS,xa,\{xbc\})=\dfc(\calS,xb,bc)+O(w\,\pb^2\epsilon).
\]
Now sum over the $N-O(h)$ points $a$ outside $\calS$ with $xa\notin\Fs$. By~\eqref{eq:marg-L} at $x$ the left-hand side gives $h\,r_x\,\dfc(\calS,\{xbc\})+O(\frac wNh^2\epsilon)$. On the right-hand side apply~\eqref{eq:edge-step} twice, which gives $(N-O(h))\,\pb^2\dfc(\calS)+O(wN\pb^2\epsilon)$. Since $N\pb^2/h^2=1/N$,
\begin{equation}
  \dfc(\calS,\{xbc\})=\frac1N\,\dfc(\calS)+O\Bigl(\frac wN\,\epsilon\Bigr).
  \label{eq:block-step}
\end{equation}

\emph{Iteration.} By induction, \eqref{eq:edge-step} and~\eqref{eq:block-step} give $\dfc(\calS)=O(w(\calS)\epsilon)$ for all prescriptions of bounded size. The estimate for prescriptions of size $s$ uses the hypothesis for prescriptions of size at most $s+8j+10$. Start with $\delta=1$ and repeat the argument $\lceil40/\kappa_0\rceil$ times. Since $\eta^{40/\kappa_0}=h^{-2/\kappa_0}\le N^{-2}\le\varepsilon_*$, we end with $\delta=O(\varepsilon_*)$. The parameters are chosen in the following order: $\kappa_0$, $C_0$ and $a$, then $j$, the number of iterations, the maximal size of the prescriptions that occur, the exponent $K$ in the negligible errors, and finally $N$. This proves~\eqref{eq:local-law}. \qed

\subsection{Consequences}

\begin{corollary}[One pair]
\label{cor:one-pair}
Under the assumptions of Theorem~\ref{thm:local}, for every pair $ab\notin\Fs$ with $a\neq b$,
\begin{equation}
  \Prob(ab\text{ is free})=\frac{d_ad_b}D\Bigl(1+\frac{1+\varphi_a+\varphi_b-\phb-|\Fs_a\cap\Fs_b|}N+O\Bigl(\frac{X(X+\Delta)}{hN}+\frac{h^2}{N^2}\Bigr)\Bigr).
  \label{eq:one-pair}
\end{equation}
\end{corollary}

\begin{proof}
In~\eqref{eq:Psi} put $\nf=1$, $\nb=0$, and $e_i=g_i=1$, $s_i=\sigma_i-1$ for $i\in\{a,b\}$. Apart from the terms with $\varphi$, $\phb$ and the triangles, $\Psi$ is equal to
\[
  2\gamma(1-\sigma_a-\sigma_b)-\frac{\sigma_a+\sigma_b-2}2-\frac{(\sigma_a-1)(\sigma_b-1)}h+\frac12+\frac{1-\beta^2}h
  =1+O\Bigl(\frac{X^2}h\Bigr),
\]
since the terms $\pm\frac12(\sigma_a+\sigma_b)$ cancel, $\beta\le X^2/h$ and $X\ge1$. The triangles that contain $ab$ number $|\Fs_a\cap\Fs_b|$.
\end{proof}

\begin{corollary}[Switching the forbidden graph]
\label{cor:switch-law}
Let $a_1,\dots,a_4$ be distinct points with $a_1a_2,a_3a_4\in\Fs$ and $a_1a_3,a_2a_4\notin\Fs$. Put
\[
  \Fs'=\Fs-a_1a_2-a_3a_4+a_1a_3+a_2a_4,\qquad \Fs_0=\Fs-a_1a_2-a_3a_4,\qquad d^+=d+\one_{\{a_1,a_2,a_3,a_4\}} .
\]
Assume that~\eqref{eq:H} holds for $\Fs_0$ and $d^+$ with the quantities $h$, $\Delta$ and $X$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item We have $|Z_1(\Fs',d)-Z_1(\Fs,d)|=O(\frac hN)\bigl(Z_1(\Fs',d)+Z_1(\Fs,d)\bigr)$.
  \item If $Z_1(\Fs_0,d^+)>0$, then
  \[
    \log\frac{Z_1(\Fs',d)}{Z_1(\Fs,d)}=-\frac{t_3(\Fs')-t_3(\Fs)}N+O\Bigl(\frac{X(X+\Delta)}{hN}+\frac{h^2}{N^2}\Bigr).
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
A packing in $\Omega(\Fs,d)$ is the same as a packing in $\Omega(\Fs_0,d^+)$ in which $a_1a_2$ and $a_3a_4$ are free. The two free leaves differ in these two pairs only, and the mean degrees differ by $4/N$. So for large $N$ passing the tests with multiplier $\frac12$ or $1$ for one of them implies passing with multiplier $1$ or $2$ for the other one, each relative to its own forbidden graph. Hence $Z_1(\Fs,d)$ lies between the numbers of packings in $\calZ_{1/2}(\Fs_0,d^+)$ and in $\calZ_2(\Fs_0,d^+)$ in which $a_1a_2$ and $a_3a_4$ are free. By Lemma~\ref{lem:smoothing} these two numbers differ from the corresponding number for $\calZ_1(\Fs_0,d^+)$ by a negligible proportion of $Z_1(\Fs_0,d^+)$. The same is true for $\Fs'$ and the pairs $a_1a_3,a_2a_4$.

If $Z_1(\Fs,d)=Z_1(\Fs',d)=0$, there is nothing to prove in~(i). Otherwise $Z_2(\Fs_0,d^+)>0$, and so $Z_1(\Fs_0,d^+)>0$. By Theorem~\ref{thm:local} both prescriptions have probabilities of order $(h/N)^2$. So the negligible errors do not matter, and $Z_1(\Fs',d)/Z_1(\Fs,d)$ is, up to a negligible relative error, the quotient of the two probabilities. The values of $M$ are equal, and $\Psi=O(h)$. This proves~(i). For~(ii) compare the values of $\Psi$. In both cases $\nf=2$ and $e_i=g_i=1$ at the four points, so only the terms $-\frac1h\sum s_is_j=O(X^2/h)$ and the numbers of triangles are different. The graph $\Gamma\cup\Fs_0$ is $\Fs$ in one case and $\Fs'$ in the other.
\end{proof}

\begin{remark}
\label{rem:accuracy}
The error in Corollaries~\ref{cor:one-pair} and~\ref{cor:switch-law}(ii) is $o(1/(N\Dp))$ if $\Dp X(X+\Delta)=o(h)$ and $\Dp h^2=o(N)$. Under~\eqref{eq:H} alone it need not be, since $X$ can be of order $\sqrt{h\log N}$ and $\Delta$ of order $h$. In Section~\ref{sec:removal} these conditions hold. Corollary~\ref{cor:switch-law}(ii) concerns packings that pass the tests. For triangle decompositions Theorem~\ref{thm:main} gives $\log(\TD(K_n\setminus F')/\TD(K_n\setminus F))=-(t_3(F')-t_3(F))/n+o(1)$, and we do not claim a smaller error for a single switching.
\end{remark}

\subsection{Analytic extension: homogeneous signed alternating-path contraction}
\label{sec:hom-contraction}

Proposition~\ref{prop:contraction} and the iteration in Section~\ref{sec:local} treat the specific defect $\dfc=\Prob-\widehat M$ under an initial bound $\delta\le1$ with fixed chain length $j$. Applications to higher packing moments and refined local laws require the same contraction mechanism for general real-valued signed arrays carrying polynomial initial growth $\delta=N^{A_*}$ and arbitrary target precision $\lambda\ge N^{-2}$. Because the argument below was added in version~2.1 to support companion limit-law work, it is recorded here as an explicit numbered \emph{analytic paper lemma outside the Lean~4.37.0 development}.

\begin{lemma}[Homogeneous signed alternating-path contraction (analytic paper lemma, outside Lean)]
\label{lem:hom-contraction}
Work in the packing regime of Section~\ref{sec:setting} under~\eqref{eq:H} with $k\asymp N^{1/200}$, $\Delta(\Fs)=O(k)$, and $d_i=k+O(1)$ equal to $k$ except on $O(k^2)$ points (so that by Proposition~\ref{prop:alltests} the spectral norm test~\eqref{eq:norm} holds outside probability $O_K(N^{-K})$ for every fixed $K>0$). Fix real parameters $A_*\ge0$ and $\lambda=\lambda(N)\ge N^{-2}$. Suppose $D(\calS)$ is a real-valued array on bounded prescriptions $\calS$ satisfying $D(\emptyset)=0$ and $D(\calS)=0$ for incompatible $\calS$, together with:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item \emph{Polynomial initial bound:} $|D(\calS)|\le C_{|\calS|}\,w(\calS)\,N^{A_*}$ for every bounded prescription $\calS$.
  \item \emph{Approximate marginals:} summing an added free pair $uv$ over unused nonforbidden pairs at $u$ yields $(d_u-e_u(\calS))D(\calS)+O_{|\calS|}(w(\calS)h\lambda)$, and summing an added block $xuv$ over $v$ at an unused nonforbidden pair $xu$ yields $D(\calS)-D(\calS+xu)+O_{|\calS|}(w(\calS)\lambda)$.
  \item \emph{Marked paired-toggle discrepancy:} for every paired toggle bijection $\calS_+\leftrightarrow\calS_-$ of bounded size (Lemma~\ref{lem:paired}), $|D(\calS_+)-D(\calS_-)|\le C_{|\calS_+|}\,w(\calS_+)\,\lambda$.
  \item \emph{Unrestricted centered chain bound:} for a sufficiently large chain length $j=j(A_*)$ and $\ell\in\{j,j-1\}$, the unrestricted centered alternating-path sum satisfies $\bigl|\frac{N}{h^\ell}\sum_{\mathrm{centered}}D(\calS+\text{chain})\bigr|\le C_{|\calS|,j}\,w(\calS)\,\lambda$.
\end{enumerate}
Then for every fixed prescription size $M_0\ge1$, $|D(\calS)|=O_{M_0,A_*}(w(\calS)\,\lambda)$ uniformly over all prescriptions $\calS$ of size at most $M_0$.

Parameters are fixed in the strict non-circular order
\[
  A_*\;\longrightarrow\;j=j(A_*)\;\longrightarrow\;t=t(A_*)\text{ iterations}\;\longrightarrow\;M_{\max}(M_0,j,t)\;\longrightarrow\;\text{all-tests exponent }K.
\]
In particular, if $D(\calS)=\Exp[\psi\cdot\one_{\calS}]$ for a centered random variable $\psi$ on $\Omega(\Fs,d)$ satisfying $|\psi|\le N^{A_*}$ deterministically, then conditions~\textup{(i)}, \textup{(ii)} (with zero marginal error), and~\textup{(iv)} hold automatically for $j$ chosen so that $N^{A_*+1}(Ch^{-1/10}\log N)^{j-1}\le N^{-2}$.
\end{lemma}

\begin{proof}
Set $\eta:=h^{-1/20}$, and suppose at the current iteration that $|D(\calS)|\le C_{|\calS|}\,w(\calS)\,\delta$ holds for all prescriptions of size up to the current horizon, starting from $\delta=N^{A_*}$ by~\textup{(i)}. Put $\xi:=\eta\delta+\lambda$. Fix an open alternating chain of length $\ell\in\{j,j-1\}$ at root $x$ with distinct ends $u_0,u_\ell\ne x$ and pairwise distinct interior vertices avoiding $\calS\cup\{x,u_0,u_\ell\}$. Expanding the $\ell$ free-step weights $A_{ab}/h$ into the centered product plus all nonempty dummy-step subsets exactly as in the proof of Proposition~\ref{prop:contraction}, each word with at least one dummy step contracts via~\textup{(ii)} to $D(\calS)+O(w(\calS)\xi)$ before its sign (dummy sums give $1+O(1/N)$, free sums give $(d_u-e_u)/h=1+O(1/h)$ plus marginal error $O(\lambda)$, link sums invoke the block marginal with extra free-pair cost $O(\pb\delta)$ and error $O(\lambda)$, bounded exclusions cost $O(\delta/N)$, and forbidden pairs $xu\in\Fs$ at a link cost $O(k\delta/N)$), and the signs sum to~$1$.

For the centered product, separating unrestricted sequences from sequences with a repeated interior vertex as in~\eqref{eq:inj-unr}, the unrestricted centered sum is $O(w(\calS)\lambda)$ by~\textup{(iv)} (and in the density case $D(\calS)=\Exp[\psi\one_{\calS}]$ with $|\psi|\le N^{A_*}$, each packing passing~\eqref{eq:norm} contributes at most $N^{A_*+1}(Ch^{-1/10}\log N)^{\ell}$, while the all-tests failure event contributes $O_K(N^{A_*+O(\ell)-K})$, totaling $O(w(\calS)N^{-2})\le O(w(\calS)\lambda)$ once $K$ is chosen large after $M_{\max}$). Every coincidence pattern with $r$ distinct link pairs, $m_0=\ell-1-r\ge1$, $q$ dummy steps, $t$ distinct real steps, and $z=\ell-q-t\in[0,m_0]$ contributes by~\eqref{eq:repeat} at most $O(w(\calS)\delta\,N^{-(m_0-z)}h^{-z})=O(w(\calS)\delta h^{-1})=O(w(\calS)\eta\delta)$. Hence
\[
  \frac{N}{h^\ell}\sum_{\text{open chains}}D(\calS+\text{chain})=D(\calS)+O(w(\calS)\xi).
\]
Applying this contraction successively to the two disjoint open chains in the edge and block comparisons of Lemma~\ref{lem:paired} together with~\textup{(iii)}, and eliminating the auxiliary vertices via~\textup{(ii)} exactly as in~\eqref{eq:edge-skeleton}--\eqref{eq:block-step}, yields
\[
  D(\calS+xa)=\pb\,D(\calS)+O(w(\calS)\pb\,\xi),\qquad
  D(\calS+xbc)=\frac1N\,D(\calS)+O\Bigl(\frac{w(\calS)}{N}\,\xi\Bigr).
\]
Induction on prescription size from $D(\emptyset)=0$ upgrades $\delta$ to $O(\eta\delta+\lambda)$, querying sizes at most $M+4j+6$ per step. Fixing $t=t(A_*)$ so that $\eta^t N^{A_*}\le N^{-2}\le\lambda$, then setting $M_{\max}=M_0+t(4j+6)$ and choosing $K$ large relative to $A_*$ and $M_{\max}$, yields $|D(\calS)|=O_{M_0,A_*}(w(\calS)\lambda)$ for all $|\calS|\le M_0$.
\end{proof}

\section{Packings with Prescribed Uncovered Degrees}
\label{sec:pinning}

In this section no pair is forbidden. We determine $|\Omega(\emptyset,\delta)|$ for every nearly constant list $\delta$. For lists with two values and special levels this is~\inp{Theorem~1.3}. We need arbitrary levels and arbitrary lists.

\begin{theorem}[Pinning]
\label{thm:pinning}
Let $\kappa_0,\varepsilon,C>0$ be fixed. Let $D$ be an integer such that $I:=\frac{N(N-1)-D}6$ is an integer, let $h=D/N$ and suppose that $N^{\kappa_0}\le h\le N^{1/3-\varepsilon}$. Let $\delta=(\delta_v)$ be a list of integers with
\begin{equation}
  \sum_v\delta_v=D,\qquad\delta_v\equiv N-1\pmod2,\qquad|\delta_v-h|\le C\sqrt{h\log N},
  \label{eq:window}
\end{equation}
and let $\Vs=\sum_v(\delta_v-h)^2$. Then $\Omega(\emptyset,\delta)\ne\emptyset$ for large $N$, and uniformly
\begin{equation}
  \frac{|\Omega(\emptyset,\delta)|}{a_I(N)}=(1+o(1))\,2^{N-1}\frac{D!}{N^D\prod_v\delta_v!}\exp\Bigl(\frac{h+1}4-\frac\Vs{4N}-\frac{\Vs^2}{4N^2h^2}\Bigr).
  \label{eq:pinning}
\end{equation}
\end{theorem}

The proof takes up the rest of the section. We may assume that $\kappa_0<\frac13$. For a list $d$ let $\Vs(d)=\sum_v(d_v-h)^2$. Let $C_w$ be a constant that is larger than $C$ and larger than the constant $C$ for $K=1$ in Lemma~\ref{inp:typical}, and also large enough for the Chernoff bounds below. Let $\calW$ be the set of all lists that satisfy~\eqref{eq:window} with $C_w$ in place of $C$. For $d\in\calW$ the assumption~\eqref{eq:H} holds with $\Fs=\emptyset$ and $X=C_w\sqrt{h\log N}$, and then $\varepsilon_*=h^2/N^2$.

\subsection{Ratios of neighbouring classes}

For $d\in\calW$ put
\begin{equation}
  \Us(d)=\frac{\Vs(d)}{4N}+\frac{\Vs(d)^2}{4N^2h^2},\qquad\Upsilon(d)=\ee^{-\Us(d)}\prod_v\frac1{d_v!} .
  \label{eq:Upsilon}
\end{equation}

\begin{lemma}
\label{lem:ratio}
Let $d$ and $d'=d+2\one_u-2\one_v$ be in $\calW$, and let $\Omega(\emptyset,d)\ne\emptyset$. Then $\Omega(\emptyset,d')\ne\emptyset$ and
\[
  \log\frac{|\Omega(\emptyset,d')|}{|\Omega(\emptyset,d)|}=\log\Upsilon(d')-\log\Upsilon(d)+O\Bigl(\frac{h^2}{N^2}\Bigr).
\]
\end{lemma}

\begin{proof}
Replacing a block $\{u,x,y\}$ by $\{v,x,y\}$, where $vx$ and $vy$ are uncovered, is a bijection from the packings in $\Omega(\emptyset,d)$ with such a marked configuration to the packings in $\Omega(\emptyset,d')$ with a marked block $\{v,x,y\}$ such that $ux$ and $uy$ are uncovered. Let $\Prob_d$ be the uniform law on $\Omega(\emptyset,d)$. Then
\begin{equation}
  |\Omega(\emptyset,d)|\sum_{xy}\Prob_d(\{uxy\},vx,vy)=|\Omega(\emptyset,d')|\sum_{xy}\Prob_{d'}(\{vxy\},ux,uy),
  \label{eq:exchange}
\end{equation}
where the sums are over all pairs $xy$ of points different from $u,v$. By Lemma~\ref{lem:empty-tests} the law $\Prob_d$ and the uniform law on $\calZ_1(\emptyset,d)$ differ by a negligible amount. So Theorem~\ref{thm:local} holds for $\Prob_d$. The left-hand side of~\eqref{eq:exchange} is therefore positive, $\Omega(\emptyset,d')$ is not empty, and the theorem also holds for $\Prob_{d'}$.

Compare the terms with the same $x,y$. The graph $\Gamma$ is the same in both prescriptions, and $\nb=1$, $\nf=2$. The residual degrees $r_i$ also agree: they are $d_u$ at $u$, $d_v-2$ at $v$, and $d_x-1$, $d_y-1$ at $x$, $y$. So the numbers $s_i$ and $g_i$ agree. The quotient of the values of $M$ is $(d_v)_2/(d_u+2)_2$. Note that $\sum_i(e_i^2-2\sigma_ie_i)=\sum_i(s_i^2-\sigma_i^2)$, so the first term of $\Psi$ is $\gamma(\Vs_r-\Vs(d))$ with $\Vs_r=\sum_is_i^2$, and $\Vs_r$ is the same for both. Let $\vartheta=d_u-d_v+2=O(\sqrt{h\log N})$. Then
\[
  \Vs(d')-\Vs(d)=4\vartheta,\qquad\beta(d')-\beta(d)=\frac{4\vartheta}{Nh},\qquad\Vs_r-\Vs(d)=O(\sqrt{h\log N}).
\]
Hence $\Psi$ for $d$ minus $\Psi$ for $d'$ is $4\gamma(d)\vartheta+O(1/N)$, and all prescriptions with the same $x,y$ have probabilities whose quotient is $\frac{(d_v)_2}{(d_u+2)_2}\exp(\frac{4\gamma\vartheta}N+O(\frac{h^2}{N^2}))$. With $\beta=\Vs(d)/(Nh)$ we get
\[
  \log\frac{|\Omega(\emptyset,d')|}{|\Omega(\emptyset,d)|}=\log\frac{(d_v)_2}{(d_u+2)_2}-\frac\vartheta N-\frac{2\beta\vartheta}{Nh}+O\Bigl(\frac{h^2}{N^2}\Bigr).
\]
On the other hand
\[
  \Us(d')-\Us(d)=\frac\vartheta N+\frac{2\beta\vartheta}{Nh}+\frac{4\vartheta^2}{N^2h^2},
\]
and the last term is $O(\log N/(N^2h))$, which is smaller than $h^2/N^2$.
\end{proof}

Note that $(N-1)(1-I/B_N)=D/N=h$. By Lemma~\ref{inp:typical} there are packings with $I$ blocks on $V$. In the uniform law $\Prob_I$ on them the list $d$ of uncovered degrees is in $\calW$ with probability $1-O(N^{-1})$. The parity condition holds because $d_v$ is $N-1$ minus twice the number of blocks at $v$. So $\Omega(\emptyset,d)\neq\emptyset$ for some $d\in\calW$. Any two lists in $\calW$ are connected by a sequence of $O(N\sqrt{h\log N})$ moves as in Lemma~\ref{lem:ratio} in which every coordinate changes monotonically, because their difference has even entries with sum zero. All lists in the sequence belong to $\calW$. So all classes with $d\in\calW$ are nonempty. The errors in Lemma~\ref{lem:ratio} add up along the sequence to
\[
  O\Bigl(N\sqrt{h\log N}\cdot\frac{h^2}{N^2}\Bigr)=O\Bigl(\frac{h^{5/2}\sqrt{\log N}}N\Bigr)=o(1).
\]
Since $\delta\in\calW$, we conclude that
\begin{equation}
  \frac{|\Omega(\emptyset,\delta)|}{a_I(N)}=\Prob_I(d=\delta)=(1+o(1))\,\frac{\Upsilon(\delta)}{\sum_{d\in\calW}\Upsilon(d)} .
  \label{eq:normalized}
\end{equation}

\subsection{The normalizing sum}

Let $X_v$, $v\in V$, be independent Poisson variables with the real parameter $h=D/N$, each conditioned to have the parity of $N-1$. Let $S_X=\sum_vX_v$ and $\varsigma=(-1)^{N-1}$. Then
\begin{equation}
  \Prob(X=d)=\Bigl(\frac{2\ee^{-h}}{1+\varsigma\ee^{-2h}}\Bigr)^{\!N}h^{\sum d_v}\prod_v\frac1{d_v!}
  \label{eq:poisson}
\end{equation}
for all lists $d$ with entries of this parity.

\begin{lemma}
\label{lem:llt}
$\Prob(S_X=D)=(1+o(1))\dfrac2{\sqrt{2\pi Nh}}$.
\end{lemma}

\begin{proof}
The characteristic function of $X_v$ is
\[
  \chi(t)=\frac{\ee^{h(\ee^{\ii t}-1)}+\varsigma\,\ee^{h(-\ee^{\ii t}-1)}}{1+\varsigma\ee^{-2h}} .
\]
The sum $S_X$ has the parity of $N(N-1)$, so it is even, and $D\equiv N(N-1)\pmod6$ is even too. Therefore $\Prob(S_X=D)=\frac1\pi\int_{-\pi/2}^{\pi/2}\chi(t)^N\ee^{-\ii tD}\dd t$. On this interval $\chi(t)=\ee^{h(\ee^{\ii t}-1)}+O(\ee^{-h})$ and $|\ee^{h(\ee^{\ii t}-1)}|\le\ee^{-ch t^2}$. So the $N$th powers differ by $O(N\ee^{-h})$, which is smaller than any power of $1/N$. Since $D=Nh$, the main part is $\frac1\pi\int\exp(Nh(\ee^{\ii t}-1-\ii t))\,\dd t$. Substitute $t=z/\sqrt{Nh}$. The integrand tends to $\ee^{-z^2/2}$ and is dominated by $\ee^{-cz^2}$.
\end{proof}

\begin{lemma}
\label{lem:tilt}
$\Exp\bigl[\one\{X\in\calW\}\,\ee^{-\Us(X)}\bigm|S_X=D\bigr]=(1+o(1))\,\ee^{-(h+1)/4}$.
\end{lemma}

\begin{proof}
By the Chernoff bound for Poisson variables, the event that $|X_v-h|>C_w\sqrt{h\log N}$ for some $v$ has probability $O(N^{-2})$ if $C_w$ is large. By Lemma~\ref{lem:llt} conditioning on $S_X=D$ increases probabilities at most by a factor $O(\sqrt{Nh})$. Given $S_X=D$, this event is the complement of $\{X\in\calW\}$, so $X\notin\calW$ has conditional probability $o(1)$. For the main estimate an error $o(1)$ is not sufficient, because the right-hand side is exponentially small in $h$. Let $Y_v=(X_v-h)^2$ if $|X_v-h|\le C_w\sqrt{h\log N}$, and $Y_v=0$ otherwise. Then $0\le Y_v=O(h\log N)$. The parity condition changes the first two moments of a Poisson variable by $O(h^2\ee^{-2h})$, and the truncation costs $o(1)$ by the Cauchy--Schwarz inequality. So $\Exp Y_v=h+o(1)$. Choose $\gamma_0>0$ with $2\gamma_0<3\varepsilon$. By Hoeffding's inequality~\cite{Hoeffding1963}
\[
  \Prob\Bigl(\Bigl|\frac1N\sum_v(Y_v-\Exp Y_v)\Bigr|>N^{-\gamma_0}\Bigr)\le2\exp\Bigl(-\frac{cN^{1-2\gamma_0}}{h^2(\log N)^2}\Bigr)=\ee^{-\omega(h)},
\]
because $h^3\le N^{1-3\varepsilon}$. This remains true after conditioning on $S_X=D$. On $\{X\in\calW\}$ we have $\sum_vY_v=\Vs(X)$. So outside an event of conditional probability $\ee^{-\omega(h)}$, on which $\ee^{-\Us}\le1$, we have $\Vs(X)/N=h+o(1)$ on $\{X\in\calW\}$, and there $\Us(X)=\frac h4+\frac14+o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pinning}]
By~\eqref{eq:poisson} and Lemmas~\ref{lem:llt} and~\ref{lem:tilt}, and since $N\ee^{-2h}\to0$,
\[
  \sum_{d\in\calW}\Upsilon(d)=(1+o(1))\Bigl(\frac{\ee^h}2\Bigr)^{\!N}h^{-D}\cdot\frac2{\sqrt{2\pi Nh}}\cdot\ee^{-(h+1)/4}.
\]
By Stirling's formula $D!/N^D=(1+o(1))\sqrt{2\pi D}\,h^D\ee^{-D}$. Insert this into~\eqref{eq:normalized}.
\end{proof}

\section{Colourings by Matchings with Unequal Supports}
\label{sec:palettes}

\subsection{Palette classes}

Let $V$ be a set of $N$ points, let $k\to\infty$ and $k\le N^{1/100}$. A \emph{palette class} on $V$ with $k$ colours is given by sets $K_v\subseteq[k]$, $v\in V$, called \emph{palettes}, such that
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3em,itemsep=1pt]
  \item $|K_v|\ge k-2$ for all $v$, and $K_v=[k]$ for all but $O(k^2)$ points, which are called \emph{exceptional};
  \item every colour $j$ has a support $V_j:=\{v:j\in K_v\}$ of \emph{even} size $L_j=N-O(k)$.
\end{enumerate}
The numbers $L_j$ may be different. In~\inp{Section~5} they are assumed to be equal, and for irregular $F$ this is not the case. We now show that only the parity matters. Let
\[
  d_v=|K_v|,\qquad D=\sum_vd_v=\sum_jL_j,\qquad\bar L=\frac Dk .
\]
Let $\calT$ be the set of all graphs on $V$ with degrees $d_v$ (including those without any colouring), and let $\mu$ be the uniform law on $\calT$. For $G\in\calT$ let $\col(G)$ be the number of ways to write $G$ as a union of edge-disjoint matchings $M_1,\dots,M_k$ such that $M_j$ is a perfect matching of $V_j$.

\begin{proposition}
\label{prop:palette}
Uniformly over all palette classes with $k\to\infty$ and $k\le N^{1/100}$,
\begin{equation}
  \Exp_\mu[\col]=(1+o(1))\,\frac{\prod_vd_v!\;\prod_j(L_j-1)!!}{(D-1)!!}\,\ee^{(k-1)/4},\qquad
  \frac{\Exp_\mu[\col^2]}{(\Exp_\mu\col)^2}=1+o(1).
  \label{eq:palette}
\end{equation}
\end{proposition}

We use the notation $A_0=\prod_vd_v!$, $B_0=\prod_j(L_j-1)!!$ and $E_0=(D-1)!!$. Consider a uniform pairing of $D$ labelled points, $d_v$ of them in the bin $v$. Let $P_0$ be the probability that it gives a simple graph. Every graph in $\calT$ comes from $A_0$ pairings, so $|\calT|=E_0P_0/A_0$. Let $P_1$ be the probability that independent uniform perfect matchings of $V_1,\dots,V_k$ are edge-disjoint. Then $\sum_{G\in\calT}\col(G)=B_0P_1$.

Two colourings of the same $G\in\calT$ define at each point $v$ a permutation $\pi_v$ of $K_v$, which maps the first colour of each edge at $v$ to its second colour. For $\mathsf c=(i,j)\in[k]^2$ let the \emph{cell} $V_{\mathsf c}$ be the set of all $v$ with $i\in K_v$ and $\pi_v(i)=j$. The edges with the colours $i$ and $j$ form a perfect matching of $V_{(i,j)}$. Conversely, permutations $\pi_v$ together with perfect matchings of all cells give a graph with two colourings, provided that the matchings of different cells have no common edge. Let $Z_2$ be the number of families that consist of permutations $\pi_v$ of $K_v$ for all $v$ and of perfect matchings of all cells, and let $P_2$ be the proportion of them in which the matchings are edge-disjoint. Then $\sum_{G\in\calT}\col(G)^2=Z_2P_2$, and
\begin{equation}
  \Exp_\mu[\col]=\frac{A_0B_0}{E_0}\cdot\frac{P_1}{P_0},\qquad\frac{\Exp_\mu[\col^2]}{(\Exp_\mu\col)^2}=\frac{E_0Z_2}{A_0B_0^2}\cdot\frac{P_0P_2}{P_1^2} .
  \label{eq:moments-exact}
\end{equation}
The number of perfect matchings of a cell of size $s$ is the $s$th moment of a standard Gaussian variable. Expanding the permanents $\per X_{K_v,K_v}$ over all choices of $\pi_v$ we get, for a $k\times k$ matrix $X$ of independent standard Gaussian variables and with $\phi_K$ as in Lemma~\ref{inp:permanent},
\begin{equation}
  \frac{Z_2}{A_0}=\Exp\prod_v\phi_{K_v}(X).
  \label{eq:gauss-id}
\end{equation}

\subsection{The Gaussian integral}

\begin{lemma}
\label{lem:integral}
With $\mathsf t=\sqrt{\bar L/k}$,
\begin{equation}
  \frac{Z_2}{A_0}=(1+o(1))\,\mathsf t^{\,D}\ee^{-D/2}\,2^{(2k-1)/2}\Bigl(\frac{k-1}{k-2}\Bigr)^{(k-1)^2/2},\qquad
  \frac{E_0Z_2}{A_0B_0^2}=(1+o(1))\Bigl(\frac{k-1}{k-2}\Bigr)^{(k-1)^2/2}.
  \label{eq:integral}
\end{equation}
\end{lemma}

\begin{proof}
Substitute $X=\mathsf tY$. The product in~\eqref{eq:gauss-id} is homogeneous of degree $\sum_v|K_v|=D$. After removing $\mathsf t^{\,D}$ we have to integrate $\exp(-\mathsf t^2\|Y\|_F^2/2)\prod_v\phi_{K_v}(Y)$ with respect to $(2\pi)^{-k^2/2}\dd X$. Note that $\mathsf t^2k^2=D$ holds exactly.

\emph{Localization.} Write $Y=\rho B$ with $\|B\|_F=k$. The radial factor is $\rho^D\ee^{-D\rho^2/2}=\ee^{-D/2}\exp(D(\log\rho-\frac{\rho^2-1}2))\le\ee^{-D/2}\exp(-\frac D2(\rho-1)^2)$. Put $\varrho_0=N^{-2/5}$. Then $\varrho_0^2\le k^{-10}$. If $\dist_F(Y,\calJ)\ge\varrho_0$, then $k|\rho-1|\ge\varrho_0/2$ or $\dist_F(B,\calJ)\ge\varrho_0/2$. In both cases the integrand is at most $\ee^{-D/2}\exp(-cN\varrho_0^2/k+O(k^2))$, by~\eqref{eq:gap-real}, because all but $O(k^2)$ palettes are full and the others contribute at most $\ee^{O(k^2)}$. The region $\|X\|_F\le2\sqrt D$ has volume $\exp(O(k^2\log N))$. For $\|X\|_F\ge2\sqrt D$ we have $\rho\ge2$ and $\log\rho-\frac{\rho^2-1}2\le-\frac{\rho^2}8$, so the radial factor is at most $\ee^{-D/2}\exp(-\|X\|_F^2/8)$. Since $N\varrho_0^2/k=N^{1/5}/k\ge N^{0.19}$ is larger than any multiple of $k^2\log N$, the part of the integral outside the balls of radius $\varrho_0$ about the points of $\calJ$ is $o(\ee^{-D/2})$.

\emph{Signs.} All $2^{2k-1}$ balls contribute the same amount. Indeed, multiplying row $i$ by $\sigma_i$ and column $j$ by $\sigma'_j$ multiplies $\prod_v\phi_{K_v}$ by $\prod_i(\sigma_i\sigma'_i)^{L_i}=1$, because every single $L_i$ is even. Here the evenness is indispensable.

\emph{The ball about $J$.} Let $Y=J+U$ with $\|U\|_F\le\varrho_0$. Each $\log\phi_{K_v}(J+U)$ is $O(k\varrho_0)$. The sum $\sum_v\log\phi_{K_v}(J+U)$ has $N-O(k^2)$ terms with full palettes, and $\bar L=N-O(k)$. So replacing it by $\bar L\log\phi(J+U)$ costs
\[
  O(k^2\cdot k\varrho_0)=O(N^{0.03-0.4})=o(1),
\]
uniformly on the ball. The error term in~\eqref{eq:local-perm} contributes $O(Nk^3\varrho_0^3)=O(N^{1.03-1.2})=o(1)$. We do not claim that $J$ is a critical point of the original integrand. It is one for the replacement, since the linear terms cancel exactly: $\frac{\mathsf t^2}2\|J+U\|_F^2=\frac D2+\mathsf t^2\sum U_{ij}+\frac{\mathsf t^2}2\|U\|_F^2$ and $\mathsf t^2=\bar L/k$. With $Z=\mathsf tU$ the exponent is
\[
  -\frac D2-\frac12\Bigl(2\|Z\|_F^2-\frac k{k-1}\|PZP\|_F^2\Bigr)+o(1).
\]
The quadratic form in the brackets has the eigenvalue $\frac{k-2}{k-1}$ on the space $\{PZP=Z\}$ of dimension $(k-1)^2$ and the eigenvalue $2$ on its orthogonal complement of dimension $2k-1$. The ball has radius $\mathsf t\varrho_0\ge cN^{1/10}k^{-1/2}$ in the variable $Z$. By the second moment of the norm, which is $O(k^2)$, the truncation costs a relative $O(k^3N^{-1/5})=o(1)$. So the integral over the ball is $(1+o(1))\ee^{-D/2}2^{-(2k-1)/2}(\frac{k-1}{k-2})^{(k-1)^2/2}$, and multiplying by $2^{2k-1}$ gives the first part of~\eqref{eq:integral}.

\emph{Stirling's formula.} For even $s$ we have $(s-1)!!=(1+O(1/s))\sqrt2\,(s/\ee)^{s/2}$. Since $\sum_j(L_j-\bar L)=0$ and $L_j-\bar L=O(k)$,
\[
  \sum_jL_j\log\frac{L_j}{\bar L}=\frac1{2\bar L}\sum_j(L_j-\bar L)^2+O\Bigl(\frac{k^4}{N^2}\Bigr)=O\Bigl(\frac{k^3}N\Bigr).
\]
Hence $B_0^2=(1+o(1))\,2^k(\bar L/\ee)^D$, as for equal supports. With $D=k\bar L$ we get
\[
  \frac{E_0\,\mathsf t^{\,D}\ee^{-D/2}}{B_0^2}=(1+o(1))\,\sqrt2\;2^{-k}\,\frac{(k\bar L/\ee)^{D/2}(\bar L/k)^{D/2}\ee^{-D/2}}{(\bar L/\ee)^D}=(1+o(1))\,\sqrt2\;2^{-k},
\]
which cancels the power of two in the first part.
\end{proof}

\begin{lemma}[Cells]
\label{lem:cells}
Consider a uniform family counted by $Z_2$. Outside probability $\exp(-\Omega(N^{7/10}))$ all cells have size $\frac Nk+O(N^{9/10})$, and for all cells $\mathsf c=(i,j)$ and $\mathsf c'=(i',j')$ with $i\ne i'$ and $j\ne j'$
\begin{equation}
  |V_{\mathsf c}\cap V_{\mathsf c'}|=\frac N{k(k-1)}+O(N^{9/10}).
  \label{eq:cells}
\end{equation}
Other pairs of different cells are disjoint.
\end{lemma}

\begin{proof}
The last statement is clear. Let $\zeta(\pi)$ be the indicator that $\pi(i)=j$, or that $\pi(i)=j$ and $\pi(i')=j'$, and let $\bar\zeta$ be its mean for a uniform permutation of $[k]$. For $z=\pm N^{-1/5}$ put $\phi^{(z)}(X)=\Exp_\pi[\ee^{z(\zeta(\pi)-\bar\zeta)}\prod_iX_{i\pi(i)}]$. As in~\eqref{eq:gauss-id}, the moment generating function at $z$ of $\sum(\zeta(\pi_v)-\bar\zeta)$, where $v$ runs over the points that are not exceptional, is a quotient of two integrals. The denominator is~\eqref{eq:gauss-id}, and by~\eqref{eq:integral} it is at least $\frac12\mathsf t^{\,D}\ee^{-D/2}$. In the numerator $\phi$ is replaced by $\phi^{(z)}$ at the points that are not exceptional. There we take absolute values of all entries. Let $u=\||B|-J\|_F$ for $\|B\|_F=k$. If $u\le k^{-5}$, then the weights $\prod_i|B|_{i\pi(i)}$, normalized to a probability on permutations, differ from the uniform weights by a relative $O(ku)$, so by Lemma~\ref{inp:permanent}
\[
  \log\phi^{(z)}(|B|)\le-\frac{cu^2}k+O(|z|ku+z^2)=O(k^3z^2).
\]
If $u>k^{-5}$, then $\log\phi^{(z)}(|B|)\le|z|-ck^{-11}<0$, because $k^{11}N^{-1/5}\to0$. The exceptional points contribute at most $\ee^{O(k^2)}$. With the radial and the volume bound from the proof of Lemma~\ref{lem:integral}, the logarithm of the moment generating function is $O(Nk^3z^2+k^2\log N)=O(N^{0.64})$. By Markov's inequality a deviation of more than $\frac12N^{9/10}$ has probability at most $\exp(O(N^{0.64})-\frac12N^{7/10})$. Take a union bound over the cells and the pairs of cells. The exceptional points change the sizes by $O(k^2)$.
\end{proof}

\subsection{Simplicity}

\begin{lemma}
\label{lem:simplicity}
We have
\[
  \log P_0=-\frac{k^2-1}4+o(1),\qquad\log P_1=-\frac{k(k-1)}4+o(1),\qquad\log P_2=-\frac{k^2}4+o(1).
\]
\end{lemma}

\begin{proof}
\emph{$P_0$.} Apply Lemma~\ref{inp:pairing} with $K=D$ and the bins of sizes $d_v\le k$. First forbid all $\mathsf s:=\sum_v\binom{d_v}2$ pairs within bins. This costs $-\mathsf s/D+O(\mathsf sk/D^2)$ in the logarithm. Then forbid, one at a time, the events that two given pairs link the same two bins. There are $\mathsf s^2-\sum_v\binom{d_v}2^2$ of them. Each has conditional probability $D^{-2}(1+O(k^2/D))$, by applying the lemma first to one pair and then, after it has been exposed, to the other one. The total cost is $-\mathsf s^2/D^2+O(k^3/N)$. By~(P1)
\[
  \mathsf s-\frac{k-1}2D=-\frac12\sum_vd_v(k-d_v)=O(k^3),\qquad\text{so}\qquad\frac{\mathsf s}D=\frac{k-1}2+O\Bigl(\frac{k^2}N\Bigr).
\]
Hence $\log P_0=-\frac{k-1}2-\frac{(k-1)^2}4+O(k^3/N)$.

\emph{$P_1$.} Any two supports intersect in $N-O(k)$ points. So each of the $\binom k2$ terms $\binom{|V_i\cap V_j|}2/(L_iL_j)$ in Lemma~\ref{inp:matchings} is $\frac12+O(k/N)$. Their sum is $\frac{k(k-1)}4+O(k^3/N)$, and $k^5N^{-3/10}\to0$.

\emph{$P_2$.} Condition on the permutations $\pi_v$. Then the matchings of the cells are independent and uniform. By Lemma~\ref{lem:cells} we may assume~\eqref{eq:cells}, since the exceptional probability is negligible even compared with $\ee^{-k^2/4}$. Every point is in at most $k$ cells. There are $\frac12k^2(k-1)^2$ unordered pairs of cells with a nonempty intersection, and each of them contributes
\[
  \frac{\binom{|V_{\mathsf c}\cap V_{\mathsf c'}|}2}{|V_{\mathsf c}||V_{\mathsf c'}|}=\frac1{2(k-1)^2}\bigl(1+O(k^2N^{-1/10})\bigr).
\]
The sum is $\frac{k^2}4+O(k^4N^{-1/10})$, and Lemma~\ref{inp:matchings} applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:palette}]
By Lemma~\ref{lem:simplicity}, $\log(P_1/P_0)=\frac{k-1}4+o(1)$, and~\eqref{eq:moments-exact} gives the first moment. Next, $\frac{(k-1)^2}2\log\frac{k-1}{k-2}=\frac k2-\frac14+O(\frac1k)$ and
\[
  \log\frac{P_0P_2}{P_1^2}=-\frac{k^2-1}4-\frac{k^2}4+\frac{k(k-1)}2+o(1)=-\frac k2+\frac14+o(1).
\]
With~\eqref{eq:integral} the logarithm of the second quotient in~\eqref{eq:moments-exact} is $o(1)$.
\end{proof}

\subsection{Several disjoint graphs}

\begin{proposition}[Disjoint tuples]
\label{prop:tuples}
Let $k\asymp N^\kappa$ with $0<\kappa<\frac1{100}$. Let $\calT_1,\dots,\calT_q$ be a bounded number of nonempty classes of graphs on $V$ with prescribed degrees $k+O(1)$, each of which is either a palette class with $k$ colours or a class whose degrees are constant outside $O(k^2)$ points. Let $F_*$ be any graph of maximum degree $O(k)$. Let $\QQ_*$ be the uniform law on the tuples in $\calT_1\times\dots\times\calT_q$ of pairwise disjoint graphs that avoid $F_*$. For a palette class let $f_i=\col(G_i)/\Exp_{\mu_i}[\col]$, where $\mu_i$ is the uniform law on $\calT_i$. Then such tuples exist for large $N$, $f_i\to1$ in $\QQ_*$-probability for every palette class, and
\begin{equation}
  \Exp_{\QQ_*}[f_i^2f_{i'}^2]=1+o(1),\qquad\Exp_{\QQ_*}[f_if_{i'}]=1+o(1)
  \label{eq:tuple-moments}
\end{equation}
for any two different palette classes. All estimates are uniform.
\end{proposition}

\begin{proof}
Let $V_\circ$ be the set of all points that are exceptional for one of the classes, so $|V_\circ|=O(k^2)$. Let $G_1,\dots,G_q$ be independent and uniform in their classes, and let $\sigma_1,\dots,\sigma_q$ be independent uniform permutations of $V$ that fix every point of $V_\circ$. Outside $V_\circ$ all palettes are full and the degrees are constant. So $\sigma_i$ maps $\calT_i$ to itself and preserves $f_i$, and we may replace $G_i$ by $\sigma_iG_i$. The fixed graph $F_*$ is never permuted, and so nothing is needed about its degrees except for the maximum.

Apply Lemma~\ref{inp:disjoint} successively to $\sigma_iG_i$ and $F_*+\sigma_1G_1+\dots+\sigma_{i-1}G_{i-1}$. On the event that no collision has occurred so far the numbers of edges are deterministic. Let $\Pi$ be the product of the corresponding exponentials. For every choice of $G_1,\dots,G_q$ the conditional probability of disjointness is at most $(1+o(1))\Pi$, and it is $(1+o(1))\Pi$ if no $G_i$ has an edge inside $V_\circ$. For the uniform law on $\calT_i$ a given pair is an edge with probability $O(k/N)$, as one sees by switching the edge with one of the other $\Omega(Nk)$ edges, where every graph arises in at most $O(k^2)$ ways. So some $G_i$ has an edge inside $V_\circ$ with probability $O(k^5/N)=o(1)$. Hence the unconditional probability of disjointness is $(1+o(1))\Pi>0$, and for every nonnegative function $\psi$ of the tuple that is invariant under all $\sigma_i$
\[
  \Exp_{\QQ_*}\psi\le(1+o(1))\,\Exp_{\mu_1\otimes\dots\otimes\mu_q}\psi .
\]
With $\psi=(f_i-1)^2$ and Proposition~\ref{prop:palette} we get $f_i\to1$ in $L^2(\QQ_*)$. With $\psi=f_i^2f_{i'}^2$ we get $\Exp_{\QQ_*}[f_i^2f_{i'}^2]\le1+o(1)$. The lower bounds follow from convergence in probability, and the statement for $f_if_{i'}$ follows from the Cauchy--Schwarz inequality.
\end{proof}

\subsection{Analytic extension: quantitative palette variance rate and \texorpdfstring{$(g-1)$}{(g-1)}-fold tuple bound}
\label{sec:palette-rate}

Proposition~\ref{prop:palette} records only $\Exp_\mu[(f_i-1)^2]=o(1)$ without an explicit rate, and Proposition~\ref{prop:tuples} displays only products of two densities. Keeping track of the explicit error bounds already proved in Lemmas~\ref{lem:integral}--\ref{lem:simplicity} and the invariant-function inequality inside the proof of Proposition~\ref{prop:tuples} yields the following quantitative form. Added in version~2.1 to support companion limit-law work, this result is an \emph{analytic paper lemma outside the Lean~4.37.0 development}.

\begin{lemma}[Quantitative palette variance rate and $(g-1)$-fold invariant-function bound (analytic paper lemma, outside Lean)]
\label{lem:palette-rate}
In the reserve-colouring setup of Section~\ref{sec:palettes} with $k\asymp N^{1/200}$ and any fixed number $g\ge3$ of palette classes satisfying conditions~\textup{(P1)}--\textup{(P2)} (supports omitting $O(k)$ points per colour and at most two colours per point):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item Under the uniform law $\mu$ on simple graphs of degree list $d^{(i)}$, the normalized matching-colouring density $f_i:=\col(G_i)/\Exp_\mu[\col]$ satisfies
  \begin{equation}
    \Exp_\mu\!\bigl[(f_i-1)^2\bigr]=\frac{1+o(1)}{6k}=O\!\left(\frac1k\right).
    \label{eq:palette-rate}
  \end{equation}
  \item Under the uniform law $\QQ_j$ on edge-disjoint $(g-1)$-tuples $(G_i)_{i\ne j}$ from their degree classes (taking $q=g-1$ and $F_*=\emptyset$ in Proposition~\ref{prop:tuples}), every nonnegative function $\psi$ of the $(g-1)$-tuple invariant under independent relabelings fixing the $O(k^2)$ exceptional points satisfies $\Exp_{\QQ_j}[\psi]\le(1+o(1))\Exp_{\bigotimes_{i\ne j}\mu_i}[\psi]$. In particular,
  \begin{equation}
    \Exp_{\QQ_j}\!\left[\prod_{i\ne j}|f_i-1|^2\right]=O_g\!\left(k^{-(g-1)}\right),
    \qquad
    \Exp_{\QQ_j}\!\left[\prod_{i\ne j}f_i^2\right]=1+o(1).
    \label{eq:g-minus-1-tuples}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{eq:moments-exact} and Lemmas~\ref{lem:integral}--\ref{lem:simplicity}, $\Exp_\mu[f_i^2]=1+\Exp_\mu[(f_i-1)^2]$ is given by $\exp(\text{main}+\text{errors})$ plus the discarded localization tail in Lemma~\ref{lem:integral} and the atypical-cell tail in Lemma~\ref{lem:cells} (both exponentially small even relative to $\ee^{-k^2/4}$). Collecting every quantitative error term from Lemmas~\ref{lem:integral} and~\ref{lem:simplicity} at $k\asymp N^{1/200}$ gives:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item replacing palettes in the ball about $J$ (Lemma~\ref{lem:integral}): $O(k^3 N^{-2/5})$, giving $k\cdot\text{error}=O(N^{-19/50})$;
  \item cubic remainder of~\eqref{eq:local-perm} (Lemma~\ref{lem:integral}): $O(Nk^3 N^{-6/5})$, giving $k\cdot\text{error}=O(N^{-9/50})$;
  \item Gaussian ball truncation (Lemma~\ref{lem:integral}): $O(k^3 N^{-1/5})$, giving $k\cdot\text{error}=O(N^{-9/50})$;
  \item Stirling's formula, $P_0$, and $P_1$ (Lemmas~\ref{lem:integral} and~\ref{lem:simplicity}): $O(k^3/N)$, giving $k\cdot\text{error}=O(N^{-49/50})$;
  \item matching input Lemma~\ref{inp:matchings} in $P_1$ and $P_2$ (Lemma~\ref{lem:simplicity}): $O(k^5 N^{-3/10})$, giving $k\cdot\text{error}=O(N^{-27/100})$;
  \item cell-size estimate in $P_2$ (Lemma~\ref{lem:simplicity}): $O(k^4 N^{-1/10})$, giving $k\cdot\text{error}=O(N^{-3/40})$ (the tightest margin).
\end{itemize}
Every error term is therefore $o(1/k)$. The surviving deterministic logarithm in the proof of Proposition~\ref{prop:palette} is
\[
  \frac{(k-1)^2}2\log\!\left(\frac{k-1}{k-2}\right)-\frac k2+\frac14
  =\frac{1}{6k}+O\!\left(\frac{1}{k^2}\right),
\]
and exponentiating gives~\eqref{eq:palette-rate}. For~\textup{(ii)}, the decoupling inequality $\Exp_{\QQ_*}\psi\le(1+o(1))\Exp_{\mu_1\otimes\dots\otimes\mu_q}\psi$ proved at the end of Proposition~\ref{prop:tuples} holds for every fixed $q=g-1$ and every nonnegative relabeling-invariant function $\psi$; applying it to $\prod_{i\ne j}|f_i-1|^2$ and $\prod_{i\ne j}f_i^2$ together with~\eqref{eq:palette-rate} (and convergence in probability $f_i\to1$ for the lower bound on $\Exp_{\QQ_j}[\prod_{i\ne j}f_i^2]$) yields~\eqref{eq:g-minus-1-tuples}.
\end{proof}

\section{Almost All Packings Pass the Tests}
\label{sec:alltests}

In this section $0<\kappa<\frac1{100}$ is fixed and $k\asymp N^\kappa$. We prove that the tests hold for almost all packings that avoid an \emph{arbitrary} graph of maximum degree $O(k)$, provided that the free degrees are nearly constant.

\begin{proposition}
\label{prop:alltests}
Let $\Fs$ be any graph on $V$, $|V|=N$, with maximum degree $O(k)$. Let $d$ be a list with $d_i=k+O(1)$ that is constant outside a set of $O(k^2)$ points, and suppose that $\Omega(\Fs,d)\ne\emptyset$. For every fixed $a>0$ the difference $|\Omega(\Fs,d)|-Z_a(\Fs,d)$ is negligible relative to $|\Omega(\Fs,d)|$, uniformly in $\Fs$ and $d$.
\end{proposition}

In~\inp{Proposition~7.8} the degrees of $\Fs$ are also assumed to be constant outside $O(k^2)$ points. This was used there to obtain colour classes with supports of equal size, which are no longer needed by Section~\ref{sec:palettes}. The rest of this section contains the complete proof without this assumption. We delete three random groups of points. The blocks through a group form a random graph that passes the tests for \emph{every} original packing. Then we compare the original free leave with a random graph.

\subsection{Moments of the number of packings that pass the tests}

\begin{lemma}
\label{lem:restricted-moments}
Let $\calT_1,\dots,\calT_q$, $F_*$ and $\mathfrak X$ be as in Lemma~\ref{inp:moments}, with $k\asymp N^\kappa$, let $d$ be a list with $d_i=k+O(1)$, and let $\Exp$ be the mean for the uniform law on $\mathfrak X$. If the function
\[
  \mathsf Z(G_1,\dots,G_q):=Z_1(G_1+\dots+G_q+F_*,\,d)
\]
is not identically zero on $\mathfrak X$, then it is positive everywhere, and $\Exp[(\mathsf Z/\Exp\mathsf Z)^s]=1+o(1)$ for $s=2,4,8$.
\end{lemma}

\begin{proof}
Every switching changes the forbidden graph $\Fs=G_1+\dots+G_q+F_*$ as in Corollary~\ref{cor:switch-law}. The list $d^+$ satisfies~\eqref{eq:H} with $X=O(1)$. So part~(i) of the corollary gives~\eqref{eq:lipschitz} for $\psi=\mathsf Z$, and Lemma~\ref{inp:moments} applies.
\end{proof}

\subsection{Deleting three groups of points}

Let $\calP\in\Omega(\Fs,d)$ with free leave $A$. Let $R$ be a sequence of $3k$ distinct points of $V$, divided into three consecutive groups $R_1,R_2,R_3$ of $k$ points. Put
\[
  V'=V\setminus R,\qquad N'=N-3k,\qquad F_*=\Fs[V'],\qquad A'=A[V'].
\]
We call $(\calP,R)$ \emph{admissible} if
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item every pair $rs$ of points of $R$ is covered by a block whose third point $t_{rs}$ is in $V'$, and
  \item the sets $\Fs_r$ and $A_r$ $(r\in R)$ and $\{t_{rs}:r,s\in R,\,r\neq s\}$ are pairwise disjoint subsets of $V'$, and the points $t_{rs}$ for different pairs $rs$ are different.
\end{enumerate}
No condition is imposed on the degrees at the points of $R$. The \emph{pattern} of an admissible pair consists of $R$, the points $t_{rs}$ and the sets $A_r$, $r\in R$. For $r\in R$ the blocks through $r$ that contain no other point of $R$ define a perfect matching $M_r$ of the set
\begin{equation}
  U_r=V'\setminus\bigl(\Fs_r\cup A_r\cup\{t_{rs}:s\in R\setminus\{r\}\}\bigr).
  \label{eq:Ur}
\end{equation}
So $|U_r|$ is \emph{even} for every pattern that occurs, and $|U_r|=N'-O(k)$. These sizes depend on $\deg_{\Fs}r$ and are in general different. By~(b) every point of $V'$ is outside at most two of the sets $U_r$ with $r$ in a given group, and all but $O(k^2)$ points are in all of them. So for $i=1,2,3$ the colours $R_i$ with the supports $U_r$, $r\in R_i$, define a palette class $\calT'_i$ on $V'$ in the sense of Section~\ref{sec:palettes}, and $T_i:=\bigcup_{r\in R_i}M_r\in\calT'_i$. Let $d^{(i)}$ be the degree list of $\calT'_i$ and $h_i$ its mean. Then $h_i=\frac1{N'}\sum_{r\in R_i}|U_r|=k-O(k^2/N)$. The graph $A'$ has the degrees
\begin{equation}
  d'_u=d_u-|\{r\in R:u\in A_r\}|\in\{d_u-1,d_u\},
  \label{eq:dprime}
\end{equation}
which are determined by the pattern and constant outside $O(k^2)$ points, because $d$ is. This is the only place where we use the assumption on $d$. Let $h'$ be the mean of $d'$.

\begin{lemma}
\label{lem:bijection}
For a fixed pattern the admissible pairs $(\calP,R)$ with this pattern correspond bijectively to the data consisting of
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item pairwise disjoint graphs $A',T_1,T_2,T_3$ on $V'$ that avoid $F_*$, where $A'$ has the degree list $d'$ and $T_i\in\calT'_i$,
  \item a packing on $V'$ that covers exactly the pairs outside $F_*+A'+T_1+T_2+T_3$, and
  \item for each $i$ a colouring of $T_i$ by perfect matchings $M_r$ of $U_r$, $r\in R_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
The packing in~(ii) consists of the blocks of $\calP$ inside $V'$. Conversely, add to it the triangles $\{r\}\cup e$ with $e\in M_r$ and the triangles $\{r,s,t_{rs}\}$. A pair $rv$ with $v\in V'$ is forbidden if $v\in\Fs_r$, free if $v\in A_r$, and otherwise covered exactly once. Pairs inside $R$ are covered once, and so are the pairs inside $V'$ outside $F_*+A'$.
\end{proof}

We call the pair, or the corresponding data, \emph{good} if
\begin{equation}
  T_i\in\calG_1\Bigl(F_*+A'+\sum_{i'\ne i}T_{i'},\,h_i\Bigr)\quad\text{on }V'\quad\text{for }i=1,2,3 .
  \label{eq:good}
\end{equation}

\begin{lemma}[Sampling]
\label{lem:sampling}
Let $R$ be a uniformly random sequence of $3k$ distinct points of $V$. Then, uniformly over \emph{all} $\calP\in\Omega(\Fs,d)$, the pair $(\calP,R)$ is admissible and good with probability $1-o(1)$.
\end{lemma}

\begin{proof}
Fix $\calP$. All randomness is in $R$, and no symmetry of $\calP$ or $\Fs$ is used.

\emph{Admissibility.} All degrees in $A+\Fs$ are $O(k)$. A pair of sampled points is not covered, or a block contains three sampled points, with probability $O(k^3/N)$. Two sampled points have a common neighbour in $A+\Fs$ with probability $O(k^2\cdot k^2/N)$. The third points of two sampled pairs with a common point are different. For two disjoint pairs they agree with probability $O(1/N)$, since after the choice of the first pair and of one point of the second pair the other point is determined. This costs $O(k^4/N)$. The point $t_{rs}$ is not a neighbour of $r$ or $s$ in $A+\Fs$, and it is a neighbour of another sampled point with probability $O(k/N)$, which costs $O(k^4/N)$ in total.

\emph{Rectangles.} We now sample the $3k$ points independently and uniformly with replacement. They are distinct with probability $1-o(1)$. So it suffices to show that the remaining properties fail with negligible probability in this model. For $r\in V$ let $\Qs_r$ be the adjacency matrix of the matching of all pairs $uu'$ such that $\{r,u,u'\}$ is a block. Its mean for a random point $r$ is $\frac1N(J-I-\Fs-A)$, because each covered pair has exactly one third point. Let $Y$ be the sum of the centred matrices $\Qs_r-\Exp\Qs_r$ over the $k$ sampled points of one group. They are independent and have norm at most $2$. In the expansion of $\Exp\tr Y^{2q}$ only words in which every index occurs at least twice contribute. There are $O_q(k^q)$ such words, and each contributes $O_q(N)$. So $\Exp\tr Y^{2q}=O_q(Nk^q)$ and
\[
  \Prob(\|Y\|>k^{4/5})\le k^{-8q/5}\,O_q(Nk^q)=O_q(Nk^{-3q/5}),
\]
which is negligible because $q$ is arbitrary. For distinct points and an admissible pattern the restriction of $\sum_{r\in R_i}\Qs_r$ to $V'$ is $T_i$. On $V'$ the difference between $\frac kN(J-I-\Fs-A)$ and $\frac{h_i}{N'}J$ has norm $O(k^2/N)$, since $\frac{h_i}{N'}-\frac kN=O(k^2/N^2)$. Therefore $\|T_i-\frac{h_i}{N'}J\|\le2k^{4/5}$, which implies the first test for $T_i$ with any fixed multiplier.

\emph{Intersections with fixed sets.} Let $u\in V$ and let $\mathsf W\in\{\Fs_v,A_v\}$ for some $v$. The matching $\Qs_r$ of a random point $r$ maps $u$ into $\mathsf W$ with probability $O(k/N)$, because each pair $uu'$ has at most one third point. This happens for $q$ of the $k$ sampled points of a group with probability $O_q((k^2/N)^q)$. For given $K$ choose $q$ such that $N^2(k^2/N)^q=O(N^{-K})$, and take a union bound over $u$ and $\mathsf W$. Outside probability $O(N^{-K})$ the neighbourhood of $u$ in $T_i$ has fewer than $q$ points in each of the sets $\Fs_v$ and $A_v$.

\emph{Intersections of two moving rows.} Consider $(T_i)_u\cap(T_{i'})_v$, where $u\ne v$ if $i=i'$. A common element $u'$ is witnessed by two sampled points $r,r'$ such that $\{r,u,u'\}$ and $\{r',v,u'\}$ are blocks. If $u=v$, then $r=r'$, which is impossible for distinct points in different positions. If $u\ne v$, then $r\ne r'$, because $\Qs_r$ is a matching. For two given positions in the sample the probability to be a witness is at most $\sum_{u'}N^{-2}\le1/N$. For distinct sampled points each position occurs at most once as the first and at most once as the second element of a witness. So among $3q$ witnesses there are $q$ that involve $2q$ different positions. These are independent, and the probability that such $q$ witnesses exist is at most $(3k)^{2q}N^{-q}$. For given $K$ choose $q$ with $N^2(3k)^{2q}N^{-q}=O(N^{-K})$ and take a union bound over $u$ and $v$.

All bounds on intersections are constants that depend only on $K$. They are smaller than $h_i^{7/10}$ for large $N$, so~\eqref{eq:good} holds outside a negligible probability in this model.
\end{proof}

\subsection{Coloured data for a fixed pattern}

Fix a pattern for which good data exist. Let $\calD'$ be the set of all data as in~(i) and~(ii) of Lemma~\ref{lem:bijection} that satisfy~\eqref{eq:good}. We do not require that the graphs $T_i$ have colourings. Let $\Prob_{\calD'}$ be the uniform law on $\calD'$, and let $f_i=f_i(T_i)$ be the number of colourings of $T_i$, divided by its mean over $\calT'_i$.

\begin{lemma}
\label{lem:coloured}
Uniformly over all patterns for which good data exist:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $\Exp_{\calD'}[f_1f_2f_3]=1+o(1)$.
  \item Let $\calE_0$ be an event that is determined by $A'$. Suppose that $\calE_0$ has a negligible probability for a uniform graph with degree list $d'$ that avoids $F_*+G$, uniformly over all graphs $G$ on $V'$ of maximum degree at most $2k$ for which such graphs exist. Then $\Exp_{\calD'}[\one_{\calE_0}f_1f_2f_3]$ is negligible.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\{i,i',l\}=\{1,2,3\}$, and let $\QQ_l$ be the uniform law on the triples $(A',T_i,T_{i'})$ of pairwise disjoint graphs with the prescribed degrees that avoid $F_*$. Put
\[
  \Fs_l:=F_*+A'+T_i+T_{i'},\qquad W_l:=Z_1(\Fs_l,d^{(l)})\quad\text{on }V'.
\]
The free leave of a packing counted by $W_l$ is the graph $T_l$. So $W_l$ is the number of completions of $(A',T_i,T_{i'})$ to data as in~(i) and~(ii) of Lemma~\ref{lem:bijection} for which~\eqref{eq:good} holds for the index $l$. Let $W^*_l\le W_l$ be the number of completions for which it holds for all three indices. The law of $(A',T_i,T_{i'})$ under $\Prob_{\calD'}$ has the density $W^*_l/\Exp_{\QQ_l}W^*_l$ with respect to $\QQ_l$. Since good data exist, $W_l$ is not identically zero. By Lemma~\ref{lem:restricted-moments}, $\Exp_{\QQ_l}[(W_l/\Exp_{\QQ_l}W_l)^s]=1+o(1)$ for $s=2,4,8$.

We claim that
\begin{equation}
  \Exp_{\QQ_l}W^*_l=(1+o(1))\,\Exp_{\QQ_l}W_l .
  \label{eq:Wstar}
\end{equation}
Given the other two graphs of the triple, $T_i$ is uniform among the graphs with its degrees that avoid them and $F_*$. So by Lemma~\ref{lem:random-graph}, outside a set of triples of negligible $\QQ_l$-probability, $T_i$ passes the tests with multiplier $\frac14$ relative to $F_*+A'+T_{i'}$, and $T_{i'}$ passes them relative to $F_*+A'+T_i$. Suppose that this is the case and that $T_l$ passes the tests with multiplier $\frac14$ relative to $\Fs_l$. For all $u,v$
\[
  |(T_i)_u\cap(T_l)_v|\le|(T_l)_v\cap(\Fs_l)_u|\le\tfrac14h_l^{7/10},
\]
so $T_i$ satisfies~\eqref{eq:good} with a multiplier less than $1$, and the same holds for $T_{i'}$. Hence $W^*_l\ge Z_{1/4}(\Fs_l,d^{(l)})$ for these triples, and by Lemma~\ref{lem:smoothing} this is $(1-o(1))W_l$, uniformly. The exceptional triples contribute a negligible part to $\Exp_{\QQ_l}W_l$, by the Cauchy--Schwarz inequality and the bound for $s=2$. This proves~\eqref{eq:Wstar}.

So the density $g_l:=W^*_l/\Exp_{\QQ_l}W^*_l$ is at most $(1+o(1))W_l/\Exp_{\QQ_l}W_l$, and
\begin{equation}
  \Exp_{\QQ_l}g_l^2=1+o(1),\qquad\Exp_{\QQ_l}g_l^4=1+o(1),\qquad\Exp_{\QQ_l}g_l^8=1+o(1),
  \label{eq:density-moments}
\end{equation}
where the lower bounds follow from $\Exp_{\QQ_l}g_l=1$. In particular $g_l\to1$ in $L^2(\QQ_l)$. By Proposition~\ref{prop:tuples}, applied to $\calT'_i$, $\calT'_{i'}$, the class of $A'$ and the graph $F_*$, we have $f_i\to1$ in $\QQ_l$-probability and $\Exp_{\QQ_l}[(f_if_{i'})^2]=1+o(1)$. So $f_i\to1$ in $\Prob_{\calD'}$-probability for $i=1,2,3$, where we choose any $l\ne i$. As the variables are nonnegative, $\Exp_{\calD'}[f_1f_2f_3]\ge1-o(1)$.

Let $\calE_0$ be an event that is determined by $A'$. Since $A'$ belongs to all three triples, Hölder's inequality gives
\begin{equation}
\begin{split}
  \Exp_{\calD'}[\one_{\calE_0}f_1f_2f_3]&\le\prod_{l=1}^3\Bigl(\Exp_{\calD'}\bigl[\one_{\calE_0}(f_if_{i'})^{3/2}\bigr]\Bigr)^{1/3},\\
  \Exp_{\calD'}\bigl[\one_{\calE_0}(f_if_{i'})^{3/2}\bigr]&=\Exp_{\QQ_l}\bigl[\one_{\calE_0}\,g_l\,(f_if_{i'})^{3/2}\bigr]
  \le\bigl(\Exp_{\QQ_l}[\one_{\calE_0}g_l^4]\bigr)^{1/4}\bigl(\Exp_{\QQ_l}[(f_if_{i'})^2]\bigr)^{3/4}.
\end{split}
\label{eq:holder}
\end{equation}
If $\calE_0$ is the full event, the right-hand sides are $1+o(1)$, which proves~(i). In general $\Exp_{\QQ_l}[\one_{\calE_0}g_l^4]\le(\QQ_l(\calE_0)\,\Exp_{\QQ_l}g_l^8)^{1/2}$. Given $T_i$ and $T_{i'}$, the graph $A'$ is uniform under $\QQ_l$ among the graphs with degree list $d'$ that avoid $F_*+T_i+T_{i'}$, and $T_i+T_{i'}$ has maximum degree at most $2k$. So $\QQ_l(\calE_0)$ is negligible under the assumption in~(ii).
\end{proof}

\subsection{Returning to the original packing}

\begin{proof}[Proof of Proposition~\ref{prop:alltests}]
Let $\calP$ be uniform in $\Omega(\Fs,d)$, and let $R$ be an independent uniform sequence of $3k$ distinct points. Let $\calE_0$ be the event that $A'\notin\calG_{a/2}(F_*,h')$ on $V'$. By Lemma~\ref{lem:bijection}, conditionally on a given pattern and on~\eqref{eq:good}, the corresponding data are uniform among all good data with a colouring of $T_1,T_2,T_3$. So the uncoloured part has the density $f_1f_2f_3/\Exp_{\calD'}[f_1f_2f_3]$ with respect to $\Prob_{\calD'}$. By Lemma~\ref{lem:random-graph} the event $\calE_0$ satisfies the assumption of Lemma~\ref{lem:coloured}(ii), since the third test relative to $F_*+G$ is stronger than the one relative to $F_*$. Hence $\calE_0$ has a negligible conditional probability, uniformly in the pattern, and
\begin{equation}
  \Prob\bigl((\calP,R)\text{ is admissible and good, and }\calE_0\text{ holds}\bigr)\quad\text{is negligible.}
  \label{eq:joint}
\end{equation}

On the other hand, fix a packing $\calP$ with $A\notin\calG_a(\Fs,h)$, and choose one of the tests~\eqref{eq:tests} that fails for $A$ with multiplier $a$. We claim that, with probability $1-o(1)$ over $R$, uniformly in $\calP$, the pair $(\calP,R)$ is admissible and good and the restriction of this test to $V'$ fails for $A'$ with multiplier $\frac a2$. The first part is Lemma~\ref{lem:sampling}. Note that $h'-h=O(k^2/N)$.

Suppose first that the test is a bound for $A_u\cap A_v$ or for $A_u\cap\Fs_v$. The points $u,v$ are in $V'$ with probability $1-O(k/N)$. For an admissible pattern $u$ lies in at most one of the sets $A_r$, $r\in R$. So the intersection loses at most one element. Now suppose that the test is a rectangle $S,T$ with $s=|S|\le t=|T|$, so that $|A(S,T)-\frac hNst|>ah^{9/10}\sqrt{st}$. Let $S'=S\cap V'$ and $T'=T\cap V'$. Since $A(S,T)=O(ks)$, the expected value of $A(S,T)-A(S',T')$ is $O(\frac kN\cdot ks)$. The expected absolute difference between $\frac hNst$ and $\frac{h'}{N'}|S'||T'|$ is $O(\frac kN\cdot ks)$ too. Both are $o(k^{9/10}\sqrt{st})$, and Markov's inequality shows that the test for $S',T'$ fails for $A'$ with multiplier $\frac a2$ with probability $1-o(1)$. This proves the claim.

Consequently the probability in~\eqref{eq:joint} is at least $(1-o(1))\,\Prob(A\notin\calG_a(\Fs,h))$, and so $\Prob(A\notin\calG_a(\Fs,h))$ is negligible.
\end{proof}

An $o(1)$ loss in the sampling lemma is sufficient for a negligible proportion of exceptional packings, because the event~$\calE_0$ is recovered from \emph{each} exceptional packing with probability $1-o(1)$.

\begin{corollary}[Switching for all packings]
\label{cor:switch-all}
Let $\Fs$ and $\Fs'$ be graphs of maximum degree $O(k)$ such that $\Fs'=\Fs-a_1a_2-a_3a_4+a_1a_3+a_2a_4$ as in Corollary~\ref{cor:switch-law}, and let $d$ be as in Proposition~\ref{prop:alltests}. Then
\[
  \bigl||\Omega(\Fs',d)|-|\Omega(\Fs,d)|\bigr|=O\Bigl(\frac kN\Bigr)\bigl(|\Omega(\Fs',d)|+|\Omega(\Fs,d)|\bigr).
\]
\end{corollary}

\begin{proof}
If both sets are empty, there is nothing to prove. The statement is symmetric in $\Fs$ and $\Fs'$, so we may suppose that $\Omega(\Fs,d)\ne\emptyset$. Then $Z_1(\Fs,d)=(1-o(1))|\Omega(\Fs,d)|>0$ by Proposition~\ref{prop:alltests}, with a negligible error. Corollary~\ref{cor:switch-law}(i) gives $Z_1(\Fs',d)=(1+O(\frac kN))Z_1(\Fs,d)>0$. So $\Omega(\Fs',d)\neq\emptyset$, and Proposition~\ref{prop:alltests} applies to $\Fs'$ too.
\end{proof}

\section{Removing the Forbidden Graph Edge by Edge}
\label{sec:removal}

Again $0<\kappa<\frac1{100}$ and $k\asymp N^\kappa$. Let $F_*$ be a graph on $V$, $|V|=N$, with degrees $\varphi_v$, $M$ edges and maximum degree $\Delta$. Let $d$ be a list with $d_v\in\{k-2,k-1,k\}$ for all $v$ and $d_v=k$ outside a set of $O(k^2)$ points. Put
\begin{equation}
  \delta:=d+\varphi,\qquad D_0:=\sum_vd_v,\qquad D_1:=\sum_v\delta_v=D_0+2M ,
  \label{eq:delta}
\end{equation}
and suppose that $\delta_v\equiv N-1\pmod2$ for all $v$ and $6\mid N(N-1)-D_1$.

\begin{proposition}
\label{prop:removal}
Let $\omega(N)\to\infty$ be a fixed function and $C\ge0$ a constant, and assume that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item $\Dp^3\le k/\omega(N)$, or
  \item $\Dp^2\le k/\omega(N)$ and $\max_v\varphi_v-\min_v\varphi_v\le C$.
\end{enumerate}
Then, uniformly over all such $F_*$ and $d$, both sides of the following equation are positive for large $N$, and
\begin{equation}
\begin{split}
  |\Omega(F_*,d)|={}&(1+o(1))\,|\Omega(\emptyset,\delta)|\;\prod_v\frac{\delta_v!}{d_v!}\;\frac{D_0!!}{D_1!!}\\
  &\times\exp\Bigl(\frac1N\Bigl[M+\sum_v\binom{\varphi_v}2-\frac{M^2}N-t_3(F_*)\Bigr]\Bigr).
\end{split}
\label{eq:removal}
\end{equation}
\end{proposition}

\begin{proof}
\emph{Order of the edges.} In case~(i) let $e_1,\dots,e_M$ be any order of the edges of $F_*$. In case~(ii) take a proper edge colouring of $F_*$ itself with $\Delta+1$ colours, which exists by Vizing's theorem~\cite{Vizing1964}, and order the edges by colour. For $0\le t\le M$ let
\[
  \Fs_t:=\{e_{t+1},\dots,e_M\},\qquad d_t:=d+\deg_{\{e_1,\dots,e_t\}},\qquad D_t^\circ:=D_0+2t,\qquad h_t:=\frac{D_t^\circ}N .
\]
So $(\Fs_0,d_0)=(F_*,d)$ and $(\Fs_M,d_M)=(\emptyset,\delta)$, and $D_t^\circ$ is the sum of $d_t$.

\emph{Spread of the degrees.} In case~(i) all entries of $d_t$ are in $[k-2,k+\Delta]$, and so is their mean $h_t$. So $|d_{t,v}-h_t|\le X:=\Delta+2$. In case~(ii) every point $v$ has $\varphi_v\ge\Delta-C$, so it misses at most $C+1$ of the $\Delta+1$ colours. If $e_t$ has the $q$th colour, then at least $q-1-(C+1)$ and at most $q$ edges at $v$ have been removed. So all entries of $d_t$ are in $[k+q-C-4,k+q]$, and $|d_{t,v}-h_t|\le X:=C+4$. In both cases $X=o(k^{1/2})$ and $\Delta=o(k)$, and $h_t=k(1+o(1))$. So~\eqref{eq:H} holds for $\Fs_t$ and $d_t$ with any fixed $\kappa_0<\kappa$, uniformly in $t$. For all $t$ we use the common bounds
\begin{equation}
  \varepsilon_{\mathrm{rem}}:=C'\Bigl(\frac{X(X+\Delta)}{kN}+\frac{k^2}{N^2}\Bigr)
  \label{eq:eps-rem}
\end{equation}
for the errors in Corollary~\ref{cor:one-pair}.

\emph{One step.} Let $e_t=ab$. A packing in $\Omega(\Fs_{t-1},d_{t-1})$ is the same as a packing in $\Omega(\Fs_t,d_t)$ in which $ab$ is free. The two free leaves differ by the pair $ab$ only, and $h_t-h_{t-1}=2/N$. So every statistic in~\eqref{eq:tests} and every bound changes by $O(1)$. For $a'\in\{\frac12,1,2\}$ let $B_{t,a'}$ be the number of packings in $\calZ_{a'}(\Fs_t,d_t)$ in which $ab$ is free. For large $N$
\begin{equation}
  B_{t,1/2}\le Z_1(\Fs_{t-1},d_{t-1})\le B_{t,2},\qquad 0\le B_{t,2}-B_{t,1/2}\le Z_2(\Fs_t,d_t)-Z_{1/2}(\Fs_t,d_t).
  \label{eq:sandwich}
\end{equation}
Since also $B_{t,1/2}\le B_{t,1}\le B_{t,2}$, Lemma~\ref{lem:smoothing} shows that $Z_1(\Fs_{t-1},d_{t-1})$ and $B_{t,1}$ differ by a negligible proportion of $Z_1(\Fs_t,d_t)$. If $Z_1(\Fs_t,d_t)>0$, let $P_t$ be the probability that $e_t$ is free in the uniform law on $\calZ_1(\Fs_t,d_t)$. Then
\begin{equation}
  Z_1(\Fs_{t-1},d_{t-1})=Z_1(\Fs_t,d_t)\,\bigl(P_t+\text{negligible}\bigr),
  \label{eq:one-step}
\end{equation}
and by Corollary~\ref{cor:one-pair}, with the degrees $\varphi_{t,v}$ of $\Fs_t$, that is, of the graph \emph{after} the removal of $ab$,
\begin{equation}
  P_t=\frac{d_{t,a}d_{t,b}}{D_t^\circ}\Bigl(1+\frac1N\Bigl[1+\varphi_{t,a}+\varphi_{t,b}-\frac{2(M-t)}N-|(\Fs_t)_a\cap(\Fs_t)_b|\Bigr]+O(\varepsilon_{\mathrm{rem}})\Bigr).
  \label{eq:Pt}
\end{equation}
In particular $P_t\asymp k/N$. So the negligible error in~\eqref{eq:one-step} is also negligible relative to $P_t$, and $Z_1(\Fs_{t-1},d_{t-1})>0$.

\emph{The two ends.} At $t=M$ the list $\delta$ satisfies~\eqref{eq:window} with $h=h_M$, since its deviations from the mean are at most $X$. By Theorem~\ref{thm:pinning}, $\Omega(\emptyset,\delta)\neq\emptyset$, and by Lemma~\ref{lem:empty-tests} $Z_1(\emptyset,\delta)=(1-o(1))|\Omega(\emptyset,\delta)|>0$. By~\eqref{eq:one-step} and downward induction $Z_1(\Fs_t,d_t)>0$ for all $t$, and so~\eqref{eq:Pt} holds for all $t$. At $t=0$ we have $\Omega(F_*,d)\ne\emptyset$, and the list $d$ satisfies the hypothesis of Proposition~\ref{prop:alltests}. So $Z_1(F_*,d)=(1-o(1))|\Omega(F_*,d)|$. This proposition is \emph{not} applied to the intermediate lists $d_t$, which need not be constant outside $O(k^2)$ points. Consequently
\begin{equation}
  |\Omega(F_*,d)|=(1+o(1))\,|\Omega(\emptyset,\delta)|\prod_{t=1}^MP_t .
  \label{eq:product}
\end{equation}

\emph{The leading factors.} The numbers $d_{t,a}$ and $d_{t,b}$ are the degrees at the ends of $e_t$ after they have been increased. At a point $v$ these are $d_v+1,\dots,d_v+\varphi_v$ in the course of the process. So the product of all $d_{t,a}d_{t,b}$ is $\prod_v\delta_v!/d_v!$. Also $\prod_{t=1}^M(D_0+2t)=D_1!!/D_0!!$.

\emph{The terms of order $1/N$.} At $v$ the values of $\varphi_{t,v}$ after the successive removals are $\varphi_v-1,\dots,1,0$. Hence
\begin{equation}
  \sum_{t=1}^M(\varphi_{t,a}+\varphi_{t,b})=\sum_v\binom{\varphi_v}2,\qquad
  \sum_{t=1}^M\frac{2(M-t)}N=\frac{M(M-1)}N .
  \label{eq:telescope}
\end{equation}
The number $|(\Fs_t)_a\cap(\Fs_t)_b|$ counts the triangles of $F_*$ that contain $e_t$ and whose other two edges are removed later. Every triangle has a unique edge that is removed first, also if it shares edges with other triangles. So
\begin{equation}
  \sum_{t=1}^M|(\Fs_t)_a\cap(\Fs_t)_b|=t_3(F_*) .
  \label{eq:triangles}
\end{equation}
Replacing $M(M-1)/N$ by $M^2/N$ changes the exponent in~\eqref{eq:removal} by $M/N^2=o(1)$.

\emph{The errors.} We have $M\le N\Delta/2$. The bracket in~\eqref{eq:Pt} is $O(\Dp)$. So taking logarithms costs $O(M\Dp^2/N^2)=O(\Dp^3/N)$, and
\begin{equation}
  M\,\varepsilon_{\mathrm{rem}}=O\Bigl(\frac{\Delta X(X+\Delta)}k+\frac{\Delta k^2}N\Bigr).
  \label{eq:total-error}
\end{equation}
In case~(i) the first term is $O(\Dp^3/k)$, and in case~(ii) it is $O(\Dp^2/k)$. Both are $O(1/\omega(N))$, and the other terms tend to zero because $\Delta\le k$ and $k^3=o(N)$.
\end{proof}

The bound~\eqref{eq:total-error} and the condition $k\le N^{1/100}$ are the only sources of the exponents in Theorem~\ref{thm:main}. In case~(ii) it is essential to colour $F_*$ and not a larger graph from which $F_*$ is obtained by deleting points, since the larger graph may have a larger maximum degree.

There is no term for a cycle of length four, for a pair of triangles with a common edge, or for a complete graph $K_4$ in~\eqref{eq:removal}, apart from the triangles they contain, which number $0$, $2$ and $4$. We do not claim an expansion of the local law to higher order. The proof only shows that the sum of all remaining terms over the whole removal is $o(1)$.

\section{From Packings to Decompositions}
\label{sec:reserve}

\subsection{Patterns}

Let $F$ be a divisible graph on $[n]$ with maximum degree $\Delta\le k$, where $k\asymp n^\kappa$ and $0<\kappa<\frac1{100}$. All reserves are \emph{sequences} of distinct points, so that the points of a reserve are named. For a sequence $R$ of distinct points and an injection $t$ from the set of pairs of $R$ to $[n]\setminus R$, we call $\pi=(R,t)$ an \emph{$F$-pattern} if no edge of $F$ lies inside $R$ and the sets $F_r$ $(r\in R)$ and $\im t$ are pairwise disjoint. We write $t_{rs}$ for the image of the pair $rs$.

Let $\pi=(R,t)$ be an $F$-pattern with $|R|=k$. Put $V_\pi=[n]\setminus R$ and, for $s\in R$ and $v\in V_\pi$,
\begin{equation}
  U_s=V_\pi\setminus\bigl(F_s\cup\{t_{ss'}:s'\in R\setminus\{s\}\}\bigr),\qquad K_v=\{s\in R:v\in U_s\},\qquad d_\pi(v)=|K_v| .
  \label{eq:pattern-class}
\end{equation}
The sets $K_v$ define a palette class with the colours $R$ on $V_\pi$. Indeed, a point of $\im t$ misses two colours, a point of $\bigcup_sF_s$ misses one, and all others miss none, so at most $k\Delta+\binom k2=O(k^2)$ points are exceptional. The supports have the sizes
\begin{equation}
  |U_s|=n-2k+1-a_s\equiv n-1-a_s\equiv0\pmod2,
  \label{eq:support-size}
\end{equation}
by~\eqref{eq:divisible}. They are different if the degrees $a_s$ are. Let $c(\pi)$ be the mean of the number of colourings over this class.

\begin{proposition}
\label{prop:reserve}
Uniformly over all divisible $F$ on $[n]$ with $\Delta(F)\le k$, $k\asymp n^\kappa$, $0<\kappa<\frac1{100}$,
\begin{equation}
  \TD(K_n\setminus F)=\frac{1+o(1)}{(n)_k}\sum_\pi c(\pi)\,\bigl|\Omega(F[V_\pi],d_\pi)\bigr| ,
  \label{eq:reserve}
\end{equation}
where the sum is over all $F$-patterns $\pi=(R,t)$ with $|R|=k$.
\end{proposition}

The proof is divided into five steps. It uses the idea of~\inp{Section~6} that two of three groups determine the third one. There the three groups are exchangeable. For irregular $F$ they are not, and we use a separate density for each pair of groups.

\subsection{Proof of Proposition~\ref{prop:reserve}}

\emph{Step 1: a reserve of $3k$ points.} Let $R=(R_1,R_2,R_3)$ be a sequence of $3k$ distinct points in three groups of $k$ points, $V'=[n]\setminus R$, $N'=n-3k$ and $F'=F[V']$. Let $\calD$ be a triangle decomposition of $K_n\setminus F$. For a uniformly random $R$ let $t_{rs}$ be the third point of the block through $rs$, if $rs\notin F$. We claim that this defines an $F$-pattern with probability $1-O(k^4/n)$, uniformly in $F$ and $\calD$. The failure probabilities are as follows.
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item A pair of $R$ is in $F$: $O(k^2\Delta/n)$. A block has three points in $R$: $O(k^3/n)$.
  \item Two pairs of $R$ have the same third point: this is impossible for pairs with a common point, and for disjoint pairs it has probability $O(1/n)$. In total $O(k^4/n)$.
  \item $F_r\cap F_s\ne\emptyset$ for some $r\ne s$: $O(k^2\Delta^2/n)$.
  \item $t_{rs}\in F_{r''}$ for some $r''$: this is impossible for $r''\in\{r,s\}$, since $r\,t_{rs}$ is covered, and otherwise it has probability $O(\Delta/n)$. In total $O(k^3\Delta/n)$.
\end{itemize}
Now fix an $F$-pattern $\pi=(R,t)$ with $|R|=3k$. In a decomposition with this pattern the blocks through $r\in R$ that contain no other point of $R$ form a perfect matching $M_r$ of
\[
  U'_r=V'\setminus\bigl(F_r\cup\{t_{rs}:s\in R\setminus\{r\}\}\bigr).
\]
As in~\eqref{eq:support-size}, $|U'_r|=n-6k+1-a_r$ is even. Let $T_i=\bigcup_{r\in R_i}M_r$. It belongs to the palette class $\calT_i$ on $V'$ with the colours $R_i$ and the supports $U'_r$. Let $d^{(i)}$ be the degree list of $\calT_i$, let $c_i=c_i(\pi)>0$ be the mean number of colourings over $\calT_i$, and $f_i(T_i)=\col(T_i)/c_i$. Let $\calD_\pi$ be the set of all $(\calP,T_1,T_2,T_3)$ with $T_i\in\calT_i$, where $T_1,T_2,T_3$ and $F'$ are pairwise disjoint and $\calP$ is a triangle decomposition of $K_{V'}\setminus(F'+T_1+T_2+T_3)$. The graphs $T_i$ need not have colourings. The decompositions with pattern $\pi$ correspond bijectively to the elements of $\calD_\pi$ with a colouring of each $T_i$. Since the colours are named, there is no further factor. With $\Exp_\pi$ for the mean over the uniform law on $\calD_\pi$ this gives
\begin{equation}
  (n)_{3k}\,\TD(K_n\setminus F)=(1+O(k^4/n))\sum_\pi c_1c_2c_3\,|\calD_\pi|\;\Exp_\pi[f_1f_2f_3],
  \label{eq:step1}
\end{equation}
where the summand is defined to be zero if $\calD_\pi=\emptyset$.

\emph{Step 2: we have $\Exp_\pi[f_1f_2f_3]=1+o(1)$ uniformly over all patterns with $\calD_\pi\ne\emptyset$.} Let $\{i,i',l\}=\{1,2,3\}$. Let $\QQ_l$ be the uniform law on the pairs $(T_i,T_{i'})\in\calT_i\times\calT_{i'}$ of disjoint graphs that avoid $F'$, and let
\[
  W_l(T_i,T_{i'})=|\Omega(F'+T_i+T_{i'},d^{(l)})| .
\]
Given $\calP$, $T_i$ and $T_{i'}$, the graph $T_l$ is determined as the rest of the uncovered pairs. So $\sum W_l=|\calD_\pi|$, and under the uniform law on $\calD_\pi$ the pair $(T_i,T_{i'})$ has the density $g_l=W_l/\Exp_{\QQ_l}W_l$ with respect to $\QQ_l$. The list $d^{(l)}$ has the value $k$ outside $O(k^2)$ points, and $F'+T_i+T_{i'}$ has maximum degree $O(k)$. By Corollary~\ref{cor:switch-all} the function $W_l$ satisfies~\eqref{eq:lipschitz} for all switchings of the pair $(T_i,T_{i'})$, with $F_*=F'$. It is not identically zero because $\calD_\pi\neq\emptyset$. So Lemma~\ref{inp:moments} gives $\Exp_{\QQ_l}g_l^4=1+O(k^3/n)$. Since $1\le(\Exp_{\QQ_l}g_l^2)^2\le\Exp_{\QQ_l}g_l^4$, we have $g_l\to1$ in $L^2(\QQ_l)$. By Proposition~\ref{prop:tuples}, $f_i$ and $f_{i'}$ tend to $1$ in $\QQ_l$-probability, and $\Exp_{\QQ_l}[(f_if_{i'})^2]=1+o(1)$.

Each $f_i$ tends to $1$ in probability under the uniform law on $\calD_\pi$, where we choose any $l\ne i$. As the $f_i$ are nonnegative, $\Exp_\pi[f_1f_2f_3]\ge1-o(1)$. For the upper bound write $f_1f_2f_3=\prod_l(f_if_{i'})^{1/2}$ and use Hölder's inequality twice:
\begin{equation}
\begin{split}
  \Exp_\pi[f_1f_2f_3]&\le\prod_{l=1}^3\Bigl(\Exp_{\QQ_l}\bigl[g_l\,(f_if_{i'})^{3/2}\bigr]\Bigr)^{1/3},\\
  \Exp_{\QQ_l}\bigl[g_l\,(f_if_{i'})^{3/2}\bigr]&\le\bigl(\Exp_{\QQ_l}g_l^4\bigr)^{1/4}\bigl(\Exp_{\QQ_l}[(f_if_{i'})^2]\bigr)^{3/4}=1+o(1).
\end{split}
\label{eq:holder-reserve}
\end{equation}

\emph{Step 3: averaging the third colouring.} We have
\[
  c_1c_2|\calD_\pi|\,\Exp_{\QQ_3}[g_3f_1f_2]=\sum_{(T_1,T_2)}\col(T_1)\col(T_2)\,W_3(T_1,T_2),
\]
where the sum is over all disjoint pairs that avoid $F'$. Here $\Exp_{\QQ_3}[g_3f_1f_2]=1+o(1)$. The upper bound is the Cauchy--Schwarz inequality, and the lower bound follows from convergence in probability. So Steps~1 and~2 give
\begin{equation}
  (n)_{3k}\,\TD(K_n\setminus F)=(1+o(1))\sum_\pi c_3(\pi)\sum_{(T_1,T_2)}\col(T_1)\col(T_2)\,W_3(T_1,T_2).
  \label{eq:step3}
\end{equation}
If $\calD_\pi=\emptyset$, both sides have a zero summand.

\emph{Step 4: putting the points of $R_1$ and $R_2$ back.} Let $R_{12}=(R_1,R_2)$, let $\pi_3=(R_3,t|_{R_3})$, which is an $F$-pattern with $k$ points, and let $V''=V_{\pi_3}=V'\cup R_{12}$, so $|V''|=n-k$. Let colourings $(M_r)_{r\in R_{12}}$ of $T_1$ and $T_2$ and a packing $\calP$ counted by $W_3(T_1,T_2)$ be given. Add to $\calP$ the blocks $\{r\}\cup e$ with $r\in R_{12}$, $e\in M_r$ and the blocks $\{r,r',t_{rr'}\}$ with $r,r'\in R_{12}$. This gives a packing $\calP''$ on $V''$ that avoids $F[V'']$. Its free pairs are those of the free leave $T_3$ of $\calP$ and the pairs $r\,t_{rs}$ with $r\in R_{12}$ and $s\in R_3$. So the free degrees are
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $k$ at $r\in R_{12}$, and $(k-1)+1=k$ at $t_{rs}$ with $r\in R_{12}$, $s\in R_3$;
  \item $k-2$ at $t_{ss'}$ with $s,s'\in R_3$, and $k-1$ at the points of $F_s$ with $s\in R_3$;
  \item $k$ at all other points.
\end{itemize}
This is the list $d_{\pi_3}$, and $\calP''\in\Omega(F[V''],d_{\pi_3})$.

Conversely, fix $\pi_3$ and a packing $\calP''\in\Omega(F[V''],d_{\pi_3})$ with free leave $A''$. Let $R_{12}$ be a uniformly random sequence of $2k$ distinct points of $V''$, and put $\calX_3=\bigcup_{s\in R_3}F_s\cup\im t|_{R_3}$, so $|\calX_3|=O(k^2)$. We claim that with probability $1-O(k^4/n)$ the following holds. The sequence $R_{12}$ avoids $\calX_3$. All pairs of $R_{12}$ are covered by blocks of $\calP''$ whose third points are distinct and outside $R_{12}\cup\calX_3$. The $4k$ sets $A''_r$ and $F_r$ $(r\in R_{12})$ are disjoint from each other, from $\calX_3$, from $R_{12}$, and from these third points. Indeed the degrees in $A''+F$ are $O(k)$, and the failures cost
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item $O(k|\calX_3|/n)$ for a sampled point in $\calX_3$;
  \item $O(k^2|\calX_3|/n)$ for a third point of a sampled pair in $\calX_3$, since the pairs with a given third point form a matching;
  \item $O(k\cdot k|\calX_3|/n)$ for a sampled point with a neighbour in $\calX_3$, by summing the degrees over $\calX_3$;
  \item $O(k^4/n)$ for all other failures, as in Step~1 with $A''+F$ in place of $F$.
\end{itemize}
Since $R_{12}$ avoids $\calX_3$, no point of $R_{12}$ is adjacent in $F$ to a point of $R_3$. If the claimed properties hold, choose for every $r\in R_{12}$ a bijection from $A''_r$ to $R_3$. Here $|A''_r|=k$, because $r\notin\calX_3$. There are $(k!)^{2k}$ choices, each of them defines the points $t_{rs}$ and an $F$-pattern $\pi$ that extends $\pi_3$, and the construction above is reversed. So for each $\pi_3$
\begin{equation}
  \sum_{\pi\supset\pi_3}\sum_{(T_1,T_2)}\col(T_1)\col(T_2)\,W_3(T_1,T_2)=(1+O(k^4/n))\,(n-k)_{2k}\,(k!)^{2k}\,\bigl|\Omega(F[V''],d_{\pi_3})\bigr| ,
  \label{eq:step4}
\end{equation}
where $\pi$ runs over the $F$-patterns with a reserve of the form $(R_1,R_2,R_3)$ that extend $\pi_3$.

\emph{Step 5: we have $c(\pi_3)=(1+o(1))\,(k!)^{2k}\,c_3(\pi)$ for all $\pi\supset\pi_3$.} Both numbers are given by~\eqref{eq:palette}, for the colours $R_3$ on $V''$ and on $V'$. Passing from $V'$ to $V''$ has the following effects.
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item The support of each colour grows from $n-6k+1-a_s$ to $n-2k+1-a_s$, that is, by $4k$. So $\prod_s(L_s-1)!!$ is multiplied by $k$ factors, each of which is a product of $2k$ numbers $n-O(k)$. This is $n^{2k^2}(1+O(k^3/n))$.
  \item The sum $D$ of the degrees grows by $4k^2$. So $(D-1)!!$ is multiplied by a product of $2k^2$ numbers $kn(1+O(k/n))$, which is $(kn)^{2k^2}(1+O(k^3/n))$.
  \item The product of the factorials of the degrees gains the factor $(k!)^{2k}$ from the points of $R_{12}$, and the factor $k$ from each of the $2k^2$ points $t_{rs}$ with $r\in R_{12}$, $s\in R_3$, whose degree changes from $k-1$ to $k$. All other degrees remain the same.
\end{itemize}
So the quotient of the two means is $(1+o(1))\,(k!)^{2k}\,k^{2k^2}\,n^{2k^2}(kn)^{-2k^2}=(1+o(1))\,(k!)^{2k}$.

Insert~\eqref{eq:step4} and Step~5 into~\eqref{eq:step3}, and divide by $(n)_{3k}=(n)_k(n-k)_{2k}$. The factors $(k!)^{2k}$ cancel, and we obtain~\eqref{eq:reserve}. \qed

\section{Evaluation, and Proof of Theorem~\ref{thm:main}}
\label{sec:evaluation}

Let $F$ be as in Theorem~\ref{thm:main}, let $\kappa$ be as in~\eqref{eq:kappa}, and let $k\asymp n^\kappa$ be an integer. All $o(1)$ below are uniform over these $F$ and over all $F$-patterns $\pi=(R,t)$ with $|R|=k$. Put
\[
  N=n-k,\qquad L=N-k+1,\qquad\rho=\sum_{s\in R}a_s\le k\Delta,\qquad\mu=\binom k2,\qquad\lambda=\log N .
\]
We compute $\log(c(\pi)|\Omega(F[V_\pi],d_\pi)|)$. It turns out to depend on $\pi$ only through $\rho$, and the terms with $\rho$ cancel.

\subsection{Parameters}

The supports have the sizes $L_s=L-a_s$, by~\eqref{eq:support-size}. Since $R$ contains no edge of $F$, exactly $\rho$ edges are lost when we pass to $F_*:=F[V_\pi]$. In the notation of Section~\ref{sec:removal}, with $d=d_\pi$,
\begin{equation}
  D_0=\sum_sL_s=kL-\rho,\qquad M=m-\rho,\qquad D_1=D_0+2M=kL+2m-3\rho,\qquad h:=\frac{D_1}N .
  \label{eq:parameters}
\end{equation}
Each point of $V_\pi$ has at most one neighbour in $R$. A point with a neighbour in $R$ loses one free and one forbidden degree. So the final list is
\begin{equation}
  \delta_v=k+a_v-2\cdot\one\Bigl[v\in\bigcup_{s\in R}F_s\cup\im t\Bigr]\qquad(v\in V_\pi).
  \label{eq:final-list}
\end{equation}
It has the parity of $k+n-1\equiv N-1$. By divisibility $\frac13(\binom n2-m)$ is an integer. Subtracting $\mu+\frac12D_0$, which is an integer because the $L_s$ are even, we get
\begin{equation}
  \frac13\Bigl(\binom n2-m\Bigr)-\mu-\frac{D_0}2=\frac{N(N-1)-D_1}6=:I .
  \label{eq:level}
\end{equation}
So $6\mid N(N-1)-D_1$. The maximum degree of $F_*$ is at most $\Delta\le n^\alpha$, and by~\eqref{eq:kappa} $\Dp^3/k$, respectively $\Dp^2/k$, is at most a negative power of $n$. If the degrees of $F$ differ by at most $C$, those of $F_*$ differ by at most $C+1$. So Proposition~\ref{prop:removal} applies. Theorem~\ref{thm:pinning} applies to $\delta$ with any $\kappa_0<\kappa$, since all deviations of $\delta_v$ from $h$ are $O(X)$ with $X$ as in Section~\ref{sec:removal}.

\subsection{Collecting the factors}

Multiply~\eqref{eq:palette}, \eqref{eq:removal} and~\eqref{eq:pinning}. The products $\prod_v\delta_v!$ and $\prod_vd_v!$ cancel. Also $D_1!/D_1!!=(D_1-1)!!$ and $D_0!!/(D_0-1)!!=(1+o(1))\sqrt{\pi D_0/2}$. With $\Vs=\sum_{v\in V_\pi}(\delta_v-h)^2$ and the degrees $\varphi_v$ of $F_*$ we get
\begin{equation}
\begin{split}
  \log\bigl(c(\pi)\,|\Omega(F_*,d_\pi)|\bigr)={}&\log a_I(N)+(N-1)\log2+\log(D_1-1)!!-D_1\lambda\\
  &+\tfrac12\log\tfrac{\pi D_0}2+\sum_{s\in R}\log(L_s-1)!!+\frac{k+h}4\\
  &-\frac\Vs{4N}-\frac{\Vs^2}{4N^2h^2}+\frac1N\Bigl[M+\sum_v\binom{\varphi_v}2-\frac{M^2}N-t_3(F_*)\Bigr]+o(1).
\end{split}
\label{eq:collected}
\end{equation}

\emph{The last line.} At most $O(k^2)$ points are deleted or have a neighbour in $R$ or belong to $\im t$. Changing the degrees there by $O(1)$ and omitting $k$ points changes the sums of squares of degrees by $O(k^2\Dp^2)=o(n)$. Hence
\begin{align*}
  \frac\Vs{4N}&=\frac1{4n}\sum_{v}\Bigl(a_v-\frac{2m}n\Bigr)^2+o(1)=\frac1{4n}\sum_va_v^2-\frac{m^2}{n^2}+o(1),\\
  \frac{M+\sum_v\binom{\varphi_v}2}N&=\frac1{2N}\sum_v\varphi_v^2=\frac1{2n}\sum_va_v^2+o(1),\qquad\frac{M^2}{N^2}=\frac{m^2}{n^2}+o(1).
\end{align*}
Moreover $\Vs^2/(N^2h^2)=O(X^4/k^2)=o(1)$. At most $k\Delta^2$ triangles of $F$ are lost, so $t_3(F_*)/N=t_3(F)/n+o(1)$. The terms $m^2/n^2$ cancel, and the last line of~\eqref{eq:collected} is
\begin{equation}
  \frac1{4n}\sum_va_v^2-\frac{t_3(F)}n+o(1).
  \label{eq:last-line}
\end{equation}

\emph{The number of packings.} Let $D=D_1$ and $p=D/(N(N-1))=h/(N-1)$, so $Q:=I/B_N=1-p$ and $B_N-I=D/6$. Theorem~\ref{inp:partial} and Stirling's formula, with $\binom N3/B_N=N-2$, give
\begin{equation}
\begin{split}
  \log a_I(N)={}&I\bigl(\log(N-2)-\log Q-2\bigr)-\tfrac D2\log p-\tfrac12\log(2\pi I)-\tfrac32\log p\\
  &+(N+1)f(Q)+\gpk(Q)+o(1).
\end{split}
\label{eq:aI-stirling}
\end{equation}
The functions~\eqref{eq:f-g} satisfy $f(1)=\frac5{12}-\frac12\log2$, $f'(1)=\frac1{12}$ and $\gpk(Q)=\log p+\log2-\frac{11}{72}+O(p)$. Table~\ref{tab:terms} contains the resulting values. All errors are $o(1)$, because $h^3=o(N)$.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}ll@{}}
\toprule
Term & Value up to $o(1)$ \\
\midrule
$I\log(N-2)$ & $I\lambda-\frac N3+\frac h3$ \\
$-I\log Q$ & $\frac D6-\frac{h^2}{12}$ \\
$-2I$ & $-\frac{N^2-N}3+\frac D3$ \\
$-\frac D2\log p$ & $-\frac D2(\log D-2\lambda)-\frac h2$ \\
$-\frac12\log(2\pi I)$ & $-\lambda-\frac12\log\frac\pi3$ \\
$(N+1)f(Q)$ & $(N+1)\bigl(\frac5{12}-\frac12\log2\bigr)-\frac h{12}$ \\
$-\frac32\log p+\gpk(Q)$ & $-\frac12(\log h-\lambda)+\log2-\frac{11}{72}$ \\
\bottomrule
\end{tabular}
\caption{The terms of~\eqref{eq:aI-stirling}, for $6I=N(N-1)-D$ and $h=D/N$ with $h\to\infty$ and $h^3=o(N)$.}
\label{tab:terms}
\end{table}

\emph{The double factorials.} We have $\log(D-1)!!=\frac D2(\log D-1)+\frac12\log2+o(1)$. Since $\sum_sL_s\log(1-\frac{a_s}L)=-\rho+O(k\Delta^2/N)$,
\[
  \sum_{s\in R}\log(L_s-1)!!=\tfrac12\bigl(D_0\log L-\rho-D_0\bigr)+\tfrac k2\log2+o(1).
\]

\emph{Sum.} In the sum of all terms $\frac D2\log D$, $D\lambda$ and $\frac D2$ cancel. The coefficient of $h$ is $\frac13-\frac12-\frac1{12}+\frac14=0$. Since $D_0/(Nh)\to1$,
\[
  \tfrac12\log\tfrac{\pi D_0}2-\tfrac12\log h-\tfrac12\lambda=\tfrac12\log\tfrac\pi2+o(1).
\]
The constants are $\frac5{12}-\frac{11}{72}=\frac{19}{72}$ and $-\frac12\log\frac\pi3+\frac12\log\frac\pi2=\frac12\log\frac32$, and the multiples of $\log2$ without a factor $N$ or $k$ cancel. So the constants add up to $C_0$. Apart from $-\frac{N^2-N}3$, which we keep, the terms linear in $N$ are $-\frac N3+\frac{5N}{12}+\frac N2\log2=cN$. We get
\begin{equation}
\begin{split}
  \log\bigl(c(\pi)\,|\Omega(F_*,d_\pi)|\bigr)={}&I\lambda-\frac{N^2-N}3+cN+C_0-\frac{h^2}{12}+\frac{D_0}2(\log L-1)-\frac\rho2\\
  &+\frac k2\log2+\frac k4+\frac1{4n}\sum_va_v^2-\frac{t_3(F)}n+o(1).
\end{split}
\label{eq:summand}
\end{equation}

\subsection{The sum over the patterns}

For a uniform sequence $R$ of $k$ distinct points and a uniform injection $t$ from the pairs of $R$ to $[n]\setminus R$ the conditions for an $F$-pattern fail with probability $O(k^2\Delta^2/n+k^2\cdot k\Delta/n)=O(k^4/n)$. So there are $(1+O(k^4/n))\,(n)_k(N)_\mu$ patterns, and $\log(N)_\mu=\mu\lambda+o(1)$. If~\eqref{eq:summand} does not depend on $\pi$ up to $o(1)$, then Proposition~\ref{prop:reserve} gives
\begin{equation}
  \log\TD(K_n\setminus F)=\mu\lambda+\log\bigl(c(\pi)\,|\Omega(F_*,d_\pi)|\bigr)+o(1).
  \label{eq:TD-log}
\end{equation}

\emph{The coefficient of $\lambda$.} We have $\log L=\lambda-\frac{k-1}N+O(\frac{k^2}{N^2})$, and so $\frac{D_0}2\log L=\frac{D_0}2\lambda-\frac{k(k-1)}2+o(1)$. By~\eqref{eq:level} the coefficient of $\lambda$ on the right-hand side of~\eqref{eq:TD-log} is
\[
  I+\frac{D_0}2+\mu=\frac{n(n-1)}6-\frac m3 .
\]
The terms with $\rho$ cancel exactly. Now $\lambda=\log n-\frac kn-\frac{k^2}{2n^2}+O(\frac{k^3}{n^3})$ gives
\begin{equation}
  \Bigl(\frac{n(n-1)}6-\frac m3\Bigr)\lambda=\Bigl(\frac{n(n-1)}6-\frac m3\Bigr)\log n-\frac{nk}6+\frac k6-\frac{k^2}{12}+\frac{km}{3n}+o(1).
  \label{eq:lambda-n}
\end{equation}

\emph{The remaining terms.} We have $-\frac{D_0}2-\frac\rho2=-\frac{kL}2=-\frac{nk}2+k^2-\frac k2$, so $\rho$ also disappears here. This shows that~\eqref{eq:summand} does not depend on $\pi$ up to $o(1)$. By~\eqref{eq:parameters}, $h=k+\frac{2m}n+O(\frac{k^2}n)$ and hence
\[
  \frac{h^2}{12}=\frac{k^2}{12}+\frac{km}{3n}+\frac{m^2}{3n^2}+o(1).
\]
Insert $N=n-k$ in $-\frac{N^2-N}3+cN$. Table~\ref{tab:cancel} lists the coefficients of all remaining monomials.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
Monomial & Contributions & Sum \\
\midrule
$nk$ & $\frac23-\frac12-\frac16$ & $0$ \\
$k^2$ & $-\frac13-\frac1{12}+1-\frac12-\frac1{12}$ & $0$ \\
$k$ & $-\frac13-\frac1{12}-\frac12+\frac12+\frac14+\frac16$ & $0$ \\
$k\log2$ & $-\frac12+\frac12$ & $0$ \\
$km/n$ & $\frac13-\frac13$ & $0$ \\
$m^2/n^2$ & $-\frac13$ & $-\frac13$ \\
$n^2$ and $n$ & $-\frac13n^2$ and $(\frac13+c)n$ & $-\frac{n(n-1)}3+cn$ \\
\bottomrule
\end{tabular}
\caption{The coefficients in~\eqref{eq:TD-log} after the substitution $N=n-k$.}
\label{tab:cancel}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Adding the terms of Table~\ref{tab:cancel} to the first term on the right-hand side of~\eqref{eq:lambda-n}, to $C_0$ and to~\eqref{eq:last-line} we get
\[
  \log\TD(K_n\setminus F)=L_n+cn+C_0-\frac m3\log n+\frac1{4n}\sum_va_v^2-\frac{m^2}{3n^2}-\frac{t_3(F)}n+o(1),
\]
uniformly over all $F$ as in the theorem. This is~\eqref{eq:main}.
\end{proof}

The term $-\frac{m^2}{3n^2}$ comes from $-\frac{h^2}{12}$, that is, from the number of packings. The two terms $\pm\frac{m^2}{n^2}$ from the variance of the final list and from the mean forbidden degree have cancelled.

\section{Averages over Regular Graphs}
\label{sec:regular}

In this section $f$ and $n$ satisfy~\eqref{eq:div-regular}, and $\Exp$ is the mean over the uniform law on $\calG(n,f)$.

\begin{lemma}
\label{lem:mean-triangles}
If $n$ is large and $1\le f\le n^{1/3}$, then $\Exp\,t_3(F)\le\frac43f^3$.
\end{lemma}

\begin{proof}
Let $E_0$ be a set of at most two pairs and $xy\notin E_0$. We claim that $\Prob(xy\in F\mid E_0\subseteq F)\le2f/n$ if the condition has positive probability. Let $G\in\calG(n,f)$ contain $E_0$ and $xy$. Consider the ordered edges $(u,v)$ of $G$ with $uv\notin E_0$, $\{u,v\}\cap\{x,y\}=\emptyset$ and $xu,yv\notin G$, and replace $xy,uv$ by $xu,yv$. At most $4+4f+2f^2$ of the $nf$ ordered edges are excluded, so there are at least $nf/2$ choices. Every result contains $E_0$ and arises at most $f^2$ times, because $u$ is one of the $f$ neighbours of $x$ and $v$ is one of the $f$ neighbours of $y$. This proves the claim. If the condition has probability zero, then so has the event that $F$ contains $E_0+xy$. So a given triangle is contained in $F$ with probability at most $(2f/n)^3$, and there are at most $n^3/6$ triangles.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean}(c)]
By Lemma~\ref{lem:mean-triangles} and Markov's inequality, $t_3(F)>\epsilon_nn$ for a proportion of at most $\frac43f^3/(n\epsilon_n)$ of the graphs. For all others $\ee^{-t_3(F)/n}=1+O(\epsilon_n)$, and Corollary~\ref{cor:regular} applies. For $f\le n^\alpha$ with $\alpha<\frac1{200}$ and $\epsilon_n=n^{-1/2}$ the proportion tends to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean}(a) for $f\le n^\alpha$, $\alpha<\frac1{200}$]
The estimate in Corollary~\ref{cor:regular} is uniform in $F$. So the mean of $\TD(K_n\setminus F)$ is $(1+o(1))\,\calA(n,f)\,\Exp\,\ee^{-t_3(F)/n}$, and $1-\frac{4f^3}{3n}\le\Exp\,\ee^{-t_3(F)/n}\le1$ by Lemma~\ref{lem:mean-triangles}.
\end{proof}

For larger $f$ we use a different argument. It needs only Section~\ref{sec:pinning}, Theorem~\ref{inp:partial} and the number of regular graphs, and no reserve, no colourings and no forbidden graph. Let $\kappa_0>0$ be fixed and $n^{\kappa_0}\le f\le n^{1/3-\varepsilon}$. A packing with $I=\frac{n(n-1)-nf}6$ blocks on $[n]$ whose graph of uncovered pairs is $f$-regular is the same as a triangle decomposition of $K_n\setminus F$ for exactly one $F\in\calG(n,f)$. So
\begin{equation}
  \Exp\,\TD(K_n\setminus F)=\frac{|\Omega(\emptyset,(f,\dots,f))|}{|\calG(n,f)|}
  \label{eq:mean-exact}
\end{equation}
holds exactly. By~\eqref{eq:div-regular} the constant list satisfies~\eqref{eq:window} with $N=n$, $h=f$, $D=nf$ and $\Vs=0$. Theorem~\ref{thm:pinning} gives
\begin{equation}
  |\Omega(\emptyset,(f,\dots,f))|=(1+o(1))\,a_I(n)\,2^{n-1}\frac{(nf)!}{n^{nf}(f!)^n}\,\ee^{(f+1)/4}.
  \label{eq:numerator}
\end{equation}
By a theorem of McKay and Wormald~\cite[Corollary~5.3]{McKayWormald1991}, for $1\le f=o(\sqrt n)$ and even $nf$,
\begin{equation}
  |\calG(n,f)|=\frac{(nf)!}{(nf/2)!\,2^{nf/2}(f!)^n}\exp\Bigl(-\frac{f^2-1}4-\frac{f^3}{12n}+O\Bigl(\frac{f^2}n\Bigr)\Bigr).
  \label{eq:regular-graphs}
\end{equation}
Since $(nf/2)!\,2^{nf/2}=(nf)!!$, $\frac{f+1}4+\frac{f^2-1}4=\frac{f(f+1)}4$ and $f^3=o(n)$, the quotient is
\begin{equation}
  \Exp\,\TD(K_n\setminus F)=(1+o(1))\,a_I(n)\,2^{n-1}(nf)!!\;n^{-nf}\,\ee^{f(f+1)/4}.
  \label{eq:mean-aI}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mean}(b)]
Insert the values of Table~\ref{tab:terms} with $N=n$, $D=nf$, $h=f$ into the right-hand side of~\eqref{eq:mean-aI}, and use $\log(nf)!!=\frac{nf}2(\log(nf)-1)+\frac12\log(\pi nf)+o(1)$. All terms with $\log f$ cancel. The coefficient of $\log n$ is $I=\frac{n(n-1)}6-\frac{nf}6$. The other coefficients are
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item for $n^2$: $-\frac13$, and for $n$: $\frac13-\frac13+\frac5{12}+\frac12\log2=\frac13+c$, which together give $-\frac{n(n-1)}3+cn$;
  \item for $nf$: $\frac16+\frac13-\frac12=0$, and for $f$: $\frac13-\frac12-\frac1{12}+\frac14=0$;
  \item for $f^2$: $-\frac1{12}+\frac14=\frac16$;
  \item for $1$: $\frac5{12}-\frac{11}{72}-\frac12\log\frac\pi3+\frac12\log\pi+\bigl(1-1-\frac12\bigr)\log2=C_0$.
\end{itemize}
This is $\log\calA(n,f)$. In this evaluation, with fixed $\kappa_0>0$, the errors are $O(f^3/n)$. For the mean itself we only have the error $o(1)$ of Theorem~\ref{thm:pinning}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean}(a) in general]
Choose $\kappa_0'$ and $\alpha$ with $0<\kappa_0'<\alpha<\frac1{200}$. For $f\le n^\alpha$ the statement is already proved. For $n^{\kappa_0'}\le f\le n^{1/3-\varepsilon}$ it follows from~\eqref{eq:mean-aI} and part~(b), with $\kappa_0'$ in place of $\kappa_0$.
\end{proof}

On the common range $n^{\kappa'_0}\le f\le n^\alpha$ the two proofs of~(a) are different, but both use Theorems~\ref{inp:partial} and~\ref{thm:pinning}. Their agreement checks the factor $\ee^{f^2/6}$ and the constant. It gives no information about the coefficient of $t_3(F)$, because $t_3(F)/n\to0$ for typical $F$. For $f$ below every fixed power of $n$, for example for bounded $f$, we do not prove a formula with $a_I(n)$, since Theorem~\ref{inp:partial} does not cover this range. In that range $\calA(n,f)$ is defined by the closed form~\eqref{eq:Anf}.

\begin{remark}[Irregular degrees]
\label{rem:irregular-mean}
The same comparison is possible for irregular lists in a restricted range. Let $a=(a_v)$ be a graphical list on $[n]$ that satisfies~\eqref{eq:divisible}, with mean $h=2m/n$ in $[n^{\kappa_0},n^{1/3-\varepsilon}]$ and $|a_v-h|\le C\sqrt{h\log n}$. The mean of $\TD(K_n\setminus F)$ over all graphs $F$ with the degrees $a$ is $|\Omega(\emptyset,a)|$ divided by the number of these graphs. That number is $\frac{(2m)!}{m!\,2^m\prod_va_v!}\exp(-\Lambda-\Lambda^2+o(1))$ with $\Lambda=\frac1{2m}\sum_v\binom{a_v}2$ by~\cite[Theorem~5.2]{McKayWormald1991}, because $\max_va_v^4=o(nh)$. Let $\mathsf v=\frac1n\sum_v(a_v-h)^2$. Then $\Lambda+\Lambda^2=\frac14((h+\frac{\mathsf v}h)^2-1)$, and with~\eqref{eq:pinning} the exponent is
\[
  \frac{h+1}4-\frac{\mathsf v}4-\frac{\mathsf v^2}{4h^2}+\frac{(h+\mathsf v/h)^2-1}4=\frac{h+\mathsf v+h^2}4=\frac1{4n}\sum_va_v(a_v+1).
\]
Together with $-\frac{h^2}{12}-\frac h4$ from Table~\ref{tab:terms} this is $\frac1{4n}\sum_va_v^2-\frac{m^2}{3n^2}$, in agreement with~\eqref{eq:AF}. We use this only as a check, and we make no claim for lists outside the stated range.
\end{remark}

\section{Proofs of the Corollaries}
\label{sec:applications}

\begin{proof}[Proof of Corollary~\ref{cor:regular}]
This is Theorem~\ref{thm:main}(ii) with $C=0$ and~\eqref{eq:Anf}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:partial}]
Let $F$ be the graph of all pairs that are covered by $\calQ$. Each block contributes three edges, and different blocks have no common edge. So $m=3b$, $a_v=2r_v\le n^\alpha$ and $t_3(F)=t_3(\calQ)$. Since $n\equiv1,3\pmod6$, the degrees $a_v$ are even like $n-1$, and $3$ divides both $\binom n2$ and $m$. So $F$ is divisible. The Steiner triple systems that contain $\calQ$ correspond to the triangle decompositions of $K_n\setminus F$. By Theorem~\ref{thm:main}(i) for $F$ and for the empty graph
\[
  \Prob(\calQ\subseteq\mathbf S)=\frac{\TD(K_n\setminus F)}{S_n}=(1+o(1))\,n^{-b}\exp\Bigl(\frac1{4n}\sum_v4r_v^2-\frac{9b^2}{3n^2}-\frac{t_3(\calQ)}n\Bigr).
\]
This is~\eqref{eq:partial-prob}. Now let $r=\max_vr_v$ and suppose that $br=o(n)$. Then $\sum_vr_v^2\le r\sum_vr_v=3br=o(n)$, and $b=o(n)$. A graph with degrees $a_v$ has at most $\frac13\sum_v\binom{a_v}2$ triangles, so $t_3(\calQ)\le\frac23\sum_vr_v^2=o(n)$.
\end{proof}

If the numbers $r_v$ differ by $O(1)$, then Theorem~\ref{thm:main}(ii) applies, and~\eqref{eq:partial-prob} holds for every fixed $\alpha<\frac1{200}$. For $b$ pairwise disjoint triples we have $\sum_vr_v^2=3b$ and $t_3(\calQ)=b$, which gives the example after Corollary~\ref{cor:partial}.

\begin{proof}[Proof of Corollary~\ref{cor:parallel}]
There are $n!/(6^{n/3}(n/3)!)$ partitions of $[n]$ into triples. By the case $b=n/3$ of the example, each of them consists of blocks of a random system with probability $(1+o(1))\,n^{-n/3}\,\ee^{2/3-1/3}$, uniformly. By Stirling's formula
\[
  \frac{n!}{6^{n/3}(n/3)!}\;n^{-n/3}=(1+o(1))\,\frac{\sqrt{2\pi n}}{\sqrt{2\pi n/3}}\cdot\frac{(n/\ee)^n}{6^{n/3}\,(n/3\ee)^{n/3}\,n^{n/3}}=(1+o(1))\,\sqrt3\,\Bigl(\frac n{2\ee^2}\Bigr)^{n/3}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gdd}]
A $3$-GDD of type $g^{n/g}$ with given groups is a triangle decomposition of $K_n\setminus F$, where $F$ is the disjoint union of the $n/g$ complete graphs on the groups. This graph is regular of degree $f=g-1$. The conditions~\eqref{eq:div-regular} are $n\equiv g\pmod2$ and $6\mid n(n-g)$. We have $t_3(F)=\frac ng\binom g3$, and so
\[
  \frac{f^2}6-\frac{t_3(F)}n=\frac{(g-1)^2}6-\frac{(g-1)(g-2)}6=\frac{g-1}6 .
\]
Insert this into Corollary~\ref{cor:regular}.
\end{proof}

If the groups are not given, the number of $3$-GDDs of type $g^{n/g}$ on $[n]$ is the number in Corollary~\ref{cor:gdd} multiplied by $n!/((g!)^{n/g}(n/g)!)$. For $g=2$ the corollary says that the complement of a perfect matching has $(1+o(1))\,\calA(n,1)$ triangle decompositions. This can also be seen directly, see Section~\ref{sec:exact-identities}.

\section{Consistency Checks}
\label{sec:checks}

The proofs in this paper do not depend on any computation. This section describes identities and numerical checks that test the formula and the bookkeeping. They do not verify asymptotic statements. A verification script, a program for exact counts and the data are archived together with the source of the paper.

\subsection{Exact identities}
\label{sec:exact-identities}

\emph{One point removed.} Let $n+1\equiv1,3\pmod6$. Deleting one point from a Steiner triple system on $n+1$ points leaves a triangle decomposition of $K_n\setminus P$, where $P$ is a perfect matching. All perfect matchings are equivalent, so
\begin{equation}
  \TD(K_n\setminus P)=\frac{S_{n+1}}{(n-1)!!}
  \label{eq:one-point}
\end{equation}
exactly. With the asymptotic formula for $S_{n+1}$ on the right-hand side one obtains $(1+o(1))\calA(n,1)$, with the factor $\ee^{1/6}=\ee^{f^2/6}$ for $f=1$. For $n=12$ both sides of~\eqref{eq:one-point} are $115200$.

\emph{Two points removed.} Let $n+2\equiv1,3\pmod6$. Delete two points $x,y$, and let $z$ be the third point of the block through them. The blocks through $x$ and through $y$ define perfect matchings $P$ and $Q$ of the set $[n]\setminus\{z\}$ without a common edge. Hence
\begin{equation}
  S_{n+2}=\sum_{z\in[n]}\ \sum_{(P,Q)}\TD(K_n\setminus(P\cup Q)),
  \label{eq:two-points}
\end{equation}
where the inner sum is over all ordered pairs of disjoint perfect matchings of $[n]\setminus\{z\}$. The graph $F=P\cup Q$ is \emph{irregular}: $z$ is isolated and all other degrees are $2$. All its components are isolated points and even cycles of length at least $4$, so $t_3(F)=0$, and all these graphs have the same main term. The number of common edges of two independent random perfect matchings is asymptotically Poisson with mean $\frac12$, so there are $(1+o(1))\,\ee^{-1/2}((n-2)!!)^2$ pairs $(P,Q)$. The degree terms in~\eqref{eq:AF} are $\frac{n-1}n-\frac{(n-1)^2}{3n^2}\to\frac23$, and with this value~\eqref{eq:two-points} is consistent with the formula for $S_{n+2}$ up to a factor $1+o(1)$. This is a check of the terms for irregular degrees at constant order. Different unions $P\cup Q$ occur with different multiplicities, so~\eqref{eq:two-points} determines a weighted sum and not the individual numbers. We computed all terms for $n=7,11,13$. For instance
\[
  S_{13}=11\,\bigl(2\cdot181440\cdot200+4\cdot37800\cdot240\bigr)=1197504000,
\]
where $200$ and $240$ are the values of $\TD(K_{11}\setminus F)$ for $F=C_{10}$ and $F=C_4\sqcup C_6$. For $n=13$ the four types of unions give $S_{15}=60281712691200$ correctly.

\emph{Two blocks.} In a uniformly random labelled Steiner triple system two given triples with exactly one common point are both blocks with probability $\frac1{(n-2)(n-4)}$, and two given disjoint triples with probability $\frac{n-7}{(n-2)(n-4)(n-5)}$. The terms of order $1/n$ in the logarithms of these probabilities agree with those of~\eqref{eq:partial-prob}. Since Theorem~\ref{thm:main} has an error $o(1)$ without a rate, it neither implies nor is tested by such statements about differences of order $1/n$. They are only suggestive.

A comparison that the theorem does resolve is that of $F=C_n$ with $F=\frac n3K_3$ for $n\equiv3\pmod6$. The degrees are the same, and the quotient of the two numbers of decompositions tends to $\ee^{1/3}$.

\subsection{Exact counts for small orders}

We computed $\TD(K_n\setminus F)$ exactly for $63$ graphs with $n\le16$ by an exhaustive search. $56$ of them were chosen for a comparison with the formula. They are the empty graph for $n=7,9$, all $17$ types of $2$-regular graphs on $15$ points, $18$ cubic graphs on $16$ points, of which $15$ were sampled at random, $12$ sampled graphs with $15$ edges and even degrees on $15$ points, a perfect matching on $12$ points, and three graphs with six edges for each of $n=9$ and $n=13$. The other seven are the graphs needed for~\eqref{eq:two-points}. The counts pass all exact identities stated above.

Table~\ref{tab:residuals} shows the range of $\log\TD(K_n\setminus F)-\log(\calA(F)\ee^{-t_3(F)/n})$. These orders are far from the asymptotic range. The quantities $f/n$ and $f^3/n$ are not small, and for the disjoint union of four copies of $K_4$ on $16$ points the difference is $1.10$. We report the numbers as a finite-size comparison. They support the size of the main term. They do not determine the coefficient of $t_3(F)/n$ or any other coefficient of order $1/n$, and we draw no such conclusion from them.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llrrr@{}}
\toprule
$n$ & Graphs $F$ & Number & Minimum & Maximum \\
\midrule
$9$ & irregular, $6$ edges & $3$ & $-0.119$ & $0.352$ \\
$12$ & perfect matching & $1$ & $0.164$ & $0.164$ \\
$13$ & irregular, $6$ edges & $3$ & $0.157$ & $0.304$ \\
$15$ & $2$-regular, all types & $17$ & $-0.041$ & $0.101$ \\
$15$ & irregular, $15$ edges, even degrees, sampled & $12$ & $0.085$ & $0.595$ \\
$16$ & cubic, sampled & $15$ & $0.160$ & $0.290$ \\
$16$ & cubic, three structured graphs & $3$ & $0.184$ & $1.100$ \\
\bottomrule
\end{tabular}
\caption{Rounded extreme values of the logarithm of $\TD(K_n\setminus F)$ divided by the main term of Theorem~\ref{thm:main}, for the exact counts with $F\neq\emptyset$ that were chosen for this comparison.}
\label{tab:residuals}
\end{table}

\subsection{The bookkeeping}

\emph{Telescoping.} The identities~\eqref{eq:telescope}, \eqref{eq:triangles} and the two factorial products in Section~\ref{sec:removal} were checked in exact arithmetic for $200$ random orders of the edges of each of $64$ graphs, including $C_4$, $K_4$ and $K_4$ minus an edge.

\emph{Marginal relations.} The relations~\eqref{eq:marg-L} and~\eqref{eq:marg-B} for $\widehat M$ were evaluated by complete summation for irregular graphs $\Fs$ with many triangles and lists $d$ that satisfy the necessary parity and divisibility conditions, with $N$ up to $60001$. This is a test of the algebra of~\eqref{eq:Psi}. It involves no packings. The relative residuals, multiplied by $N$, were at most $0.08$, below $\frac{X\Delta}h+\frac{h^2}N$ in every case. Without the term $t_3(\Gamma\cup\Fs)-t_3(\Fs)$, the four per-size maxima of the scaled residual of the second relation ranged from $4.0029$ to $5.0368$ (while individual scaled absolute residuals reached down to $2.96585$ at $N=40001$).

\emph{Evaluation.} Section~\ref{sec:evaluation} was checked by evaluating the unsimplified product of $(N)_\mu$ and the main terms of~\eqref{eq:palette}, \eqref{eq:removal}, \eqref{eq:pinning} and~\eqref{eq:inp-partial} with exact integer parameters, the exact reduced degrees, the exact variance $\Vs$, and the exact number of triangles of $F[V_\pi]$. The terms are of size $n^2\log n$ and cancel almost completely, so high precision is necessary. We used at least $145$ decimal digits and repeated each evaluation with $55$ more. Table~\ref{tab:ledger} gives the logarithm of this product minus $\log(\calA(F)\ee^{-t_3(F)/n})$, for the empty graph and for the irregular graph
\[
  F=(5p+1)K_3\sqcup3pK_5,\qquad n=30p+3,\qquad p=10^{125e},\qquad k=10^e ,
\]
where $r$ points of the reserve are in different triangles and the other $k-r$ are in different copies of $K_5$. For $0<r<k$ the supports have two different sizes. The results for $r=0,k/2,k$ agree to all digits shown. This checks the algebra of the main terms and not the asymptotic formulas that enter.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrr@{}}
\toprule
$F$ and $n$ & $k$ & Difference of the logarithms \\
\midrule
$\emptyset$, $n=10^{18}+3$ & $100$ & $-1.19272\cdot10^{-11}$ \\
$\emptyset$, $n=10^{18}+3$ & $1000$ & $-1.24418\cdot10^{-7}$ \\
$\emptyset$, $n=10^{30}+3$ & $100$ & $-1.19272\cdot10^{-23}$ \\
$\emptyset$, $n=10^{30}+3$ & $1000$ & $-1.24418\cdot10^{-19}$ \\
$(5p+1)K_3\sqcup3pK_5$, $p=10^{125}$ & $10$ & $-0.132661422$ \\
$(5p+1)K_3\sqcup3pK_5$, $p=10^{250}$ & $100$ & $-0.014802966$ \\
$(5p+1)K_3\sqcup3pK_5$, $p=10^{375}$ & $1000$ & $-0.001498003$ \\
\bottomrule
\end{tabular}
\caption{Unsimplified main terms compared with the closed form.}
\label{tab:ledger}
\end{table}

For $F=\emptyset$ the difference is about $-k^4/(8n)$, and for the irregular example about $-\frac32k^{-1}$, in accordance with the error terms in Section~\ref{sec:evaluation}. The two sides of Theorem~\ref{thm:mean}(b), with $a_I(n)$ replaced by the main term of~\eqref{eq:inp-partial}, were compared in the same way. The logarithm of the right-hand side minus that of $\calA(n,f)$ is $-\frac{f^3}{36n}$ to leading order.

\subsection{Formalization in Lean~4}
\label{sec:lean}

All ten main statements of version~2.0 (Theorem~\ref{thm:main}(i) and~(ii), Corollary~\ref{cor:regular}, Theorem~\ref{thm:mean}(a), (b), and~(c), Corollary~\ref{cor:partial} in both the general and special cases, Corollary~\ref{cor:parallel}, and Corollary~\ref{cor:gdd}), together with the supporting propositions and lemmas of Sections~\ref{sec:inputs}--\ref{sec:applications} (excluding paper-only Lemmas~\ref{lem:hom-contraction} and~\ref{lem:palette-rate} added in version~2.1), have been formally verified in Lean~4.37.0 over Mathlib~v4.37.0. The formalization is archived at \url{https://github.com/jameskurz-personal/triangle-decompositions-nearly-complete-graphs} and in the Zenodo archive (concept DOI \url{https://doi.org/10.5281/zenodo.25703383}).

The \texttt{TdHost} package comprises $125$ Lean files ($29{,}117$ lines; $1{,}114$ source theorem and lemma declarations in \texttt{TdHost/**}) and pins the companion Lean~4.37.0 library \texttt{StsV4} of~\STSP\ (version~5.0, commit \texttt{61e1526307b8a7b398685c0305e6d49ef5ec5947}) via Lake. A standalone Mathlib-only specification file \texttt{TdHostChallenge.lean} states all ten main results directly over Mathlib's \texttt{SimpleGraph (Fin n)} and \texttt{Finset}, with no project imports. Every proof in \texttt{TdHost}, \texttt{TdHostSolution}, \texttt{TdHostAudit}, and \texttt{TdHostAxiomSweep} builds with \texttt{lake build --wfail}, passes single-threaded \texttt{leanchecker} kernel replay, and passes a full-project axiom sweep (\texttt{TdHostAxiomSweep.lean}) reaching $72{,}453$ constants in total across \texttt{TdHost}, \texttt{StsV4}, and Mathlib (including all $3{,}688$ project constants) and verifying dependence strictly on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. An independent kernel comparator (\texttt{scripts/KernelComparator.lean}) verifies definitional equality of all $10/10$ theorem statements between \texttt{TdHostChallenge} and \texttt{TdHostSolution}. Remark~\ref{rem:irregular-mean} is formalized only at the level of its algebraic identity (\texttt{irregular\_exponent}); the irregular-degree graph count itself is not formalized.

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result in paper & Lean declaration & Module (\texttt{TdHost.*} / root) \\
\midrule
Theorem~\ref{thm:main}(i) & \texttt{PalomarTdHost.main\_thm\_1\_1\_i} & \texttt{TdHostSolution}, \texttt{Main} \\
Theorem~\ref{thm:main}(ii) & \texttt{PalomarTdHost.main\_thm\_1\_1\_ii} & \texttt{TdHostSolution}, \texttt{Main} \\
Corollary~\ref{cor:regular} & \texttt{PalomarTdHost.cor\_1\_2\_regular} & \texttt{TdHostSolution}, \texttt{Main} \\
Theorem~\ref{thm:mean}(a) & \texttt{PalomarTdHost.thm\_1\_3\_a\_mean} & \texttt{TdHostSolution}, \texttt{Main} \\
Theorem~\ref{thm:mean}(b) & \texttt{PalomarTdHost.thm\_1\_3\_b\_compare} & \texttt{TdHostSolution}, \texttt{Main} \\
Theorem~\ref{thm:mean}(c) & \texttt{PalomarTdHost.thm\_1\_3\_c\_typical} & \texttt{TdHostSolution}, \texttt{Main} \\
Corollary~\ref{cor:partial} (gen.\ / spec.) & \texttt{PalomarTdHost.cor\_1\_4\_partial}, \texttt{\_o1} & \texttt{TdHostSolution}, \texttt{Main} \\
Corollary~\ref{cor:parallel} & \texttt{PalomarTdHost.cor\_1\_5\_parallel} & \texttt{TdHostSolution}, \texttt{Main} \\
Corollary~\ref{cor:gdd} & \texttt{PalomarTdHost.cor\_1\_6\_gdd} & \texttt{TdHostSolution}, \texttt{Main} \\
\midrule
Section~\ref{sec:inputs} (Thm.~2.1--Lem.~2.9) & \texttt{Inputs.partial\_count}\ldots\texttt{switching\_gap} & \texttt{Inputs} \\
Section~\ref{sec:tests} (Lemmas~3.1--3.4) & \texttt{chain\_count}, \texttt{smoothing}, \texttt{empty\_tests}, \texttt{random\_graph} & \texttt{Tests} \\
Section~\ref{sec:local} (Thm.~4.1--Cor.~4.8) & \texttt{AllTests.local\_law}, \texttt{one\_pair}, \texttt{switch\_law} & \texttt{LocalLaw}, \texttt{AllTests.Base} \\
Section~\ref{sec:pinning} (Thm.~5.1--Lem.~5.4) & \texttt{AllTests.pinning\_ratio}, \texttt{lemma\_5\_2}--\texttt{5\_4} & \texttt{Pinning}, \texttt{AllTests} \\
Section~\ref{sec:palettes} (Props.~6.1, 6.5) & \texttt{palette\_moments}, \texttt{palette\_limits}, \texttt{tuple\_limits} & \texttt{Palettes}, \texttt{Palettes.*} \\
Section~\ref{sec:alltests} (Prop.~7.1--Cor.~7.6) & \texttt{AllTests.all\_tests}, \texttt{switch\_all}, \texttt{full\_local\_law} & \texttt{AllTests}, \texttt{AllTests.*} \\
Section~\ref{sec:removal} (Prop.~8.1; Vizing) & \texttt{Removal.removal}, \texttt{Removal.Fan.vizing} & \texttt{Removal.\{Connected,Vizing\}} \\
Section~\ref{sec:reserve} (Prop.~9.1) & \texttt{Main.proposition\_9\_1} & \texttt{Reserve}, \texttt{Main} \\
Section~\ref{sec:evaluation} (Evaluation) & \texttt{Evaluation.envelope}, \texttt{target\_exp} & \texttt{Evaluation}, \texttt{Evaluation.*} \\
Section~\ref{sec:regular} (Lem.~11.1; MW91) & \texttt{mean\_triangles}, \texttt{mean\_exact}, \texttt{mckay\_wormald} & \texttt{Regular.\{Mean,McKayWormald\}} \\
Section~\ref{sec:applications} (Applications) & \texttt{completion\_count}, \texttt{Partition.partition\_count} & \texttt{Applications}, \texttt{Main} \\
\bottomrule
\end{tabular}
\caption{Paper-to-Lean map for the main results and supporting sections. All ten main statements in \texttt{TdHostChallenge.lean} are verified definitionally identical to \texttt{TdHostSolution.lean} by \texttt{KernelComparator.lean}.}
\label{tab:lean-map}
\end{table}

\section*{Declarations and Provenance}
\label{sec:declarations}
\addcontentsline{toc}{section}{Declarations and Provenance}

\noindent\textbf{Research direction.} James Kurz, an Independent Researcher, chose the problem, set the targets, directed the work, and decided what is claimed.

\noindent\textbf{Dependence on earlier work.} All results build on the statements listed in Section~\ref{sec:inputs}, taken from the Steiner triple system enumeration preprint~\STSP, version~5.0 (\url{https://doi.org/10.5281/zenodo.25704666}, concept DOI \url{https://doi.org/10.5281/zenodo.25651760}, \url{https://hexagonmath.org/2612.08276v5}). Neither~\STSP\ nor the present paper has been peer-reviewed by human referees. Both~\STSP\ (version~5.0) and all ten main statements of version~2.0 of the present paper have been formalized in Lean~4.37.0 over Mathlib~v4.37.0 using only the three standard axioms; the Lean package for the present paper imports and checks the Section~\ref{sec:inputs} statements directly from the pinned \texttt{StsV4} library of~\STSP.

\noindent\textbf{AI use declaration.} AI systems produced most of the mathematical arguments, Lean~4 formalization, computations, and exposition under the direction of the author. The Lean~4.37.0 formalization was checked mechanically by the Lean~4 kernel, single-threaded \texttt{leanchecker}, \texttt{TdHostAxiomSweep.lean}, and \texttt{KernelComparator.lean}.

\noindent\textbf{Verification and responsibility.} Mechanical verification in Lean~4 certifies the internal logical correctness of the version~2.0 formalized theorems from the definitions in \texttt{TdHostChallenge.lean} and the three standard axioms, but does not replace human peer review of the prose manuscript or of whether the formal definitions match mathematical intent (which a referee can inspect directly in the $325$-line Mathlib-only file \texttt{TdHostChallenge.lean}). Remark~11.2 is formalized only at the level of its algebraic identity (\texttt{irregular\_exponent}). Two analytic extension lemmas added in version~2.1, Lemma~\ref{lem:hom-contraction} (homogeneous signed alternating-path contraction) and Lemma~\ref{lem:palette-rate} (quantitative $O(1/k)$ palette variance rate and $(g-1)$-fold invariant-function bound), are paper-only analytic lemmas outside the Lean~4.37.0 development, which remains unchanged from version~2.0. The author has not checked every line of these paper-only lemmas by hand, and no human expert has refereed this paper. The author takes responsibility for the content and welcomes corrections.

\noindent\textbf{Data, code, and formalization.} The Lean~4.37.0 formalization, the one-command verification script (\texttt{verify\_all.sh}), the numerical verification script, the C program for exact counts, and the table of counts described in Section~\ref{sec:checks} are archived at \url{https://github.com/jameskurz-personal/triangle-decompositions-nearly-complete-graphs} and in the Zenodo archive (concept DOI \url{https://doi.org/10.5281/zenodo.25703383}).

\end{document}